\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={The Bradley-Terry Score Equations IV: Real Solution Counts and Monodromy},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lettered}{Theorem}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\cD}{\mathcal{D}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\Wb}{\overline W}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\corank}{corank}

\title[The Bradley--Terry score equations IV]{The Bradley--Terry Score Equations IV:\\ Real Solution Counts and Monodromy}
\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
For a connected comparison graph with positive comparison totals, the Bradley--Terry score equations have exactly
one positive solution, up to scale, at every score vector inside the polytope of scores. The other solutions are
complex, or real with strengths of both signs. Call an interior score vector regular if all complex solutions over it
are simple. We show that suitable positive totals make every complex solution real and simple at some interior score
vector. For a $2$-connected graph, every choice of totals in a nonempty open set realizes every odd number of real
solutions from one to the generic degree at regular interior score vectors, and generic positive totals give the full
symmetric monodromy group; the generic statement does not say that generic totals reach the degree. On a connected
graph the attainable numbers are exactly the products of numbers attainable on its blocks. For the round robin on
five items an exact certificate gives all $75$ solutions real. With unit totals the round robin has no further real
solution inside the polytope on ten or fewer items; from eleven items on it has, and the largest number grows at
least like $3^{\lfloor n/11\rfloor}$. With unit totals on four and on five items the monodromy group is again the full
symmetric group. Further results concern the centre of the polytope, signed counts of real solutions chamber by
chamber and across walls, and the boundary of the fibres.
\end{abstract}

\maketitle

\section{Introduction}

In the Bradley--Terry model item $i$ beats item $j$ with probability $\theta_i/(\theta_i+\theta_j)$, and
given $m_e>0$ comparisons on each edge $e$ of a connected graph $\Gamma$ the maximum likelihood estimate
solves the score equations $W(\theta)=w$, each item's expected number of wins equal to its observed
number. Inside the polytope of scores there is exactly one positive solution
\cite{Zermelo,Ford}, \cite[Theorem~1.2(b)]{G}, and over the complex numbers there are $\beta(\Gamma)$
solutions for general $w$, the number of bounded chambers of an arrangement \cite{G}. The manuscript
\cite{B} studies the score map near the facet hyperplanes of the polytope; among other things it shows
that in edge coordinates the score map is finite and flat, that off the pole hyperplanes the corank of
the Gram matrix $G(w)$ of the chamber forms \cite{CF} is the length of the intersection of the fibre with
the boundary, and that inside the polytope $G$ has a fixed signature, so that at score vectors where the
complex solutions are simple the real solutions, counted with the sign of the Jacobian, add up to $1$.

How many further real solutions can occur inside the polytope? They are algebraic solutions of the score
equations with strengths of both signs; only the positive solution gives an admissible estimate. Call an interior
score vector \emph{regular} if all $\beta(\Gamma)$ complex solutions over it are simple; the number of real solutions
there is odd. For suitable totals every odd number occurs.

\begin{lettered}[Real counts and monodromy]\label{thm:B}
Let $\Gamma$ be a $2$-connected graph on $n\ge3$ items and $\beta=\beta(\Gamma)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item For generic positive weights the monodromy group of the $\beta$ complex solutions is the full symmetric
group $S_\beta$, and every odd number from $1$ to the largest number of real solutions at a regular interior score
vector occurs at a regular interior score vector.
\item For a nonempty open set of positive weights that largest number is $\beta$: all solutions are real and simple
at some interior score vector, and every odd number from $1$ to $\beta$ occurs.
\end{enumerate}
For a connected graph with blocks $\Gamma_1,\dots,\Gamma_k$, the numbers of real solutions at regular interior
score vectors, over all positive weights, are exactly the products $\prod_ir_i$ of odd numbers
$1\le r_i\le\beta(\Gamma_i)$, and one choice of weights realizes all of them.
\end{lettered}

Part (a) is Theorem~\ref{thm:interval}. Part (b) and the last sentence are Theorem~\ref{thm:totalreal} and
Corollary~\ref{cor:attainable}: a choice of signed exponents of a logarithmic form by deletion and restriction
(Lemma~\ref{lem:exponents}) puts all solutions in the real locus, and ordering the exponents puts the score vector
inside the polytope. Part (a) takes generic weights and part (b) chooses them; neither says that generic weights reach
$\beta$. Two triangles sharing an item show that $2$-connectivity matters: there the numbers are $1$, $3$ and $9$,
and $5$ and $7$ never occur. Explicit witnesses: for the round robin on four items with the weights of
Example~\ref{ex:thirteen}, all $13$ solutions are real and simple at an interior score vector, and on the segment
from the centre of the polytope to that vector every odd number of real solutions from $1$ to $13$ occurs, with
monodromy group $S_{13}$ already along that line (Example~\ref{ex:linemonodromy}); for the round robin on five items
an exact certificate gives all $75$ solutions real at one interior score vector (Example~\ref{ex:kfive}).

With unit weights the picture is different: the count has a sharp threshold.

\begin{lettered}[Unit weights: threshold and growth]\label{thm:A}
Let $\Gamma=K_n$ with all weights $1$. If $n\le10$, then at every score vector inside the polytope of scores
the positive solution is the only real solution of the score equations, up to scale. For $n=11$ there is an
explicit score vector inside the polytope with at least two further real solutions, nondegenerate and with
Jacobians of opposite signs. For every $n\ge1$, the largest number $R_n$ of real solutions at a regular score
vector inside the polytope satisfies $R_n\ge3^{\lfloor n/11\rfloor}$.
\end{lettered}

The first part is Proposition~\ref{prop:ten}(c), proved by a bound on the largest eigenvalue of a graph made
from the signs of a real solution; the second is Example~\ref{ex:eleven}. The third is
Proposition~\ref{prop:glue}: gluing round robins gives $R_{a+b}\ge R_aR_b$, and the eleven-item example gives
$R_{11}\ge3$. All three are proved in Section~\ref{sec:threshold}. So for every $n\ge11$ further real solutions
occur on a nonempty open set of interior score vectors, and their largest number grows at least exponentially:
the limit of $R_n^{1/n}$ exists, equals $\sup_nR_n^{1/n}$ and is at least $3^{1/11}$, possibly infinite
(Corollary~\ref{cor:growth}). Determining this limit, and in particular whether it is finite, is an open
question. Theorem~\ref{thm:B}(a) does not decide whether unit
weights are generic. For four and five items the monodromy group with unit weights is nevertheless the full symmetric
group, $S_{13}$ and $S_{75}$ (Proposition~\ref{prop:unitmono}); for six or more items we do not know it.

This note adds statements of three kinds. The third, and the refinements that concern only the boundary
of the fibres, are in the appendices.

\emph{Real solutions} (Section~\ref{sec:real}). An identity (Proposition~\ref{prop:identity}),
$2\sum_i(w_i-w_{c,i})\theta_i^2=\sum_{ij}m_{ij}(\theta_i-\theta_j)^2$ at $w=W(\theta)$, shows that at the
centre $w_c$ of the polytope the positive solution is the only real one. With the finiteness of
\cite{B} this computes a topological degree on each chamber of the real arrangement
(Theorem~\ref{thm:chamber}): inside the polytope, at score vectors where the real solutions are
nondegenerate, the signs of the Jacobian add up to $1$ on the positive orthant and to $0$ on every
other chamber, bounded or not, whatever the complex solutions do. The identity also says that a real solution
is an isotropic vector of $K=L_m-2\operatorname{diag}(w-w_c)$, so the positive solution is the only real one
when every principal submatrix of $K$ of size $n-1$ is positive definite (Proposition~\ref{prop:certificate}).
This test holds on a ball about the centre, of radius $\lambda_2(L_m)/(2n)$ in the maximum norm, which lies
inside the polytope and on which therefore the positive solution is the only real one
(Theorem~\ref{thm:spectral}), and for the unit round robin on a ball of radius $\frac14(\sqrt{4n+1}-1)$
(Proposition~\ref{prop:rrcert}). By Theorem~\ref{thm:A}, for the unit round robin the positive solution is
the only real one throughout the interior of the score polytope when $n\le10$, but not when $n\ge11$
(Proposition~\ref{prop:glue}).

\emph{Cycles and blocks} (Section~\ref{sec:sparse}). For the boundary of the fibres: on a cycle the closure of
the model in edge coordinates is the hypersurface $\prod p_i=\prod(1-p_i)$ and, off the pole hyperplanes, the
corank of $G(w)$ is the degree of $\gcd(P,Q)$ for two products of linear factors read off $w$
(Theorem~\ref{thm:cycle}); for a graph glued from blocks at single items the model and the fibres are products over
the blocks and the length of the intersection of a fibre with the boundary is $\prod\beta_i-\prod(\beta_i-\Delta_i)$
(Theorem~\ref{thm:blocks}), which gives the corank for every graph whose blocks are cycles, single edges or complete
graphs (Appendix~\ref{app:boundary}). For real solutions: on a cycle every odd number of real solutions up to
$\beta$ occurs inside the polytope (Theorem~\ref{thm:cyclereal}); real solutions and their signs multiply over
blocks (Proposition~\ref{prop:blockreal}); and explicit families of single blocks have all solutions real at
interior points, among them $K_{2,k}$ with $2^k-1$ solutions (Proposition~\ref{prop:k2k}) and $k$ triangles on a
common edge with $2^{k+1}-1$, two in each of $2^k-1$ chambers and one positive (Proposition~\ref{prop:book}). The
section ends with the proof of Theorem~\ref{thm:B}: the interval of odd counts and the monodromy for generic weights
(Theorem~\ref{thm:interval}), the exact Galois computations of Examples~\ref{ex:galois} and~\ref{ex:linemonodromy},
and total reality for every connected graph (Section~\ref{sec:totalreal}); it closes with the unit round robin on
four and five items (Section~\ref{sec:unitmono}).

\emph{Outside the polytope} (Appendix~\ref{sec:outside}). The signed count $d_\Gamma$ of the real solutions is
constant on each region cut out by the facet and pole hyperplanes (Proposition~\ref{prop:regions}, a remark of
Section~\ref{sec:real} made explicit). At a point of $H_U$ on no other of these hyperplanes, its value on the
side $\ell_U<0$ minus its value on the side $\ell_U>0$ is
$2\,d_{\Gamma[U]}d_{\Gamma[U^c]}$, the signed counts of the two smaller problems that the escaping solutions
solve (Theorem~\ref{thm:wall}); so it is $-1$ just outside every facet of the polytope
(Corollary~\ref{cor:facet}). The jump is shared equally by the two chambers glued from each pair of chambers
of the smaller problems (Proposition~\ref{prop:wallchamber}), so the $-1$ beyond a facet sits in one chamber,
where the items of $U$ and of $U^c$ have strengths of opposite signs (Corollary~\ref{cor:facetchamber}). For a
cycle there is a closed formula (Proposition~\ref{prop:cyclecount}).

\emph{The series.} This paper is one of four on the score map of the Bradley--Terry model, read in
this order: the number of its complex solutions \cite{G}, the canonical forms of the bounded chambers
that count them \cite{CF}, the score map at the boundary of its fibres \cite{B}, and its real solutions
inside the score polytope (this paper). As in the other three, the \emph{round robin} is
the complete graph $K_n$ with positive weights, and the \emph{unit round robin} has every $m_{ij}=1$.
The general statements hold for arbitrary positive edge totals $m_e$: Proposition~\ref{prop:identity},
Theorems~\ref{thm:chamber} and~\ref{thm:spectral}, Proposition~\ref{prop:certificate} and
Corollary~\ref{cor:deletion}; Theorems~\ref{thm:cycle} and~\ref{thm:blocks}, Corollaries~\ref{cor:cyclenested}
and~\ref{cor:cactus}, Lemma~\ref{lem:cycledet} and Proposition~\ref{prop:blockreal}; and all of
Appendix~\ref{sec:outside}. Theorem~\ref{thm:interval} holds for generic positive weights;
Theorem~\ref{thm:totalreal} and Corollary~\ref{cor:attainable} choose the weights in a nonempty open set.
Proposition~\ref{prop:rrcert}, Example~\ref{ex:eleven}, Propositions~\ref{prop:ten}, \ref{prop:glue}
and~\ref{prop:unitmono} and Corollary~\ref{cor:growth} are about the unit round robin. Example~\ref{ex:thirteen}, Theorem~\ref{thm:cyclereal}, Corollary~\ref{cor:allreal}, Example~\ref{ex:k23},
Propositions~\ref{prop:k2k} and~\ref{prop:book}, and Examples~\ref{ex:galois}, \ref{ex:linemonodromy}
and~\ref{ex:kfive} exhibit explicit weights.

\section{Setting and what is used}\label{sec:setting}

We use the notation of \cite{B} and recall only what is needed. Let $\Gamma$ be a connected graph on
$[n]$, $n\ge2$, with a positive weight $m_e$ on each edge, $m(\Gamma')=\sum_{e\in\Gamma'}m_e$, and
$\delta U$ the set of edges between $U$ and $U^c=[n]\setminus U$. The score map is
$W_i(\theta)=\sum_{j\sim i}m_{ij}\theta_i/(\theta_i+\theta_j)$; we put $\theta_n=1$ and
$t=(\theta_1,\dots,\theta_{n-1})$. The complement $\mathcal M_\Gamma\subset\C^{n-1}$ is the set of $t$
with $t_i\ne0$ and $t_i+t_j\ne0$ for $ij\in\Gamma$ (with $t_n=1$), and its real points form the
complement $\mathcal M_\Gamma(\R)$ of the real arrangement $\cD_\Gamma$; we call the connected
components of $\mathcal M_\Gamma(\R)$, bounded or not, its \emph{chambers}. A score vector is a
$w\in\C^n$ with $\sum_iw_i=m(\Gamma)$; for generic $w$ the equations $W(t)=w$ have $\beta(\Gamma)$
solutions in $\mathcal M_\Gamma$, the number of bounded chambers \cite[Theorem~1.2]{G}. We write
$J_W=(t_j\,\partial W_i/\partial t_j)_{i,j<n}$, the Jacobian matrix in the logarithmic coordinates,
real at real points. Differentiating, $\theta_j\partial W_i/\partial\theta_j=-k_{ij}$ for $j\sim i$ and
$\theta_i\partial W_i/\partial\theta_i=\sum_{j\sim i}k_{ij}$, with
$k_{ij}=m_{ij}\theta_i\theta_j/(\theta_i+\theta_j)^2=m_{ij}p_{ij}(1-p_{ij})$: at every point of
$\mathcal M_\Gamma$, $J_W$ is the Laplacian of $\Gamma$ with the edge weights $k_{ij}$, which can be
negative at real points, with the row and column of $n$ deleted. By the matrix-tree theorem, an identity
of polynomials in the weights, $\det J_W=\sum_T\prod_{e\in T}k_e$, the sum over the spanning trees $T$ of
$\Gamma$; deleting the row and column of another item gives the same value. Let $L_m$ be the weighted Laplacian of $(\Gamma,m)$, so that
$x^TL_mx=\sum_{ij\in\Gamma}m_{ij}(x_i-x_j)^2$, and $\lambda_2=\lambda_2(L_m)>0$ its second smallest
eigenvalue. Put $\deg_m(i)=\sum_{j\sim i}m_{ij}$ and $w_c=\deg_m/2$, the centre of the polytope of
scores.

For $U\subseteq[n]$, $\ell_U(w)=m(\Gamma[U])-\sum_{i\in U}w_i$ and $H_U=\{\ell_U=0\}$; for disjoint
$A,B$, $\ell_{A\cup B}=\ell_A+\ell_B+m(A,B)$, with $m(A,B)$ the weight of the edges between $A$ and $B$,
and $\ell_U+\ell_{U^c}=-m(\delta U)$ on score vectors. We call $H_U$ a \emph{wall} if
$\emptyset\ne U\subsetneq[n]$ and $\Gamma[U]$ and $\Gamma[U^c]$ are connected. A \emph{facet
set} is a $U\ni n$ with $\Gamma[U]$ and $\Gamma[U^c]$ connected, $U\ne[n]$; a \emph{pole set} is a
nonempty $T\not\ni n$ with $\Gamma[T]$ and $\Gamma[T^c]$ connected (in \cite{B} these are the pole sets
with connected complement). The interior of the polytope of scores is
\[
Z^\circ=\Bigl\{w\in\R^n:\ \textstyle\sum_iw_i=m(\Gamma),\ \ell_U(w)<0\ \text{for every }\emptyset\ne U\subsetneq[n]\Bigr\},
\]
the set of score vectors of positive strengths \cite[Theorem~1.2(b)]{G}, \cite[Section~5.3]{B}; it is
convex and contains $w_c$, since $\ell_U(w_c)=-\frac12m(\delta U)$.

\emph{Edge coordinates.} Orient each edge $e=ij$ and put $p_e=\theta_i/(\theta_i+\theta_j)$. The map
$\phi:t\mapsto(p_e)$ embeds $\mathcal M_\Gamma$ in $\C^E$; $V_\Gamma$ is the closure of its image,
irreducible of dimension $n-1$, and the score map is the restriction to $V_\Gamma$ of the affine-linear
map $\Wb_i(p)=\sum_{e\ni i}m_ep_{e,i}$, where $p_{e,i}$ is $p_e$ or $1-p_e$ according as $e$ is oriented
away from $i$ or towards it. We use from \cite{B}:
\begin{enumerate}[label=(B\arabic*),leftmargin=3em]
\item\label{B:finite} $\Wb:V_\Gamma\to\{\sum_iw_i=m(\Gamma)\}$ is proper in the complex topology, finite
and surjective \cite[Theorem~4.1]{B}; it is flat, and every fibre $F_w$, as a scheme, has length
$\beta(\Gamma)$ \cite[Theorem~4.5]{B}.
\item\label{B:toric} $V_\Gamma=X_\Gamma\cap\C^E$, where $X_\Gamma$ is the closure of the torus
$T=(\C^*)^n/\C^*$ in $(\mathbb P^1)^E$, a normal toric variety; every point of $X_\Gamma\setminus T$
lies on a divisor $D_U$ with $\Gamma[U]$, $\Gamma[U^c]$ connected; on $D_U\cap V_\Gamma$ the
coordinates $p_{e,i}$ of the edges from $i\in U$ to $U^c$ vanish, and $\Wb$ maps $D_U\cap V_\Gamma$ into
$H_U$ \cite[Proposition~4.4]{B}. A point of $V_\Gamma\cap T$ has all $\theta_i\ne0$ and all
$\theta_i+\theta_j\ne0$, so $V_\Gamma\cap T=\phi(\mathcal M_\Gamma)$; hence
$\phi(\mathcal M_\Gamma)=V_\Gamma\cap\{\prod_ep_e(1-p_e)\ne0\}$, and its complement in $V_\Gamma$, the
\emph{boundary} $\partial V_\Gamma$, is $V_\Gamma\cap\{\prod_ep_e(1-p_e)=0\}$.
\item\label{B:boundary} Let $Y^\circ$ be the set of score vectors on no pole hyperplane $H_T$ and
$X^\circ=\Wb^{-1}(Y^\circ)$. Then $\partial V_\Gamma\cap X^\circ$ is the union $D$ of the $D_S\cap X^\circ$
over the facet sets $S$, and for $w\in Y^\circ$ the Gram matrix $G(w)$ of the chamber forms under Lam's
form is regular and
\[
\corank G(w)=\length(F_w\cap D),
\]
the length of the intersection of the fibre, as a scheme, with the reduced boundary
\cite[Theorem~5.1]{B}.
\item\label{B:sig} For $w\in Z^\circ$, $G(w)$ has signature
$\bigl(\frac12(\beta+(-1)^{n-1}),\frac12(\beta-(-1)^{n-1})\bigr)$ \cite[Theorem~5.7]{B}; at a real
$w$ on no $H_U$ where the $\beta$ solutions are distinct and nondegenerate, the sum of
$\sgn\det J_W$ over the real solutions is $(-1)^{n-1}$ times the signature difference of $G(w)$, so
$1$ inside the polytope \cite[Corollary~5.8]{B}.
\end{enumerate}
The second sentence of \ref{B:toric} follows from the first. At a point of $T$ the ratio
$\theta_j/\theta_i$ along each edge is in $\C^*$, so $p_e=1/(1+\theta_j/\theta_i)$ is not $0$ or $1$,
and it is finite exactly when $\theta_i+\theta_j\ne0$. A point of $V_\Gamma$ outside $T$ lies on some
$D_U$, and as $\Gamma$ is connected some edge joins $U$ to $U^c$; its coordinate is $0$ or $1$ there.
(On the boundary the condition is on the ratio along each edge, not on the strengths: for the triangle,
$(\theta_1,\theta_2,\theta_3)=(s,s,1)$ with $s\to0$ has $p_{12}=\frac12$ throughout.)

\section{Real solutions}\label{sec:real}

\subsection{An identity, and the centre}

\begin{proposition}\label{prop:identity}
For every $\theta\in\C^n$ with $\theta_i+\theta_j\ne0$ for $ij\in\Gamma$, and $w=W(\theta)$,
\begin{equation}\label{eq:identity}
2\sum_{i=1}^n\bigl(w_i-w_{c,i}\bigr)\,\theta_i^2=\sum_{ij\in\Gamma}m_{ij}(\theta_i-\theta_j)^2=\theta^TL_m\theta .
\end{equation}
At $w=w_c$ the score equations have exactly one real solution in $\mathcal M_\Gamma$, $t=\mathbf 1$, and
it is nondegenerate.
\end{proposition}

\begin{proof}
$w_i-w_{c,i}=\sum_{j\sim i}m_{ij}\bigl(\frac{\theta_i}{\theta_i+\theta_j}-\frac12\bigr)
=\frac12\sum_{j\sim i}m_{ij}\frac{\theta_i-\theta_j}{\theta_i+\theta_j}$. Multiply by $2\theta_i^2$ and
sum over $i$; the two terms of an edge $ij$ add up to
$m_{ij}(\theta_i-\theta_j)(\theta_i^2-\theta_j^2)/(\theta_i+\theta_j)=m_{ij}(\theta_i-\theta_j)^2$. At
$w=w_c$ a real solution has $\theta^TL_m\theta=0$, so $\theta$ is constant on the connected graph
$\Gamma$, and $\theta=\mathbf 1$ as $\theta_n=1$. At $\mathbf 1$, $J_W$ is a quarter of $L_m$ with the row
and column of $n$ removed \cite[proof of Theorem~5.7]{B}, which is positive definite as $\Gamma$ is
connected.
\end{proof}

The proof of \cite[Theorem~5.7]{B} reaches the point $\mathbf 1$ in another way: there it is the only
fixed point of the inversion $t\mapsto1/t$ on the complex fibre over $w_c$, and the trace of the
inversion on the fibre algebra gives the signature of $G$. That argument says nothing about the other
real points of the fibre; Proposition~\ref{prop:identity} says that there are none, and needs no Gram
matrix. Where the fibre over $w_c$ is reduced, \ref{B:sig} links the two: one real solution with positive
Jacobian gives signed count $1$, hence the signature.

\subsection{The signed count chamber by chamber}

\begin{theorem}\label{thm:chamber}
Let $\Gamma$ be connected with positive weights, and let $w\in Z^\circ$ be such that $\det J_W(t)\ne0$
at every real solution $t\in\mathcal M_\Gamma(\R)$ of $W(t)=w$. Then for every chamber $C$ of
$\mathcal M_\Gamma(\R)$, bounded or not,
\[
\sum_{t\in C,\ W(t)=w}\sgn\det J_W(t)=\begin{cases}1&\text{if }C=\R^{n-1}_{>0},\\0&\text{otherwise.}\end{cases}
\]
Nothing is assumed about the nonreal solutions. In particular the number of real solutions is odd,
every chamber other than the positive orthant contains an even number of them, and the positive orthant
contains exactly one.
\end{theorem}

\begin{proof}
\emph{Properness.} Let $C$ be a chamber and $K\subset Z^\circ$ compact; we show that
$W^{-1}(K)\cap C$ is compact. Let $t^{(k)}\in C$ with $W(t^{(k)})\in K$. The points $\phi(t^{(k)})\in
V_\Gamma$ have $\Wb(\phi(t^{(k)}))\in K$, so by \ref{B:finite}, after passing to a subsequence, they
converge to a point $x\in V_\Gamma$ with $\Wb(x)\in K$. If $x$ were on the boundary, it would lie on
some $D_U$ and $\Wb(x)$ on $H_U$ \ref{B:toric}; but $\ell_U<0$ on $Z^\circ$. So
$x\in\phi(\mathcal M_\Gamma)$, and as $\phi$ is an isomorphism of $\mathcal M_\Gamma$ onto the open
subset $V_\Gamma\cap T$ of $V_\Gamma$ (its inverse is given by products of the ratios $(1-p_e)/p_e$
along paths from $n$), $t^{(k)}\to\phi^{-1}(x)=:t$ in $\mathcal M_\Gamma$. The limit $t$ is real, and
it lies in $C$ because $C$ is closed in $\mathcal M_\Gamma(\R)$ (a connected component of a locally
connected space). So $W$ restricts to a proper map
\[
W_C:\ C\cap W^{-1}(Z^\circ)\longrightarrow Z^\circ .
\]

\emph{Orientation.} On $C$ the signs $\epsilon_i$ of the $t_i$ are fixed, and $u_i=\log|t_i|$ is a
global chart of $C$, identifying it with an open subset of $\R^{n-1}$. As $t_j\partial/\partial
t_j=\partial/\partial u_j$, the matrix $J_W$ is the Jacobian matrix of $W$ in this chart, with
$(w_1,\dots,w_{n-1})$ as coordinates on the hyperplane of score vectors. So both sides are oriented
$(n-1)$-manifolds, with the same convention on every chamber, and $\sgn\det J_W(t)$ is the local degree
of $W_C$ at a regular point $t$.

\emph{Degree.} $Z^\circ$ is convex, hence connected and, in the coordinates $w_1,\dots,w_{n-1}$, an
open subset of $\R^{n-1}$. Let $U$ be a connected component of $C\cap W^{-1}(Z^\circ)$, an open subset
of $\R^{n-1}$ in the chart $u$; it is open and closed in $C\cap W^{-1}(Z^\circ)$, so $W|_U:U\to Z^\circ$ is
again proper. For a proper smooth map between connected open subsets of $\R^{n-1}$ the degree is
defined by $\int_Uf^*\omega=\deg(f)\int_{Z^\circ}\omega$ for compactly supported top forms
\cite[Section~3.4, (3.4.2)]{GH}, and at every regular value it equals the sum of the local degrees over
the preimage \cite[Theorem~3.6.4]{GH}; a map of nonzero degree is onto \cite[Theorem~3.6.6]{GH}. So at a
regular value $y$ of $W_C$ the signed count over $W_C^{-1}(y)$ is $\sum_U\deg(W|_U)$, the sum over the
components $U$ that meet $W_C^{-1}(y)$; these include every $U$ of nonzero degree, and they are finitely
many as the preimage is finite. Hence the signed count is $\sum_{\deg(W|_U)\ne0}\deg(W|_U)$, the same at
every regular value. The hypothesis says that $w$ is a regular value of every $W_C$.

\emph{The centre.} By Proposition~\ref{prop:identity}, $w_c$ is a regular value of every $W_C$, with
the single preimage $\mathbf 1$, in the positive orthant, where $\det J_W>0$. So the degree of $W_C$ is
$1$ for the positive orthant and $0$ for every other chamber. The parity statements follow, and on the
positive orthant $J_W$ is the reduced weighted Laplacian with the positive weights
$m_{ij}\theta_i\theta_j/(\theta_i+\theta_j)^2$ \cite[Corollary~5.8]{B}, so every solution there counts
$+1$ and there is exactly one.
\end{proof}

On the positive orthant the theorem is the classical existence and uniqueness of the estimate
\cite[Theorem~1.2(b)]{G}. Summing over the chambers gives total signed count $1$, which is
\cite[Corollary~5.8]{B} inside the polytope without its hypothesis that all $\beta(\Gamma)$ complex
solutions be simple; that corollary in turn identifies the total with $(-1)^{n-1}(p-q)$, for $(p,q)$ the
signature of $G(w)$, at every real $w$ off the hyperplanes $H_U$ where the complex solutions are simple,
inside the polytope or not. The proof uses $Z^\circ$ only through two facts: it is connected and it meets no $H_U$. So on every
connected component of the complement of the hyperplanes $H_U$ ($\Gamma[U]$ and $\Gamma[U^c]$
connected) in the real hyperplane of score vectors, the signed count in each chamber is the same at all
regular values; outside the polytope it need not be $0$ off the positive orthant
(Appendix~\ref{sec:outside}, with examples in Appendix~\ref{sec:comp}).

\subsection{A test by deleted rows, and a ball about the centre}\label{sec:test}

The identity \eqref{eq:identity} says that a real solution is an isotropic vector of a symmetric matrix.
For a real score vector $w$ put $v=w-w_c$ and
\[
K(v)=L_m-2\operatorname{diag}(v),
\]
so that \eqref{eq:identity} reads $\theta^TK(v)\theta=0$ at every solution $\theta$ over $w$. Write $A^{(i)}$
for a matrix $A$ with the row and the column of $i$ deleted.

\begin{proposition}\label{prop:certificate}
Let $\Gamma$ be connected with positive weights, $w$ a real score vector and $v=w-w_c$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If $K(v)^{(i)}$ is positive semidefinite for every $i$, then no real solution in $\mathcal M_\Gamma(\R)$
has coordinates of both signs, and $\ell_U(w)\le0$ for every $U$.
\item If $K(v)^{(i)}$ is positive definite for every $i$, then $w\in Z^\circ$, and the score equations have
exactly one real solution, the positive one, which is nondegenerate.
\item Both statements hold with $K(-v)$ in place of $K(v)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\theta$ be a real solution, $\theta_n=1$, with coordinates of both signs. Write
$\theta=\theta_+-\theta_-$ with $\theta_\pm\ge0$ supported on $S_\pm$; no coordinate is $0$, so
$S_+\sqcup S_-=[n]$, with both parts nonempty. Then
\[
0=\theta^TK(v)\theta=\theta_+^TK(v)\theta_++\theta_-^TK(v)\theta_--2\theta_+^TK(v)\theta_- .
\]
The off-diagonal entries of $K(v)$ are those of $L_m$, so $-2\theta_+^TK(v)\theta_-$ is
$2\sum m_{ij}\theta_{+,i}\theta_{-,j}$ over the edges $ij$ with $i\in S_+$, $j\in S_-$; there is such an
edge as $\Gamma$ is connected, and the sum is positive. As $\theta_+$ vanishes at every $j\in S_-$,
$\theta_+^TK(v)\theta_+$ is a value of the quadratic form of $K(v)^{(j)}$, hence $\ge0$, and so is
$\theta_-^TK(v)\theta_-$. So the right side is positive, a contradiction. For
$\emptyset\ne U\subsetneq[n]$, as $\sum_iv_i=0$, $\mathbf 1_{U^c}^TL_m\mathbf 1_{U^c}=m(\delta U)$ and
$\ell_U(w_c)=-\frac12m(\delta U)$,
\[
-\tfrac12\,\mathbf 1_{U^c}^TK(v)\mathbf 1_{U^c}=-\tfrac12m(\delta U)+\sum_{i\notin U}v_i
=\ell_U(w_c)-\sum_{i\in U}v_i=\ell_U(w),
\]
and $\mathbf 1_{U^c}$ vanishes on $U$, so $\ell_U(w)\le0$.
(b) The same argument with strict inequalities gives $\ell_U(w)<0$ for every $U$, so $w\in Z^\circ$; a real
solution has all coordinates of the sign of $\theta_n=1$, so it is the positive solution, which exists, is
unique \cite[Theorem~1.2(b)]{G} and is nondegenerate \cite[Corollary~5.8]{B}.
(c) $W_i(1/\theta)=\deg_m(i)-W_i(\theta)$, so $\theta\mapsto1/\theta$ maps the real solutions over $w$
bijectively onto those over $2w_c-w$, for which $v$ is replaced by $-v$, and keeps the signs of the
coordinates; and $\ell_U(2w_c-w)=\ell_{U^c}(w)$, so $Z^\circ$ and the closed polytope are invariant under
$w\mapsto2w_c-w$.
\end{proof}

The matrices $L_m^{(i)}$ are positive definite, as $\Gamma$ is connected; let $\lambda_D$ be the least of
their smallest eigenvalues.

Both radii below rest on one estimate. For $x\in\R^n$, write $x=\bar x\mathbf 1+x'$ with $x'\perp\mathbf 1$; then
\begin{equation}\label{eq:rayleigh}
x^TL_mx=x'^TL_mx'\ge\lambda_2\|x'\|^2=\lambda_2\Bigl(\|x\|^2-\tfrac1n\bigl(\textstyle\sum_jx_j\bigr)^2\Bigr)
\end{equation}
\cite[3.5, proof of the Lemma, (3)]{Fiedler}. So $x^TL_mx\ge\lambda_2\|x\|^2/n$ whenever
$(\sum_jx_j)^2\le(n-1)\|x\|^2$, in particular, by Cauchy--Schwarz, whenever some $x_i=0$.

\begin{corollary}\label{cor:deletion}
If $w$ is a real score vector with $\|w-w_c\|_\infty<\lambda_D/2$, the conclusions of
Proposition~\ref{prop:certificate}(b) hold. Moreover $\lambda_D\ge\lambda_2/n$, so
Theorem~\ref{thm:spectral} below also follows from Proposition~\ref{prop:certificate}.
\end{corollary}

\begin{proof}
By Weyl's inequality the smallest eigenvalue of $K(v)^{(i)}=L_m^{(i)}-2\operatorname{diag}(v)^{(i)}$ is at
least $\lambda_D-2\|v\|_\infty>0$. If $x\in\R^n$ has $x_i=0$, then $x^TL_mx\ge\lambda_2\|x\|^2/n$ by
\eqref{eq:rayleigh}; so $\lambda_D\ge\lambda_2/n$.
\end{proof}

With $\lambda_D\ge\lambda_2/n$ the test gives a ball whose radius depends only on $\lambda_2$.

\begin{theorem}\label{thm:spectral}
Let $\Gamma$ be connected with positive weights, $\lambda_2=\lambda_2(L_m)$, and let $\theta$ be real with
$\theta_n=1$, every $\theta_i\ne0$ and $\theta_i+\theta_j\ne0$ on the edges, and coordinates of both signs.
Then $\|W(\theta)-w_c\|_\infty\ge\lambda_2/(2n)$. Consequently, if $w$ is a real score vector with
\[
\|w-w_c\|_\infty<\frac{\lambda_2}{2n},
\]
then $w\in Z^\circ$, and the score equations have exactly one real solution in $\mathcal M_\Gamma$, the
positive one, which is nondegenerate.
\end{theorem}
\begin{proof}
Let $\theta$ be as in the first part and $v=W(\theta)-w_c$. As $\theta$ is a real solution over $W(\theta)$ with
coordinates of both signs, Proposition~\ref{prop:certificate}(a) says that some $K(v)^{(i)}$ is not positive
semidefinite, so by the proof of Corollary~\ref{cor:deletion} $\|v\|_\infty\ge\lambda_D/2\ge\lambda_2/(2n)$. The
second part is Corollary~\ref{cor:deletion}, as $\lambda_2/(2n)\le\lambda_D/2$.
\end{proof}

For the round robin with all weights $1$, $L_m=nI-\mathbf 1\mathbf 1^T$, $\lambda_2=n$, and the region
is the intersection with the hyperplane of scores of the cube of half-width $\frac12$ about the centre
$(\frac{n-1}2,\dots,\frac{n-1}2)$ of the permutohedron. For a single edge ($n=2$) the radius is best possible: $\lambda_2=2m$, the region
$|w_1-\frac m2|<\frac m2$ is all of $Z^\circ$, and $W_1(t)=mt/(1+t)$ tends to $0$ as $t\to0^-$.

For $n\ge3$ the radius is not best possible; to see this we use the identity directly. Normalise $\theta$ to
Euclidean norm $1$, write $W(\theta)-w_c=rh$ with $\sum_ih_i=0$, $|h_i|\le1$, and put
$\eta=\sum_ih_i\theta_i^2$. By \eqref{eq:identity} and \eqref{eq:rayleigh},
$2r\eta=\theta^TL_m\theta\ge\lambda_2\bigl(1-(\sum_i\theta_i)^2/n\bigr)$, so $\eta>0$. With $\eta\le1$ and
$(\sum_i\theta_i)^2\le n-1$ this gives $\lambda_2/n\le2r$, the first part of the theorem again; the second
of these bounds holds because, with $S_+$ and $S_-$ the sums of the positive coordinates and of the absolute values of
the negative ones, $|\sum_i\theta_i|=|S_+-S_-|\le\max(S_+,S_-)$, and each of $S_\pm$ has at most $n-1$ terms,
so Cauchy--Schwarz applies. These two bounds are equalities only if $n-1$ coordinates of $\theta$ are equal, the
last is $0$, and $h_i=1$ on those $n-1$, which $\sum_ih_i=0$, $|h_i|\le1$ forbid when $n\ge3$. The unit
vectors that do not have all coordinates of one strict sign form a compact set, and so do the vectors
$h$; on their product the continuous function $1-(\sum_i\theta_i)^2/n-\eta/n$ is positive, hence at least
some $c_n>0$ depending only on $n$. Then $(2r-\lambda_2/n)\eta\ge\lambda_2c_n$, and as $0<\eta\le1$,
\[
r\ \ge\ \tfrac12\lambda_2\bigl(\tfrac1n+c_n\bigr):
\]
the first part of the theorem holds with this radius in place of $\lambda_2/(2n)$. So does the second.
Since $\sum_i(w_i-w_{c,i})=0$, $|\sum_{i\in U}(w_i-w_{c,i})|\le r\min(|U|,n-|U|)$, and the cut inequality
$m(\delta U)\ge\lambda_2|U|(n-|U|)/n$, which is \eqref{eq:rayleigh} at $x=\mathbf 1_U-\frac{|U|}n\mathbf 1$
(orthogonal to $\mathbf 1$, with $\|x\|^2=|U|(n-|U|)/n$ and $x^TL_mx=\mathbf 1_U^TL_m\mathbf 1_U=m(\delta U)$),
together with $\ell_U(w)=\ell_U(w_c)-\sum_{i\in U}(w_i-w_{c,i})$ and $\ell_U(w_c)=-\frac12m(\delta U)$,
gives $\ell_U(w)<0$ whenever $r<\lambda_2/4$; and the new radius is at most $\lambda_2/4$, because the
function above takes the value $\frac{n-2}{n(n-1)}$ at $\theta=(1,\dots,1,0)/\sqrt{n-1}$,
$h=(\frac1{n-1},\dots,\frac1{n-1},-1)$, so that $\frac1n+c_n\le\frac{2n-3}{n(n-1)}\le\frac12$. The best
constant of this argument is explicit for small $n$: changing the sign of $\theta$ so that its positive
part has the larger sum, $(\sum_i\theta_i)^2+\eta$ is at most its maximum over nonnegative unit vectors with
a zero coordinate, which is the largest eigenvalue of a matrix $\mathbf 1\mathbf 1^T+\mathrm{diag}(h')$
of size $n-1$; this gives $c_3=(3-\sqrt5)/6$ and $c_4=(5-\sqrt{17})/8$.

The improved radius is still not the true one. For the triangle with all weights $1$ it is $(5-\sqrt5)/4\approx0.69$ in place of
$\frac12$, while the positive solution is the only real one at every point of $Z^\circ$, the ball of
radius $1$: a real $\theta$ of mixed signs is, up to sign and order, $(a,c,-b)$ with $a\ge c>0$, $b>0$,
$b\ne a,c$, and the score of the third item is negative if $b<c$ and exceeds $2$ if $b>a$, while for
$c<b<a$ the score of the first is $2+\frac b{a-b}-\frac c{a+c}>2$. Appendix~\ref{sec:comp} gives, for five
weighted graphs, the exact distance from $w_c$ to the boundary of the polytope, which is $2$ to about
$3.2$ times the radius of the theorem, and what a numerical search found in between.

For the round robin with all weights $1$, $L_m^{(i)}=nI-\mathbf 1\mathbf 1^T$ of size $n-1$ has the
eigenvalues $1$ and $n$, so $\lambda_D=1$ and the corollary gives the radius $\frac12$ of
Theorem~\ref{thm:spectral}. The test itself gives more.

\begin{proposition}\label{prop:rrcert}
Let $\Gamma=K_n$, $n\ge3$, with all weights $1$, and let $w$ be a real score vector, $v=w-w_c$. Then
$K(v)^{(i)}$ is positive definite exactly when $n-2v_j>0$ for all $j\ne i$ and
$\sum_{j\ne i}1/(n-2v_j)<1$. In particular, if
\[
\|w-w_c\|_\infty<r_n=\tfrac14\bigl(\sqrt{4n+1}-1\bigr),
\]
then $w\in Z^\circ$ and the positive solution is the only real one, and it is nondegenerate.
\end{proposition}

\begin{proof}
Here $K(v)^{(i)}=D-\mathbf 1\mathbf 1^T$ with $D=\operatorname{diag}(n-2v_j)_{j\ne i}$. If some
$n-2v_j\le0$, the diagonal entry $n-2v_j-1$ is negative. Otherwise
$D-\mathbf 1\mathbf 1^T=D^{1/2}(I-uu^T)D^{1/2}$ with $u=D^{-1/2}\mathbf 1$, which is positive definite
exactly when $\|u\|^2=\sum_{j\ne i}1/(n-2v_j)<1$. Let $\|v\|_\infty\le r<r_n$, so that $r<n/2$. On
$[-r,r]$ the convex function $1/(n-2x)$ lies below its chord, $1/(n-2x)\le(n+2x)/(n^2-4r^2)$; summing over
$j\ne i$ and using $\sum_{j\ne i}v_j=-v_i\le r$,
\[
\sum_{j\ne i}\frac1{n-2v_j}\le\frac{n(n-1)+2r}{n^2-4r^2}<1,
\]
as $4r^2+2r-n<0$ for $0\le r<r_n$. Proposition~\ref{prop:certificate}(b) applies.
\end{proof}

So for the unit round robin the radius grows like $\frac12\sqrt n$, where that of
Theorem~\ref{thm:spectral} is $\frac12$. The remark after Theorem~\ref{thm:spectral} gives
$(5-\sqrt5)/4\approx0.691$ for $n=3$, more than $r_3\approx0.651$; for $n=4$ it gives
$\frac12+\frac14(5-\sqrt{17})\approx0.719<r_4\approx0.781$, and for $n\ge5$ at most $(2n-3)/(2n-2)<r_n$. For
weighted graphs Corollary~\ref{cor:deletion} gains the factor $n\lambda_D/\lambda_2\ge1$ over
Theorem~\ref{thm:spectral}, and along the directions sampled in Appendix~\ref{sec:comp} the test reaches much
farther.

For even $n$, $r_n$ is the largest radius of an open ball about $w_c$ on all of which the test holds; for odd
$n$ the largest is $\rho_n=n(\sqrt{4n-3}-1)/(4(n-1))>r_n$, that is $\frac34>0.691$, about $0.976$ and
$\frac76$ for $n=3,5,7$. Indeed for $r\ge n/2$ the test fails at a point with some $v_j=n/2$, and for $r<n/2$ the sum
$\sum_{j\ne i}1/(n-2v_j)$ is convex in $v$, so on
$\{\|v\|_\infty\le r,\ \sum_iv_i=0\}$ it is largest at a vertex and for $i$ a coordinate with $v_i=-r$; at a
vertex the coordinates are $\pm r$ in equal numbers, with one $0$ if $n$ is odd. The condition there is
$4r^2+2r<n$ for even $n$, and $\frac k{n-2r}+\frac{k-1}{n+2r}+\frac1n<1$ for $n=2k+1$, which for $0\le r<n/2$ holds exactly when
$r<\rho_n$; and at these vertices $-v$ is a permutation of $v$, so $K(-v)$ does not help. The test is sufficient, not necessary:
for the unit triangle the positive solution is the only real one on all of $Z^\circ$, the ball of radius $1$
about $w_c$, and at $w_c+(\frac45,-\frac45,0)$ the test fails for $v$ and for $-v$.

\subsection{All solutions real inside the polytope}

By Theorem~\ref{thm:chamber}, at a score vector $w\in Z^\circ$ where the real solutions are nondegenerate
their number is odd, and by Theorem~\ref{thm:spectral} it is $1$ near the centre. It can be as large as
$\beta(\Gamma)$: \cite[Example~5.9]{B} has all three solutions real for three items and all seven real
for a graph on four items. The round robin on four items, where $\beta=13$, behaves in the same way.

\begin{example}\label{ex:thirteen}
Let $\Gamma=K_4$ with $m_{12}=1$, $m_{13}=10$, $m_{23}=100$, $m_{24}=m_{34}=\varepsilon=10^{-5}$ and
$m_{14}=\delta=10^{-8}$, and
\[
w=\bigl(5+\tfrac\delta2,\ 98+\tfrac\varepsilon2,\ 8+\tfrac\varepsilon2,\ \varepsilon+\tfrac\delta2\bigr)
=\Bigl(\tfrac{1000000001}{200000000},\ \tfrac{19600001}{200000},\ \tfrac{1600001}{200000},\ \tfrac{2001}{200000000}\Bigr).
\]
All fourteen inequalities $\ell_U(w)<0$ hold, the least slack $-\ell_U(w)$ being
$\frac{2001}{200000000}$, at $U=\{1,2,3\}$ and at its complement $\{4\}$, so $w\in Z^\circ$; and all $13$ solutions of the score
equations are real and simple; $\det J_W$ is positive at seven and negative at six of them, and they lie
in five chambers, holding $4$, $4$, $2$, $2$ and $1$ of them, the positive orthant holding one and each of
the others an even number with signs adding up to $0$, as Theorem~\ref{thm:chamber} requires. This is an
exact computation (Appendix~\ref{sec:comp}); a short script that repeats it in exact rational arithmetic,
\texttt{check\_example\_3\_7.py}, accompanies the paper. The three comparisons of item $4$ are weak, two of weight $\varepsilon$ and one
of weight $\delta\ll\varepsilon$, so that the items $1,2,3$ nearly carry the three-item example of
\cite[Example~5.9]{B}; this guided the choice and is not a proof that small parameters always work. What
is claimed are the explicit values above. With $\varepsilon=10^{-5}$ fixed and $w$ given by the same
formula, the number of real solutions found for $\delta=10^{-4}$, $10^{-5}$, $10^{-6}$,
$3\cdot10^{-7}$, $10^{-7}$, $3\cdot10^{-8}$, $10^{-8}$, $10^{-9}$ is $7$, $9$, $9$, $11$, $11$, $11$, $13$,
$13$; at the centre it is $1$.

With the weights fixed, one segment of score vectors realizes every odd count. Keep $\delta=10^{-8}$ and
$\varepsilon=10^{-5}$, let $w$ be the score vector above, and put $w(q)=(1-q)\,w_c+q\,w$ for
$0\le q\le1$. The segment lies in $Z^\circ$ by convexity; since $w_4=w_{c,4}$, the least slack is
$\frac{2001}{200000000}$ all along it, at $\{1,2,3\}$ and $\{4\}$. At the seven values of $q$ in
the table below all $13$ complex solutions are simple, and the numbers of real ones are
$1,3,5,\dots,13$:
\begin{center}
\small
\begin{tabular}{@{}lcccl@{}}
\toprule
$q$ & real & $\det J_W>0$ & $\det J_W<0$ & sizes of the nonempty chambers\\
\midrule
$0$ & $1$ & $1$ & $0$ & $1$\\
$0.00095$ & $3$ & $2$ & $1$ & $2,1$\\
$0.001$ & $5$ & $3$ & $2$ & $4,1$\\
$0.5$ & $7$ & $4$ & $3$ & $4,2,1$\\
$0.70181088$ & $9$ & $5$ & $4$ & $4,2,2,1$\\
$0.701811$ & $11$ & $6$ & $5$ & $4,4,2,1$\\
$1$ & $13$ & $7$ & $6$ & $4,4,2,2,1$\\
\bottomrule
\end{tabular}
\end{center}
So for the round robin on four items with these weights every odd number from $1$ to $13$ of real
solutions occurs inside the polytope, as on a cycle (Theorem~\ref{thm:cyclereal}); in each row only the
positive solution is an admissible estimate. The values of $q$ are exact decimals, and the computation
is described in Appendix~\ref{sec:comp}. At $q=0.701811$ the values of $t_3$ at the $13$ solutions are the roots of a polynomial over $\Q$
that is irreducible of degree $13$ and has exactly $11$ real roots, and $t_1$, $t_2$ are rational
functions of $t_3$ there. So the Galois group of the solutions is transitive of prime degree, complex
conjugation acts on them as a transposition, and the group is the full symmetric group $S_{13}$.
\end{example}

For every cycle, and for every graph whose blocks are cycles, single edges, $K_4$ minus an edge or $K_4$,
there is a score vector inside the polytope at which all $\beta(\Gamma)$ solutions are real
(Theorem~\ref{thm:cyclereal}, Corollary~\ref{cor:allreal}); on a cycle every odd number up to $\beta$
occurs. In fact every connected graph has, for suitable positive weights, a score vector inside its polytope at
which all solutions are real and simple (Theorem~\ref{thm:totalreal}); the explicit families of
Example~\ref{ex:k23} and Propositions~\ref{prop:k2k} and~\ref{prop:book} give such points with explicit weights,
and Example~\ref{ex:kfive} gives one for the round robin on five items. For unit weights the answer is different
(Theorem~\ref{thm:A}).

\subsection{The threshold for the unit round robin}\label{sec:threshold}

We now prove Theorem~\ref{thm:A}.

For the round robin with unit weights the positive solution is the only real one on the ball of
Proposition~\ref{prop:rrcert}, and on the unit triangle in all of $Z^\circ$. It is not so in all of $Z^\circ$
for every unit round robin.

\begin{example}\label{ex:eleven}
Let $\Gamma=K_{11}$ with all weights $1$. For real $r\ne0,1$ let $\theta(r)$ have five items of strength $1$,
one of strength $-r$ and five of strength $r^2$; it lies in $\mathcal M_\Gamma(\R)$, the sums of two strengths
being $2$, $1-r$, $1+r^2$, $r^2-r$ and $2r^2$. Its scores are
\[
2+f(r)\ \text{(five times)},\qquad5,\qquad8-f(r)\ \text{(five times)},\qquad f(r)=\frac5{1+r^2}-\frac1{r-1},
\]
so two such points have the same score vector exactly when $f$ takes the same value at them. Now
$f(\frac52)=\frac2{87}$, and for $r\ne1$
\[
f(r)=\tfrac2{87}\iff(2r-5)(r^2+45r-104)=0,
\]
with the roots $r_1=\frac52$, $r_2=\frac12(\sqrt{2441}-45)\approx2.203$ and
$r_3=-\frac12(\sqrt{2441}+45)\approx-47.2$. So the score vector $w$ with five entries $\frac{176}{87}$, one $5$
and five $\frac{694}{87}$ has at least the three real solutions $\theta(r_1),\theta(r_2),\theta(r_3)$. The third is
positive, so $w\in Z^\circ$; the other two have one negative strength and lie in one chamber, as $r_1,r_2>1$.
At $\theta(r)$ the Laplacian of which $J_W$ is the reduced form has the weights $\frac14$ inside each group
of five, $h=r^2/(1+r^2)^2$ between the two groups, and $-c$, $c=r/(r-1)^2$, on the ten edges at the remaining
item. It has the eigenvalue $\frac54+5h-c$ on the vectors supported on one group with sum $0$, of multiplicity
$8$, and on the vectors constant on the three groups the eigenvalues $0$, $10h-c$, $-11c$, with the
eigenvectors $(1,1,1)$, $(1,0,-1)$, $(1,-10,1)$. All cofactors of a symmetric matrix with zero row sums are
equal, so each is the trace of the adjugate over $11$, and $\det J_W$ is the product of the ten eigenvalues on
the vectors with sum $0$, over $11$:
\[
\det J_W(\theta(r))=-c\,(10h-c)\bigl(\tfrac54+5h-c\bigr)^8 .
\]
At $r_1$ this is $-\frac{10}9\cdot\frac{590}{7569}\cdot(\frac{22205}{30276})^8<0$, and at $r_2$ it is positive:
$r^2+45r-104$ is negative at $\frac{11}5$ and positive at $\frac94$, so $\frac{11}5<r_2<\frac94$, and $h$ and
$c$ decrease for $r>1$, so at $r_2$ we have $10h<\frac{30250}{21316}<\frac{36}{25}<c$ and
$\frac54+5h>\frac54+\frac{6480}{9409}>\frac{55}{36}>c$. So inside the polytope of the unit round robin on
eleven items there are real solutions that are not positive, two of them nondegenerate with opposite signs in
one chamber, so that together they add nothing to the count of Theorem~\ref{thm:chamber}; we did not enumerate
the other solutions over $w$.
Here $\|w-w_c\|_\infty=\frac{259}{87}\approx2.98$, about twice $\rho_{11}\approx1.49$. With $a$ items in each
group in place of five and $r>1$, the inequality $\ell_U(w)<0$ for the group of strength $1$ is
$a/(1+r^2)>1/(r-1)$, which has solutions only if $a^2>4(a+1)$, that is $a\ge5$; the case $0<r<1$ is the same
with the two groups exchanged ($\theta\mapsto\theta/r^2$, $r\mapsto1/r$), and for $r<0$ the point is positive.
So eleven is the least number of items for an example of this shape.
\end{example}

For fewer items there is none. The reason is a test on the signs of a real solution alone, in the order of
the absolute values of its strengths.

\begin{proposition}\label{prop:ten}
Let $\Gamma=K_n$ with all weights $1$, and let $\theta\in\R^n$ have all $\theta_i\ne0$, all
$\theta_i+\theta_j\ne0$ $(i\ne j)$, and strengths of both signs. Number the items so that
$|\theta_1|\le\dots\le|\theta_n|$, and write $\theta_i=\epsilon_ia_i$ with $a_i>0$ and $\epsilon_i=\pm1$. Let $H$
be the graph whose vertices are the pairs $ij$, $i<j$, with $\epsilon_i\ne\epsilon_j$, two vertices $ij$ and
$jk$ with $i<j<k$ being joined (then $\epsilon_i=\epsilon_k\ne\epsilon_j$), and let $\rho(H)$ be the largest
eigenvalue of its adjacency matrix.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If $\ell_U(W(\theta))<0$ for every $U=\{1,\dots,s\}$ with $\epsilon_s\ne\epsilon_{s+1}$, in particular if
$W(\theta)\in Z^\circ$, then $\rho(H)>2+2\sqrt2$.
\item $\rho(H)^2\le\lfloor(n-1)^2/4\rfloor$.
\item If $n\le10$, then over every $w\in Z^\circ$ the positive solution is the only real one.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The two terms of a pair inside $U$ add up to $1$ in $\sum_{i\in U}W_i(\theta)$, so
\begin{equation}\label{eq:cutsum}
-\ell_U(W(\theta))=\sum_{i\in U,\ j\notin U}\frac{\theta_i}{\theta_i+\theta_j}.
\end{equation}
Let $i<j$. If $\epsilon_i=\epsilon_j$, then $\theta_i/(\theta_i+\theta_j)=a_i/(a_i+a_j)$. If
$\epsilon_i\ne\epsilon_j$, then $a_i<a_j$, as $\theta_i+\theta_j\ne0$, and
$\theta_i/(\theta_i+\theta_j)=-b_{ij}$ with $b_{ij}=a_i/(a_j-a_i)>0$. There is an $s$ with
$\epsilon_s\ne\epsilon_{s+1}$. Add the inequalities $-\ell_U(W(\theta))>0$ over the sets $U=\{1,\dots,s\}$ with
$\epsilon_s\ne\epsilon_{s+1}$: by \eqref{eq:cutsum} the pair $i<j$ is counted $c_{ij}$ times, where $c_{ij}$ is
the number of $s$ with $i\le s<j$ and $\epsilon_s\ne\epsilon_{s+1}$, so
\[
\sum_{i<j,\ \epsilon_i\ne\epsilon_j}c_{ij}\,b_{ij}<\sum_{i<k,\ \epsilon_i=\epsilon_k}c_{ik}\,\frac{a_i}{a_i+a_k}.
\]
If $\epsilon_i\ne\epsilon_j$ then $c_{ij}$ is odd, so $c_{ij}\ge1$. If $\epsilon_i=\epsilon_k$, the items of the
other sign between $i$ and $k$ form intervals, each with one change of sign at either end, so $c_{ik}$ is at
most twice the number of $j$ with $i<j<k$ and $\epsilon_j\ne\epsilon_i$. Hence
\begin{equation}\label{eq:triples}
\sum_{i<j,\ \epsilon_i\ne\epsilon_j}b_{ij}<2\sum\frac{a_i}{a_i+a_k},
\end{equation}
the sum on the right over the triples $i<j<k$ with $\epsilon_i=\epsilon_k\ne\epsilon_j$, which are the edges
$\{ij,jk\}$ of $H$. For such a triple put $x=a_j/a_i$, $y=a_k/a_j$ and $\tau=\sqrt{(x-1)(y-1)}>0$. Then
$b_{ij}b_{jk}=\tau^{-2}$, and $xy=\tau^2+(x-1)+(y-1)+1\ge(\tau+1)^2$, so
\[
\frac{a_i}{a_i+a_k}=\frac1{1+xy}\le\frac{\tau}{\tau^2+2\tau+2}\sqrt{b_{ij}b_{jk}}\le\frac{\sqrt2-1}2\sqrt{b_{ij}b_{jk}},
\]
the last step because $(\sqrt2-1)(\tau^2+2\tau+2)-2\tau=(\sqrt2-1)(\tau-\sqrt2)^2\ge0$. Let $A$ be the adjacency
matrix of $H$ and $u$ the vector with the coordinates $u_{ij}=\sqrt{b_{ij}}$; it is not $0$. By
\eqref{eq:triples},
\[
u^{\mathsf T}u<(\sqrt2-1)\sum_{\{v,v'\}}u_vu_{v'}=\frac{\sqrt2-1}2\,u^{\mathsf T}Au\le\frac{\sqrt2-1}2\,\rho(H)\,u^{\mathsf T}u,
\]
the sum over the edges of $H$. So $\rho(H)>2/(\sqrt2-1)=2+2\sqrt2$.

(b) The vertex $ij$ has the neighbours $hi$ with $h<i$, $\epsilon_h=\epsilon_j$, and $jk$ with $k>j$,
$\epsilon_k=\epsilon_i$; let $d_{ij}$ be their number. For an edge $\{ij,jk\}$, the neighbours $jl$ of $ij$
and $hj$ of $jk$ correspond to distinct items of the sign $\epsilon_i$, and the neighbours $hi$ of $ij$ and
$kl$ of $jk$ to distinct items of the sign $\epsilon_j$ other than $j$; so $d_{ij}+d_{jk}\le n-1$ and
$d_{ij}d_{jk}\le\lfloor(n-1)^2/4\rfloor$. As $A$ is symmetric and nonnegative, the largest eigenvalue of $A^2$
is $\rho(H)^2$; it is at most the largest row sum of $A^2$, and the row sum is zero at an isolated vertex. At any other vertex $v$ it is
$\sum_{v'\sim v}d_{v'}\le d_v\max_{v'\sim v}d_{v'}$.

(c) A real solution over $w\in Z^\circ$ that is not positive has strengths of both signs. By (a) and (b),
$(2+2\sqrt2)^2=12+8\sqrt2<\lfloor(n-1)^2/4\rfloor$, which is false for $n\le10$, the right side being at most
$20$.
\end{proof}

So eleven is the least number of items for which a unit round robin has a real solution other than the positive
one inside its polytope. At the points $\theta(r_1)$ and $\theta(r_2)$ of Example~\ref{ex:eleven} the graph $H$
is the complete bipartite graph on five and five vertices, with $\rho(H)=5$, and in the inequality for
$\tau$ equality holds when the two ratios are $1+\sqrt2\approx2.41$, close to the ratios $\frac52$ and $r_2$
there. For eleven items an enumeration of the patterns of signs (Appendix~\ref{sec:comp}) finds $\rho(H)>2+2\sqrt2$
only when one strength has the sign opposite to the ten others and is fifth, sixth or seventh in absolute
value; so a real solution inside the polytope that is not positive is of this kind. All three places occur.
The sixth is that of Example~\ref{ex:eleven}. For the fifth and the seventh take the strengths $1$ (four
times), $-\frac{13}6$, $\frac{143}{24}$ (six times), and $1$ (six times), $-\frac{11}4$, $\frac{143}{24}$ (four
times): at each of these two points $-\ell_U(W(\theta))\ge\frac{24}{1169}$ for every proper nonempty set $U$ of
items, by exact computation (Appendix~\ref{sec:comp}), so the scores lie in $Z^\circ$. The test of
Proposition~\ref{prop:certificate} is on the score vector; the test of part (a) is on the signs of the solution,
for all score vectors at once, and it applies to every $n$.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
For $n\le10$ this is Proposition~\ref{prop:ten}(c). For $n=11$, Example~\ref{ex:eleven} gives a score vector
inside the polytope with the two further real solutions $\theta(r_1)$ and $\theta(r_2)$, nondegenerate and with
$\det J_W$ of opposite signs. The bound $R_n\ge3^{\lfloor n/11\rfloor}$ is Proposition~\ref{prop:glue}, proved
next.
\end{proof}

Gluing round robins shows that further real solutions occur for every larger number of items, and that their
largest number grows at least exponentially.

\begin{proposition}\label{prop:glue}
For $n\ge1$ let $R_n$ be the largest number of real solutions at a regular score vector inside the polytope of the
unit round robin on $n$ items, a score vector being regular if all $\beta(K_n)$ complex solutions over it are simple
\textup{(}$R_1=1$\textup{)}. Then $R_{a+b}\ge R_aR_b$ for all $a,b\ge1$. Hence $R_n=1$ for $n\le10$ and
$R_n\ge3^{\lfloor n/11\rfloor}$ for all $n$; in particular, for every $n\ge11$ the unit round robin on $n$ items has
real solutions other than the positive one at every score vector of a nonempty open subset of the interior of its
polytope.
\end{proposition}

\begin{proof}
Write $S(\theta)=\sum_i\theta_i$ and $T(\theta)=\sum_i1/\theta_i$. Regular score vectors form the complement of a
proper algebraic subset of the hyperplane of score vectors \cite[Theorem~1.2]{G}, and near a regular point the simple
solutions continue analytically and exhaust the fibre (\ref{B:finite}), so the number of real solutions is locally constant on the
regular points; at any target, each selected simple real solution persists locally by the implicit function theorem.

\emph{Choice of the block scores.} Let $u$ be a regular interior score vector of the unit round robin on $a$ items
with $R_a$ real solutions. The loci $\{S=0\}$ and $\{T=0\}$ in the projective space of strengths have dimension $a-2$,
so their images under the score map lie in proper algebraic subsets of the hyperplane of score vectors, of dimension
$a-1$. Moving $u$ slightly, within the open set of regular interior points with $R_a$ real solutions, we may assume
that $S$ and $T$ vanish at none of the real solutions over $u$. Let $x^{(1)},\dots,x^{(R_a)}$ be these solutions,
normalised by $S(x)=1$. Choose $v$ and $y^{(1)},\dots,y^{(R_b)}$ in the same way for $b$ items. For one item take
$x=(1)$.

\emph{Joining.} On $a+b$ items, the first $a$ forming the set $A$ and the others the set $B$, every comparison with
total $1$, consider strengths $\theta=(x,ty)$ with $S(x)=S(y)=1$ and $t$ real. For $t\ne0$ these are coordinates on
the part of the projective space of strengths where $S(\theta_A)$ and $S(\theta_B)$ do not vanish, as $t=S(\theta_B)/S(\theta_A)$.
The scores are
\[
W_i=W^A_i(x)+\sum_{j\in B}\frac{x_i}{x_i+ty_j}\quad(i\in A),\qquad
W_j=W^B_j(y)+\sum_{i\in A}\frac{ty_j}{x_i+ty_j}\quad(j\in B),
\]
with $W^A$, $W^B$ the score maps of the two blocks; they are analytic near $t=0$ on the two block score-map domains with all $x_i\ne0$. As affine
coordinates on the hyperplane of score vectors take all but one $W_i$, $i\in A$, all but one $W_j$, $j\in B$, and
\[
D=\sum_{j\in B}W_j-\binom b2=\sum_{i\in A,\,j\in B}\frac{ty_j}{x_i+ty_j}.
\]
At $t=0$ every cross term in $W_i$ is $1$ and every cross term in $W_j$ is $0$, so the scores are $W^A(x)+b$ on $A$ and
$W^B(y)$ on $B$, and $D=0$, where the superscripts denote the block score maps. At the selected pairs these scores
are $u+b$ and $v$. Hence at $(x^{(k)},y^{(l)},0)$ the derivative of these coordinates with
respect to $(x,y,t)$ is block triangular: the derivatives in $x$ and $y$ of the cross terms and of $D$ vanish, the
diagonal blocks are the derivatives of the reduced block score maps in the charts $S=1$, invertible because
$x^{(k)}$ and $y^{(l)}$ are simple, and $\partial D/\partial t=T(x^{(k)})S(y^{(l)})=T(x^{(k)})\ne0$. By the implicit
function theorem, for small real $\varepsilon$ the target with the coordinates of $u+b$ and of $v$ and with
$D=\varepsilon$ has, near each of the $R_aR_b$ pairs, exactly one solution, real and simple, with
$t=\varepsilon/T(x^{(k)})+O(\varepsilon^2)$. For $\varepsilon\ne0$ we have $t\ne0$, and these are points of the
complement of the arrangement, distinct because their limits are. For the pair of positive solutions
$T(x^{(k)})>0$, so for $\varepsilon>0$ it gives positive strengths, and the target lies inside the polytope
\cite[Theorem~1.2(b)]{G}. Moving the target slightly to a regular point keeps the $R_aR_b$ simple real solutions, so
$R_{a+b}\ge R_aR_b$.

\emph{Eleven items.} At the score vector of Example~\ref{ex:eleven} the three real solutions $\theta(r_1)$,
$\theta(r_2)$, $\theta(r_3)$ are simple: the first two by the example, the positive one as $J_W$ is then a Laplacian
with positive weights. Moving to a regular interior point keeps them, so $R_{11}\ge3$. Every $R_m$ is at least $1$,
as regular interior points exist and the positive solution is real at each of them. By induction on $q$, using
$R_{11(q+1)}\ge R_{11q}R_{11}$, we have $R_{11q}\ge3^q$ for every $q\ge1$. Now let $n=11q+r$ with $q\ge0$ and
$0\le r\le10$. If $q=0$, then $R_n\ge1=3^q$; if $q\ge1$ and $r=0$, then $R_n=R_{11q}\ge3^q$; and if $q\ge1$ and
$r\ge1$, then $R_n\ge R_{11q}R_r\ge3^q$. By Proposition~\ref{prop:ten}(c), $R_n=1$ for $n\le10$, and the last
statement holds on the open set of interior points near a regular point with $R_n$ real solutions.
\end{proof}

\begin{corollary}\label{cor:growth}
The limit $\lim_{n\to\infty}R_n^{1/n}$ exists in $[3^{1/11},\infty]$ and equals $\sup_{n\ge1}R_n^{1/n}$.
\end{corollary}

\begin{proof}
This is Fekete's lemma for the superadditive sequence $s_n=\log R_n$; we give the argument, which allows an
infinite limit. As $1\le R_n\le\beta(K_n)$, each $s_n$ is finite and nonnegative, and $s_{a+b}\ge s_a+s_b$ for all
$a,b\ge1$ by Proposition~\ref{prop:glue}. Let $\sigma=\sup_ns_n/n\in[0,\infty]$ and fix $m\ge1$. Every $n>m$ is
$n=qm+r$ with $q\ge1$ and $1\le r\le m$, and then $s_n\ge s_{qm}+s_r\ge qs_m$, so $s_n/n\ge s_m\,q/n$. As
$q/n\to1/m$, we get $\liminf_ns_n/n\ge s_m/m$ for every $m$, so $\liminf_ns_n/n\ge\sigma\ge\limsup_ns_n/n$. Hence
$s_n/n$ tends to $\sigma$, and $R_n^{1/n}$ to $e^\sigma=\sup_nR_n^{1/n}\ge R_{11}^{1/11}\ge3^{1/11}$.
\end{proof}

We do not know the limit, nor whether it is finite: the only upper bound we have is $R_n\le\beta(K_n)$, and
$\beta(K_n)$, the number of ordered set partitions of $n-1$ items \cite{G}, is at least $(n-1)!$, so its $n$-th root
tends to infinity. Determining the growth rate of $R_n$ is an open question.

At the three solutions of Example~\ref{ex:eleven} we have $S=5-r+5r^2>0$ and $T=S/r^2$, so no move is needed there,
and gluing two copies gives at least nine real solutions for twenty-two items. Exact certificates confirm the first
two cases of the construction (Appendix~\ref{sec:comp}): at a rational target with $D$ about $10^{-3}$, at least
three real simple solutions for twelve items and at least nine for twenty-two, each in its own certified box, one of
them positive, with signs of $\det J_W$ that multiply over the blocks; the certificates do not enumerate the other
solutions over the target. Only the positive solution is an admissible estimate; the others have strengths of both
signs.

\section{Cycles and blocks}\label{sec:sparse}

This section treats two kinds of sparse graphs: cycles, where every fibre lies on a line, and graphs glued from
blocks at single items, where everything is a product over the blocks. The chain sums for cycles and the corank
for graphs whose blocks are cycles, single edges or complete graphs are in Appendix~\ref{app:boundary}.

\subsection{Cycles}
Let $\Gamma$ be the $n$-cycle, $n\ge3$, with edges $e_i=\{i,i+1\}$ (indices modulo $n$), weights
$m_i=m_{e_i}$, and $p_i=p_{e_i}$ the probability that $i$ beats $i+1$. For a score vector $w$ put
\begin{equation}\label{eq:a}
a_1=0,\qquad a_i=a_{i-1}+m_{i-1}-w_i\quad(2\le i\le n),\qquad b_i=a_i+m_i,
\end{equation}
that is, $a_i=\sum_{k=2}^{i}(m_{k-1}-w_k)$; and
\[
P(q)=\prod_{i=1}^n(q-a_i),\qquad Q(q)=\prod_{i=1}^n(b_i-q).
\]

\begin{theorem}\label{thm:cycle}
Let $\Gamma$ be the $n$-cycle with positive weights.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $V_\Gamma$ is the hypersurface $f=\prod_ip_i-\prod_i(1-p_i)=0$ in $\C^n$, and $f$ is irreducible.
\item The fibre $F_w$ is $\operatorname{Spec}\C[q]/(P-Q)$, with $p_i=(q-a_i)/m_i$; $P-Q$ has degree $n$
for odd $n$ and $n-1$ for even $n$, with leading coefficient $2$, respectively $m(\Gamma)$.
\item The ideal of $\partial V_\Gamma$ in $\C[V_\Gamma]=\C[p]/(f)$ is generated by $\prod_ip_i$, and
$F_w\cap\partial V_\Gamma=\operatorname{Spec}\C[q]/(P,Q)$, of length
\[
\deg\gcd(P,Q)=\sum_{z\in\C}\min\bigl(\#\{i:a_i=z\},\ \#\{i:b_i=z\}\bigr),
\]
at every score vector $w$.
\item For $1\le j\ne i\le n$, $a_i=b_j$ if and only if $w\in H_U$ for the arc $U=\{j+1,j+2,\dots,i\}$;
indeed $\ell_U(w)=a_i-b_j$. Every arc $U\ne\emptyset,[n]$ arises from exactly one pair, and
$a_i\ne b_i$.
\item If $w$ lies on no pole hyperplane, that is, if $a_i\ne b_j$ whenever the arc
$\{j+1,\dots,i\}$ does not contain $n$, then
\[
\corank G(w)=\deg\gcd(P,Q).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) As a polynomial in $p_1$, $f=p_1(A+B)-B$ with $A=\prod_{i\ge2}p_i$ and $B=\prod_{i\ge2}(1-p_i)$, of
degree one. Its coefficients $A+B$ and $-B$ have no common factor in the factorial ring
$\C[p_2,\dots,p_n]$, since a common prime factor would divide $A$ and $B$, whose prime factors $p_i$
and $1-p_j$ are pairwise non-associate. So $f$ is primitive of degree one in $p_1$, hence irreducible
(Gauss's lemma), and $\{f=0\}$ is an irreducible hypersurface of dimension $n-1$. Along the cycle the
ratios $\theta_{i+1}/\theta_i=(1-p_i)/p_i$ multiply to $1$, so $f$ vanishes on $\phi(\mathcal
M_\Gamma)$ and $V_\Gamma\subseteq\{f=0\}$; both are irreducible of dimension $n-1$, so they are equal,
and $(f)$, a prime ideal, is the ideal of $V_\Gamma$. (For $n=2$, a double edge, $f=p_1+p_2-1$ is
linear, as it should be.)

(b) Put $x_i=m_ip_i$. Then $\Wb_i(p)=m_ip_i+m_{i-1}(1-p_{i-1})=x_i-x_{i-1}+m_{i-1}$, so $\Wb(p)=w$ says
$x_i-x_{i-1}=w_i-m_{i-1}$ for all $i$; summed around the cycle this is $\sum_iw_i=m(\Gamma)$, and the
solutions are $x_i=q-a_i$ with $q\in\C$ free. So the linear equations cut out the line
$p_i=(q-a_i)/m_i$, on which $1-p_i=(b_i-q)/m_i$ and $f=(P-Q)/\prod_im_i$. The fibre, the intersection
of this line with $\{f=0\}$ as schemes, is $\operatorname{Spec}\C[q]/(P-Q)$. The coefficient of $q^n$
in $P-Q$ is $1-(-1)^n$; for even $n$ the coefficient of $q^{n-1}$ is
$-\sum_ia_i+\sum_ib_i=m(\Gamma)>0$. (By \ref{B:finite} the degree is $\beta(\Gamma)$, which agrees with
\cite[Lemma~2.3]{G}.)

(c) By \ref{B:toric}, $\partial V_\Gamma$ is the zero set of $f$ and $\prod_ip_i(1-p_i)$; on $\{f=0\}$,
$\prod p_i=0$ if and only if $\prod(1-p_i)=0$, so $\partial V_\Gamma$ is the zero set of
$(f,\prod_ip_i)=(\prod_ip_i,\prod_i(1-p_i))=:J$ in $\C[p]$. We show that $J$ is radical. It suffices
to do so in the local ring at each point $x$ of its zero set. Let $Z=\{i:x_i=0\}$ and
$O=\{i:x_i=1\}$, disjoint. The factors $p_i$, $i\notin Z$, and $1-p_i$, $i\notin O$, are units at $x$,
so locally $J=(\prod_{i\in Z}p_i,\prod_{i\in O}y_i)$ with $y_i=1-p_i$. In the coordinates $p_i$
$(i\notin O)$, $y_i$ $(i\in O)$ this is generated by two squarefree monomials, so it is a squarefree
monomial ideal, which is radical, and so is its localisation. So the ideal of $\partial V_\Gamma$ in
$\C[p]/(f)$ is $J/(f)$, generated by $\prod_ip_i$. On the line of (b), $\prod_ip_i=P/\prod m_i$, so
$F_w\cap\partial V_\Gamma=\operatorname{Spec}\C[q]/(P-Q,P)=\operatorname{Spec}\C[q]/(P,Q)$, of length
$\deg\gcd(P,Q)$; the gcd has a root $z$ with multiplicity the smaller of the multiplicities of $z$ in
$P$ and in $Q$.

(d) Let $U=\{k,k+1,\dots,l\}$ be an arc, $U\ne[n]$; its internal edges are $e_k,\dots,e_{l-1}$ and the
edges leaving it are $e_{k-1}$ and $e_l$. Summing $w_i=x_i-x_{i-1}+m_{i-1}$ over $i\in U$ gives
$\sum_{i\in U}w_i=x_l-x_{k-1}+m_{k-1}+m(\Gamma[U])$, so
$\ell_U(w)=x_{k-1}-m_{k-1}-x_l=a_l-b_{k-1}$, which does not depend on $q$. With $i=l$, $j=k-1$ this is
the claim; the arc is determined by its last item $i$ and the item $j$ before its first.
$a_i\ne b_i$ as $m_i>0$.

(e) By \ref{B:boundary}, $\corank G(w)=\length(F_w\cap D)$ with $D=\partial V_\Gamma\cap X^\circ$, and
$F_w\subset X^\circ$; so the length is that of (c). The arcs are exactly the sets $U$ with $\Gamma[U]$ and
$\Gamma[U^c]$ connected, and the pole sets are the arcs not containing $n$; (d) translates the
condition.
\end{proof}

Part (a) is close to known. The relation $\prod p_i=\prod(1-p_i)$ along a cycle is noted in
\cite[Section~4]{B}, and for the comparison graphs that arise from their constraints Sturmfels and
Welker describe the Bradley--Terry model by the binomials of the cycles of the comparison graph, in
homogeneous coordinates, together with the linear trinomials of the affine chart
\cite[Theorem~7.7, Example~7.6]{SW}; for a cycle the direct argument above is all that is needed.

\subsection{Real solutions on a cycle}\label{sec:cyclereal}
Put $H=P-Q$. On the line of Theorem~\ref{thm:cycle}(b) the edge weights of $J_W$ are
$k_i=m_ip_i(1-p_i)=(q-a_i)(b_i-q)/m_i$.

\begin{lemma}\label{lem:cycledet}
Let $\Gamma$ be the $n$-cycle with positive weights and $w$ a score vector. The solutions of $W(t)=w$ in
$\mathcal M_\Gamma$ correspond to the roots $q$ of $H$ that are not roots of $P$; if $w$ is real, the real
solutions correspond to the real roots; and at such a root
\[
\det J_W=P(q)\,H'(q)\Big/\prod_im_i .
\]
So a solution is nondegenerate exactly when its root is simple.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:cycle}(b),(c) and \ref{B:toric}, the points of $F_w$ off the boundary are the roots
of $H$ at which $P\ne0$ (where $H=0$, $P=0$ if and only if $Q=0$), and $\phi$ identifies them with the
solutions in $\mathcal M_\Gamma$. If $w$ is real, the line of Theorem~\ref{thm:cycle}(b) has real
coefficients, so $q=a_1+m_1p_1$ is real exactly when $p$ is, and $p$ exactly when $t$ is, as $\phi^{-1}$ is
given by products of the ratios $(1-p_i)/p_i$. (For complex $w$ this fails: on the triangle with unit
weights, $p=(\frac12,\frac12+i,\frac12-i)$ satisfies $\prod_ip_i=\prod_i(1-p_i)=\frac58$ over
$w=(1+i,1+i,1-2i)$, and $q=p_1=\frac12$ is real while the solution is not.) The spanning trees of the cycle are the
cycle minus one edge, so $\det J_W=\sum_i\prod_{l\ne i}k_l=\prod_lk_l\sum_i1/k_i$, all $k_l$ being
nonzero. Here $\prod_lk_l=PQ/\prod_im_i$, and as $(q-a_i)+(b_i-q)=m_i$,
$1/k_i=1/(q-a_i)+1/(b_i-q)$, so $\sum_i1/k_i=P'/P-Q'/Q$. Hence $\det J_W=(P'Q-PQ')/\prod_im_i$, which is
$PH'/\prod_im_i$ where $P=Q$.
\end{proof}

\begin{theorem}\label{thm:cyclereal}
Let $\Gamma$ be the $n$-cycle, $n\ge3$, let $J\in\{0,1,\dots,n-1\}$, and put $m_i=8^{\min(i-1,J)}$ and $w_i=m_i$.
Then $w\in Z^\circ$, and the score equations have exactly $2\lfloor J/2\rfloor+1$ real solutions, all
nondegenerate. In particular, for every odd $N\le\beta(C_n)$ ($J=N-1$) there are positive weights and a
score vector inside the polytope with exactly $N$ real solutions, and for $m_i=8^{i-1}$ ($J=n-1$) all
$\beta(C_n)$ solutions are real and nondegenerate.
\end{theorem}

\begin{proof}
By \eqref{eq:a}, $a_i=m_1-m_i=1-m_i\le0$ and $b_i=1$. For an arc $U=\{j+1,\dots,i\}$,
$\ell_U(w)=a_i-b_j<0$ (Theorem~\ref{thm:cycle}(d)); any other proper nonempty $U$ is a disjoint union of
arcs with no edge between them, and $\ell_U$ is the sum of their values. So $w\in Z^\circ$. Here
$Q=(1-q)^n$, and $q=1$ is not a root of $H$ as $P(1)=\prod_im_i$. The substitution $x=1/(1-q)$, a
bijection of $\C\setminus\{1\}$ onto $\C\setminus\{0\}$ preserving reality, turns $(q-a_i)/(1-q)$ into
$m_ix-1$, so $H(q)=(1-q)^n\bigl(F(x)-1\bigr)$ with $F(x)=\prod_i(m_ix-1)$: the roots of $H$ correspond, with
multiplicities, to the nonzero roots of $F-1$. None of them is a root of $P$, as $F(x)=1$ forces
$x\ne1/m_i$, that is, $q\ne a_i$. By Lemma~\ref{lem:cycledet} it suffices to show that $F-1$ has exactly
$2\lfloor J/2\rfloor+1$ nonzero real roots, all simple. With $\rho_l=8^{-l}$,
\[
F(x)=\prod_{l=0}^{J-1}(8^lx-1)\cdot(8^Jx-1)^{n-J},
\]
which vanishes at $\rho_0=1>\rho_1>\dots>\rho_J>0$.
(i) For $x>1$ all factors are positive and increasing, so $F$ increases from $0$ to $\infty$ and equals $1$
once, at a simple root.
(ii) On the gap $(\rho_j,\rho_{j-1})$, $1\le j\le J$, exactly $j$ factors are negative, so $F$ has the sign
$(-1)^j$, and for odd $j$ there is no root. For even $j$, $\log F$ is a sum of logarithms of affine
functions, strictly concave on the gap, so $F=1$ at most twice there, and exactly twice, at simple roots,
if $F>1$ somewhere on the gap. At $x_j=\rho_{j-1}/2$, the factors with $l\le j-1$ have absolute values
$1-\frac12 8^{-u}$, $u=0,\dots,j-1$, whose product is at least $1-\frac12\sum_{u\ge0}8^{-u}=\frac37$, and
each factor with $l\ge j$, of which there is at least one, is at least $\frac82-1=3$; so
$F(x_j)\ge\frac97>1$.
(iii) For $x<\rho_J$ all factors are negative. For odd $n$, $F<0$. For even $n$,
$F=\prod_i(1-m_ix)$ is a product of positive decreasing functions, so it is strictly decreasing, and
$F(0)=1$: there is no nonzero root.
The gaps with even $j\le J$ are $\lfloor J/2\rfloor$ in number, which gives the count. For $J=n-1$ it is
$2\lfloor(n-1)/2\rfloor+1=\beta(C_n)$, the degree of $H$ (Theorem~\ref{thm:cycle}(b)).
\end{proof}

By Theorem~\ref{thm:chamber}, at points of $Z^\circ$ where the real solutions are nondegenerate their
number is odd; so on the $n$-cycle the numbers of real solutions that occur at such points, over all positive
weights, are exactly the odd numbers from $1$ to $\beta(C_n)$. Without nondegeneracy the number can be even:
the triangle with weights $\frac{64}5,2,1$ on $12,23,31$ has $H=2(q-\frac{48}5)^2(q-\frac{119}{10})$ at
$w=(\frac{63}5,\frac65,2)\in Z^\circ$, two real solutions, one of them degenerate. With ratio $2$ in place of $8$ the bound in
(ii) fails, and so does the count (Appendix~\ref{sec:comp}).

\subsection{Gluing at single items}\label{sec:gluing}
Let $\Gamma_1,\dots,\Gamma_k$ be the blocks of $\Gamma$ (its maximal $2$-connected subgraphs and its
bridges), $V_i$ the vertex set of $\Gamma_i$ and $E_i$ its edge set, so that $E=E_1\sqcup\cdots\sqcup
E_k$ and $\sum_i(|V_i|-1)=n-1$. Each $\Gamma_i$ is a connected graph on $V_i$, with its own
$V_{\Gamma_i}\subseteq\C^{E_i}$, score map $\Wb^{(i)}$ on score vectors $w^{(i)}\in\C^{V_i}$ with
$\sum_{v\in V_i}w^{(i)}_v=m(\Gamma_i)$, and $\beta_i=\beta(\Gamma_i)$; none of these depends on a
choice of normalised item.

\begin{lemma}\label{lem:blockscores}
The map $(w^{(1)},\dots,w^{(k)})\mapsto w$, $w_v=\sum_{i:\,v\in V_i}w^{(i)}_v$, is an affine
isomorphism from $\prod_i\{\sum_{v\in V_i}w^{(i)}_v=m(\Gamma_i)\}$ onto $\{\sum_vw_v=m(\Gamma)\}$, and
$\Wb(p)=w$ if and only if $\Wb^{(i)}(p|_{E_i})=w^{(i)}$ for every $i$.
\end{lemma}

\begin{proof}
Both sides have dimension $n-1$. Injectivity: let $\Gamma_i$ be a leaf of the block tree, with cut
item $c$ (if $k>1$). Its other items lie in no other block, so $w^{(i)}_v=w_v$ for them and
$w^{(i)}_c=m(\Gamma_i)-\sum_{v\ne c}w_v$; remove them, subtract $w^{(i)}_c$ from $w_c$, and induct.
The second claim follows, as $\Wb_v(p)=\sum_{i:\,v\in V_i}\Wb^{(i)}_v(p|_{E_i})$ and
$\sum_{v\in V_i}\Wb^{(i)}_v=m(\Gamma_i)$.
\end{proof}

\begin{theorem}\label{thm:blocks}
Let $\Gamma$ be connected with positive weights and blocks $\Gamma_1,\dots,\Gamma_k$, let $w$ be a score
vector and $w^{(i)}$ its block scores (Lemma~\ref{lem:blockscores}).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $V_\Gamma=V_{\Gamma_1}\times\cdots\times V_{\Gamma_k}$ in $\C^E=\prod_i\C^{E_i}$, and $F_w\cong
F^{(1)}_{w^{(1)}}\times\cdots\times F^{(k)}_{w^{(k)}}$ as schemes. In particular
$\beta(\Gamma)=\prod_i\beta_i$.
\item $\partial V_\Gamma$ is the union of the pullbacks of the $\partial V_{\Gamma_i}$, and with
$\Delta_i=\length\bigl(F^{(i)}_{w^{(i)}}\cap\partial V_{\Gamma_i}\bigr)$, the length of the intersection of
the block's fibre with its reduced boundary,
\[
\length(F_w\cap\partial V_\Gamma)=\prod_{i=1}^k\beta_i-\prod_{i=1}^k(\beta_i-\Delta_i).
\]
\item If $w$ lies on no pole hyperplane of $\Gamma$, then $\corank G(w)=\prod_i\beta_i-\prod_i(\beta_i-\Delta_i)$.
\item Normalise in each block the item $r_i$ of $V_i$ nearest to $n$ in the block tree ($r_i=n$ if
$n\in V_i$). If $w$ lies on no pole hyperplane of $\Gamma$, then $w^{(i)}$ lies on no pole hyperplane of
$\Gamma_i$, and $\Delta_i=\corank G_i(w^{(i)})$, the corank of the Gram matrix of the block.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Restricting $\theta$ to $V_i$ shows $\phi(\mathcal M_\Gamma)\subseteq\prod_iV_{\Gamma_i}$. The product
is closed and irreducible (a product of irreducible complex varieties), of dimension
$\sum_i(|V_i|-1)=n-1=\dim V_\Gamma$, so it equals $V_\Gamma$. Its coordinate ring is
$\bigotimes_i\C[V_{\Gamma_i}]$, and by Lemma~\ref{lem:blockscores} the equations of the fibre are those
of the block fibres, so $\C[F_w]=\bigotimes_iA_i$ with $A_i=\C[F^{(i)}_{w^{(i)}}]$, of dimension
$\beta_i$ by \ref{B:finite}. Comparing lengths, $\beta(\Gamma)=\prod_i\beta_i$, as in
\cite[Lemma~2.3]{G}.

(b) By \ref{B:toric}, a point of $V_\Gamma$ is on the boundary if and only if some $p_e\in\{0,1\}$, that
is, if and only if some block component is on the boundary of its $V_{\Gamma_i}$. Let
$N_i\subset\C[V_{\Gamma_i}]=:A'_i$ be the (radical) ideal of $\partial V_{\Gamma_i}$. The pullback of
$\partial V_{\Gamma_i}$ has ideal $N_i\otimes\bigotimes_{j\ne i}A'_j$, which is radical, since
$(A'_i/N_i)\otimes\bigotimes_{j\ne i}A'_j$ is a tensor product of reduced finitely generated
$\C$-algebras, hence reduced. So the ideal of the reduced union is
\[
\bigcap_i\Bigl(N_i\otimes\bigotimes_{j\ne i}A'_j\Bigr)=N_1\otimes\cdots\otimes N_k ,
\]
an identity of subspaces of $\bigotimes_iA'_i$ (choose bases of the $A'_i$ extending bases of the
$N_i$). Its image in $\bigotimes_iA_i$ is $\bar N_1\otimes\cdots\otimes\bar N_k$, with $\bar N_i$ the
image of $N_i$ in $A_i$, of dimension $\beta_i-\Delta_i$. So $F_w\cap\partial V_\Gamma$ has length
$\prod\beta_i-\prod(\beta_i-\Delta_i)$.

(c) is (b) with \ref{B:boundary}, since $D=\partial V_\Gamma\cap X^\circ$ and $F_w\subset X^\circ$.

(d) Let $T$ be a pole set of $\Gamma_i$ for the normalised item $r_i$. Remove the edges of $\Gamma_i$
from $\Gamma$, keeping all items: each connected component of what is left contains exactly one item of
$V_i$, every block other than $\Gamma_i$ lies in one component, and the component of $r_i$ contains $n$.
Let $T'$ be the union of the components that contain an item of $T$. Then $T'\cap V_i=T$, $n\notin T'$,
and $\Gamma[T']$ and $\Gamma[T'^c]$ are connected, being $\Gamma_i[T]$ and $\Gamma_i[V_i\setminus T]$ with
whole components attached; so $T'$ is a pole set of $\Gamma$. The blocks other than $\Gamma_i$ that meet
$T'$ lie inside $T'$; summing the block scores,
$\sum_{v\in T'}w_v=\sum_{v\in T}w^{(i)}_v+\sum_{\Gamma_j\subseteq T'}m(\Gamma_j)$ and
$m(\Gamma[T'])=m(\Gamma_i[T])+\sum_{\Gamma_j\subseteq T'}m(\Gamma_j)$, so
$\ell^{(i)}_T(w^{(i)})=\ell_{T'}(w)\ne0$. Then \ref{B:boundary} for $\Gamma_i$ gives
$\corank G_i(w^{(i)})=\length(F^{(i)}_{w^{(i)}}\cap\partial V_{\Gamma_i})=\Delta_i$.
\end{proof}

With another choice of normalised item in a block, $w^{(i)}$ can lie on a pole hyperplane of the block
while $w$ lies on none of $\Gamma$; Theorem~\ref{thm:blocks}(b) is stated with lengths so as not to
depend on that choice.

The product structure also governs the real solutions and their signs.

\begin{proposition}\label{prop:blockreal}
Let $\Gamma$ be connected with positive weights and blocks $\Gamma_1,\dots,\Gamma_k$, let $w$ be a real score
vector and $w^{(i)}$ its block scores.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The real solutions over $w$ correspond bijectively to the tuples of real solutions of the blocks over
the $w^{(i)}$, and at corresponding points $\det J_W=\prod_i\det J_{W^{(i)}}$. So the number of real
solutions is the product of the numbers for the blocks, a solution is nondegenerate exactly when its
components are, and, where all real solutions are nondegenerate, the sum of $\sgn\det J_W$ over them is the
product of the sums for the blocks.
\item $w\in Z^\circ$ if and only if each $w^{(i)}$ lies inside the polytope of scores of $\Gamma_i$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The isomorphism of Theorem~\ref{thm:blocks}(a) is $p\mapsto(p|_{E_i})_i$, defined over $\R$ in both
directions, and by \ref{B:toric} a point is off the boundary exactly when each component is. Through
$\phi$ and the $\phi_i$, whose inverses are products of the ratios $(1-p_e)/p_e$, the solutions over $w$
in $\mathcal M_\Gamma$ correspond to the tuples of solutions of the blocks, real to real; in strengths,
$\theta$ restricts to each $V_i$. The weights $k_e=m_ep_e(1-p_e)$ of $J_W$ depend only on $p_e$. A
spanning subgraph of $\Gamma$ is a tree exactly when its intersection with each block is a spanning tree of
the block: every cycle lies in a block, and $\sum_i(|V_i|-1)=n-1$. So the sum over spanning trees factors,
$\det J_W=\prod_i\det J_{W^{(i)}}$, with each block's determinant independent of its normalised item. The
rest follows by distributivity.
(b) $Z^\circ$ is the set of score vectors of positive solutions \cite[Theorem~1.2(b)]{G}, and a solution is
positive exactly when every $p_e$ lies in $(0,1)$, that is, when each block component is positive.
\end{proof}

\begin{corollary}\label{cor:allreal}
Let every block of $\Gamma$ be a cycle, a single edge, $K_4$ minus an edge, or $K_4$. Then there are
positive weights and a score vector inside the polytope at which all $\beta(\Gamma)$ solutions are real and
nondegenerate. For instance, a chain of $k$ triangles, each sharing one item with the next, has $2k+1$
items and $\beta=3^k$; with the weights $1,8,64$ and the block scores of Theorem~\ref{thm:cyclereal} on
each triangle all $3^k$ solutions are real at a point of $Z^\circ$, while at $w_c$ only one is.
\end{corollary}

\begin{proof}
Take on each block weights and an interior block score vector at which all its solutions are real and
nondegenerate: Theorem~\ref{thm:cyclereal} for a cycle; for a single edge $uv$ any $0<w_u<m_{uv}$, where the
one solution $p=w_u/m_{uv}$ is real with $k=m_{uv}p(1-p)>0$; \cite[Example~5.9]{B} for $K_4$ minus an edge;
Example~\ref{ex:thirteen} for $K_4$. By Lemma~\ref{lem:blockscores} they are the block scores of one score
vector $w$, which lies in $Z^\circ$ by Proposition~\ref{prop:blockreal}(b) and has $\prod_i\beta_i=\beta(\Gamma)$
real nondegenerate solutions by (a). At $w_c$ use Proposition~\ref{prop:identity}.
\end{proof}

\begin{example}\label{ex:k23}
The blocks of Corollary~\ref{cor:allreal} are not the only ones with this property. Let $\Gamma=K_{2,3}$ with
unit weights, the items $1,2$ each joined to $3,4,5$, and $w=(\frac1{20},\frac{59}{20},1,1,1)$. Scale the
strengths by $\theta_1=1$. On the complement of the arrangement the equation of an item $l\in\{3,4,5\}$,
$\theta_l/(\theta_l+1)+\theta_l/(\theta_l+\theta_2)=1$, is $\theta_l^2=\theta_2$; the equation of item $1$ is
$\sum_l1/(1+\theta_l)=\frac1{20}$, and that of item $2$ follows. If $\theta_3=\theta_4=\theta_5=r$, then $r=59$:
a positive solution, so $w\in Z^\circ$. If two of them are $r$ and the third is $-r$, then
$(3-r)/(1-r^2)=\frac1{20}$, that is $r^2-20r+59=0$, $r=10\pm\sqrt{41}$: six more solutions. The seven are real
and distinct, and $\beta(K_{2,3})=|P'(0)|=7$ for the chromatic polynomial $P=x(x-1)^3+x(x-1)(x-2)^3$
\cite[Lemma~2.3]{G}; so by \ref{B:finite} they are all the solutions, and each is nondegenerate.
\end{example}

The example is the first of a family in which one block on $k+2$ items has, for suitable weights, $2^k-1$ real
solutions.

\begin{proposition}\label{prop:k2k}
Let $k\ge2$ and $\Gamma=K_{2,k}$, the items $1,2$ each joined to the items $l=3,\dots,k+2$, with weights
$m_{1l}=m_{2l}=\mu_l>0$. Put $M=\sum_l\mu_l$ and $S_\sigma=\sum_l\sigma_l\mu_l$ for a sign vector
$\sigma\in\{\pm1\}^k$, let $0<a<M$, and let $w=(a,M-a,\mu_3,\dots,\mu_{k+2})$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $w\in Z^\circ$. Scaled by $\theta_1=1$, the solutions over $w$ are the positive one,
$\theta=(1,r^2,r,\dots,r)$ with $r=(M-a)/a$, and, for each of the $2^{k-1}-1$ pairs $\pm\sigma$ of nonconstant
sign vectors, the points $\theta=(1,r^2,\sigma_3r,\dots,\sigma_{k+2}r)$ for the roots $r$ of
\begin{equation}\label{eq:k2k}
ar^2-S_\sigma r+M-a=0 .
\end{equation}
Here $(-\sigma,-r)$ gives the same point as $(\sigma,r)$, and there is no other coincidence.
\item If $S_\sigma^2\ne4a(M-a)$ for every nonconstant $\sigma$, there are $2^k-1=\beta(\Gamma)$ solutions, all
nondegenerate, and the number of real ones is $1+2N$, where $N$ is the number of pairs $\pm\sigma$ of
nonconstant sign vectors with $S_\sigma^2>4a(M-a)$.
\item For $\mu_l=2^{l-3}$, so that $M=2^k-1$, the numbers $|S_\sigma|$ for the pairs of nonconstant sign vectors
are $1,3,\dots,M-2$, each once. So with these weights the number of real solutions is $2^k-1$ when $4a(M-a)<1$,
and as $a$ increases to $M/2$ it takes every odd value down to $1$. For unit weights and odd $k$ all $2^k-1$
solutions are real when $4a(k-a)<1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Scale by $\theta_1=1$. As in Example~\ref{ex:k23}, on the complement of the arrangement the equation of an
item $l\ge3$, $\theta_l/(\theta_l+1)+\theta_l/(\theta_l+\theta_2)=1$, is $\theta_l^2=\theta_2$. So with $r$ a
square root of $\theta_2$ we have $\theta_l=\sigma_lr$ for a sign vector $\sigma$, and $(\sigma,r)$ is
determined by $\theta$ up to the common change of sign; such a point is in $\mathcal M_\Gamma$ exactly when
$r\ne0$ and $r\ne-\sigma_l$ for all $l$. The equation of item $1$ is $\sum_l\mu_l/(1+\sigma_lr)=a$, and that of
item $2$ follows, the scores adding up to $2M$. For constant $\sigma$ we may take every $\sigma_l=1$: then
$M/(1+r)=a$, so $r=(M-a)/a>0$, a positive solution, and $w\in Z^\circ$ \cite[Theorem~1.2(b)]{G}. For
nonconstant $\sigma$ we have $r\ne\pm1$, and as $1/(1+\sigma_lr)=(1-\sigma_lr)/(1-r^2)$ the equation is
$(M-S_\sigma r)/(1-r^2)=a$, that is \eqref{eq:k2k}; conversely a root of \eqref{eq:k2k} is not $0$, as $a\ne M$,
and not $\pm1$, where the left side is $M\mp S_\sigma>0$.

(b) Under the hypothesis each equation \eqref{eq:k2k} has two roots, so by (a) there are $1+2(2^{k-1}-1)$
solutions. The chromatic polynomial of $\Gamma$ is $P=x(x-1)^k+x(x-1)(x-2)^k$, so $\beta(\Gamma)=|P'(0)|=2^k-1$
\cite[Lemma~2.3]{G}. The fibre over $w$ has length $\beta(\Gamma)$ \ref{B:finite}, so each of its $2^k-1$
points has length $1$: every solution is nondegenerate. A solution is real exactly when $r$ is, and the roots of
\eqref{eq:k2k} are real exactly when $S_\sigma^2\ge4a(M-a)$.

(c) By binary expansion, $\sum_l\sigma_l2^{l-3}=2\sum_{\sigma_l=1}2^{l-3}-M$ takes each odd value from $-M$ to
$M$ once, the values $\pm M$ for constant $\sigma$. As $a$ runs over $(0,M/2]$, $4a(M-a)$ runs over
$(0,M^2]$. For unit weights and odd $k$ every $S_\sigma$ is an odd integer.
\end{proof}

The graph $K_{2,k}$ is one block, so these solutions are not products over smaller graphs: inside the polytope
the number of real solutions of a single block can grow exponentially with its number of items. By
Proposition~\ref{prop:blockreal}, the graphs $K_{2,k}$ may be added to the blocks allowed in
Corollary~\ref{cor:allreal}.

Adding the comparison of the two items joined to all the others gives a second family of this kind, $k$
triangles on a common edge, which contains both examples of \cite[Example~5.9]{B}.

\begin{proposition}\label{prop:book}
Let $k\ge1$, and let $\Gamma$ be the graph on $k+2$ items in which the items $k+1$ and $k+2$ are compared with
each other and with every item $l\le k$. Let $m_{l,k+1}=\frac1k$, $m_{l,k+2}=\frac{10}k$ for $l\le k$,
$m_{k+1,k+2}=100$, and $w=(\frac5k,\dots,\frac5k,98,8)$. Then $w\in Z^\circ$, $\beta(\Gamma)=2^{k+1}-1$, and all
$2^{k+1}-1$ solutions over $w$ are real and nondegenerate. They lie in $2^k$ chambers: one in the positive
orthant, and for each nonempty set $N$ of items $l\le k$ two in the chamber
\[
C_N=\{t\in\R^{k+1}:\ t_{k+1}>0,\quad -t_{k+1}<t_l<-1\ (l\in N),\quad t_l>0\ (l\notin N,\ l\le k)\},
\]
with opposite signs of $\det J_W$. So $\det J_W$ is positive at $2^k$ of the solutions and negative at $2^k-1$.
\end{proposition}

\begin{proof}
Write $y=t_{k+1}$ and $x_l=t_l$ for $l\le k$. On the complement of the arrangement the equation of an item
$l\le k$, $\frac1k\,x_l/(x_l+y)+\frac{10}k\,x_l/(x_l+1)=\frac5k$, is
\begin{equation}\label{eq:book}
q_y(x_l)=0,\qquad q_y(x)=6x^2+(5y-4)x-5y,
\end{equation}
the quadratic of \cite[Example~5.9]{B}. The equation of item $k+1$ is
\begin{equation}\label{eq:bookhub}
\frac{100y}{y+1}+\frac1k\sum_{l\le k}\frac{y}{y+x_l}=98,
\end{equation}
and that of item $k+2$ follows, the scores adding up to $m(\Gamma)=111$.

Let $y>1$ be real. Then $q_y(0)=-5y<0$, $q_y(-1)=10(1-y)<0$ and $q_y(-y)=y(y-1)>0$, so $q_y$ has two real
roots $x_-(y)<x_+(y)$, continuous in $y$, with
\[
-y<x_-(y)<-1<0<x_+(y).
\]
For a set $N$ of $r$ items $l\le k$, put $x_l=x_-(y)$ for $l\in N$ and $x_l=x_+(y)$ for $l\notin N$. This is a
point of $\mathcal M_\Gamma(\R)$, since $y$, $y+1$, $x_l$, $x_l+y$ and $x_l+1$ are not zero. The set $C_N$ is
not empty, and it is the set of points at which the linear forms $t_{k+1}$, $t_{k+1}+1$, $t_l+t_{k+1}$ are
positive and $t_l$, $t_l+1$ are negative for $l\in N$ and positive for the other $l\le k$; so $C_N$ is a
chamber, $C_\emptyset$ is the positive orthant, and the point lies in $C_N$. By \eqref{eq:book} and \eqref{eq:bookhub} it is a solution
over $w$ exactly when
\[
F_r(y)=\frac{100y}{y+1}+\frac{k-r}k\,\frac{y}{y+x_+(y)}+\frac rk\,\frac{y}{y+x_-(y)}-98
\]
vanishes. The function $F_r$ is continuous on $(1,\infty)$, and $0<y/(y+x_+(y))<1$ there.
\begin{itemize}
\item As $y\to1$: the roots of $q_1$ are $\frac56$ and $-1$, so $x_-(y)\to-1$ and $y+x_-(y)\to0$ through
positive values. So $F_r(y)\to+\infty$ if $r\ge1$.
\item At $y=3$: $x_-(3)=-(11+\sqrt{481})/12$ and $3/(3+x_-(3))=(25+\sqrt{481})/4<12$, so
$F_r(3)<75+12-98<0$.
\item As $y\to\infty$: $q_y(1)=2>0$, and $q_y(1-\varepsilon)\to-\infty$ for each fixed $\varepsilon\in(0,1)$, so
$x_+(y)\to1$; and $x_-(y)x_+(y)=-\frac56y$, so $x_-(y)/y\to-\frac56$. So $F_r(y)\to3+5r/k>0$.
\end{itemize}
Hence $F_r$ has a zero in $(3,\infty)$ for every $r$, and for $r\ge1$ another in $(1,3)$. For $N=\emptyset$ this
is a positive solution, so $w\in Z^\circ$ \cite[Theorem~1.2(b)]{G}; for each of the $2^k-1$ nonempty sets $N$
it gives two solutions in $C_N$. The chambers $C_N$ are distinct, so we have found $1+2(2^k-1)=2^{k+1}-1$
solutions.

By \cite[Lemma~2.3]{G}, $\beta(\Gamma)=|Z'(0)|$ for the zero-free chromatic polynomial $Z$ of the all-negative
signed graph on $\Gamma$; by its proof, $Z(2m)$ is the number of colourings of the items by
$\pm1,\dots,\pm m$ in which no two compared items have opposite colours. With $q=2m$: the item $k+1$ has $q$
colours and the item $k+2$ then has $q-1$, one of them equal to the first; if the two colours are equal each
item $l\le k$ has $q-1$ colours left, and otherwise $q-2$. So $Z(q)=q\bigl((q-1)^k+(q-2)^{k+1}\bigr)$ and $|Z'(0)|=2^{k+1}-1$.

The fibre over $w$ has length $\beta(\Gamma)$ \ref{B:finite}, so the $2^{k+1}-1$ solutions found are all of
its points and each has length $1$: every solution is real and nondegenerate, the positive orthant contains
one of them and each $C_N$ with $N\ne\emptyset$ exactly two. By Theorem~\ref{thm:chamber} these two have
opposite signs of $\det J_W$, and at the positive solution $\det J_W>0$.
\end{proof}

For $k=1$ and $k=2$ these are the two examples of \cite[Example~5.9]{B}. The graph is one block for every
$k$, and by Proposition~\ref{prop:blockreal} it may be added to the blocks allowed in
Corollary~\ref{cor:allreal}. The solutions being nondegenerate, all of them stay real for weights and score
vectors near these. The proposition does not reach the round robin on five or more items.

\subsection{Which odd numbers occur, and the monodromy group}\label{sec:interval}

On a cycle every odd number of real solutions up to $\beta$ occurs inside the polytope for suitable weights
(Theorem~\ref{thm:cyclereal}). For a $2$-connected graph and fixed generic weights, the numbers that occur at interior points where all
solutions are simple form an interval of odd numbers starting at $1$. In this subsection $\Gamma$ is a simple $2$-connected graph on $[n]$,
$n\ge3$, with edge set $E$, the weights $m\in\C^E$ are allowed to vary, and $r=n-1$, $N=|E|+r$. We write $W_m$
for the score map with weights $m$, $\ell_U(m,w)$ for $\ell_U(w)$, and $H_U(m)$ for the hyperplane of score vectors
on which it vanishes. Throughout this subsection $U$ ranges over $\emptyset\ne U\subsetneq[n]$
unless restricted further. Call a score vector $w$ \emph{regular} for $m$ if the fibre $F_w$ consists of $\beta(\Gamma)$
distinct points of $\mathcal M_\Gamma$. For $w\in Z^\circ$ regular, the number of real solutions is odd
(\ref{B:sig}); let $R_m$ be its largest value over the regular points of $Z^\circ$.

\begin{theorem}\label{thm:interval}
There is a proper Zariski-closed subset $\Sigma\subset\C^E$ such that for all positive weights $m\notin\Sigma$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item every odd number from $1$ to $R_m$ is the number of real solutions at some regular point of
$Z^\circ$;
\item the monodromy group of the $\beta(\Gamma)$ solutions over the regular score vectors is the full
symmetric group.
\end{enumerate}
Moreover, if $R$ is the largest number of real solutions at a regular interior score vector over all
positive weights, every odd number from $1$ to $R$ occurs as such a number for one generic $m$.
If $\Gamma$ is connected with blocks $\Gamma_1,\dots,\Gamma_k$, the numbers of real solutions at regular
interior points are the products of numbers of the blocks (Proposition~\ref{prop:blockreal}); for two
triangles sharing an item they lie in $\{1,3,9\}$.
\end{theorem}

\begin{proof}
\emph{Step 1: the tree polynomial is irreducible.} Let $\Psi(k)=\sum_T\prod_{e\in T}k_e$, the sum over the
spanning trees, a polynomial in variables $k_e$, $e\in E$; by Section~\ref{sec:setting}, $\det J_W=\Psi(k)$ at
$k_e=m_ep_e(1-p_e)$. That $\Psi$ is irreducible is the graphic case of the theorem of Denham, Schulze and Walther
that the configuration polynomial of a realization of a matroid of positive rank is irreducible exactly when the
matroid is connected \cite[Proposition~3.8, with Proposition~3.16 for graphs]{DSW}; the cycle matroid of a
loopless graph without isolated vertices on at least three vertices is connected exactly when the graph is
$2$-connected. We include the short proof. $\Psi$ is homogeneous of degree $r$ and of degree exactly one in every
$k_e$ (every edge lies in a spanning tree). If $\Psi=gh$ with $g,h$ nonconstant, then $g$ and $h$ are homogeneous
and, $\Psi$ being multiaffine, the variables split as $E=E_1\sqcup E_2$ with $g\in\C[k_{E_1}]$,
$h\in\C[k_{E_2}]$, both sets nonempty. Every monomial of $\Psi$ is a product of one of $g$ and one of $h$, so
$|T\cap E_1|=\deg g$ for every spanning tree $T$. Let $e\in E_1$, $f\in E_2$; as $\Gamma$ is $2$-connected they
lie on a common cycle $Z$. Extend the path $Z\setminus e$ to a spanning tree $T\ni f$, $T\not\ni e$; then $T-f+e$
is a spanning tree, and $|T\cap E_1|$ changes by one. This contradiction shows that $\Psi$ is irreducible over
$\C$, in particular squarefree.

\emph{Step 2: the critical divisor.} Let $\Omega\subset\C^E$ be the open set of weights of
\cite[Theorem~4.1]{B} ($m_e\ne0$, and $m(F)\ne0$ for the bipartite edge sets $F$ of minimum degree two),
which contains the positive orthant, and consider
\[
\Phi:\Omega\times\mathcal M_\Gamma\to\C^E\times\C^r,\qquad (m,t)\mapsto\bigl(m,W_m(t)_1,\dots,W_m(t)_r\bigr).
\]
In the logarithmic coordinates $u=\log t$ its Jacobian is block triangular with blocks $I$ and $J_W=L(k)$, the
Laplacian with edge weights $k_e=m_ep_e(1-p_e)$ with the row and column of $n$ deleted; so $\det d\Phi=\Psi(k)$.
On $\{m_e\ne0\}\times\mathcal M_\Gamma$ the change $(m,t)\mapsto(k,t)$ is an isomorphism, since $p_e(1-p_e)\ne0$
there. Hence the critical locus $\cC=\{\Psi(k)=0\}$ is reduced and irreducible, and so is
$\cC^\circ=\cC\cap(\Omega\times\mathcal M_\Gamma)$, which is nonempty and dense in $\cC$: for fixed $t$ the
complement of $\Omega$ is a finite union of hyperplanes in $k$, and the irreducible hypersurface $\{\Psi=0\}$ of
degree $r\ge2$ lies in none of them. By \cite[Theorem~4.1]{B} every fibre of $\Phi$ is finite, so
$\mathcal E=\overline{\Phi(\cC^\circ)}$ is an irreducible hypersurface of $\C^N$.

\emph{Step 3: a general critical point.} Each $\partial\Psi/\partial k_e$ is a nonzero polynomial of degree
$r-1$, not divisible by $\Psi$; so on a dense open subset of $\cC^\circ$ all of them are nonzero. Since
$\partial\Psi/\partial k_e=b_e^T\operatorname{adj}(L)\,b_e$ with $b_e=e_i-e_j$ for $e=ij$ ($e_n=0$), the adjugate
is nonzero there, $L$ has corank one, and $\operatorname{adj}L=\alpha vv^T$ with $\alpha\ne0$ and $v$ spanning
$\ker L$. Extending $v$ by $v_n=0$, $\partial\Psi/\partial k_e=\alpha(v_i-v_j)^2$; so $v_i\ne v_j$ on every edge.

\emph{Step 4: one critical preimage.} Let $\cC^g\subset\cC^\circ$ be the dense open set where Step~3 applies,
$d\Psi\ne0$, and $d(\Phi|_{\cC})$ is invertible (generic smoothness of the dominant map $\cC^\circ\to\mathcal E$
in characteristic zero). At $x\in\cC^g$, $d\Phi_x$ has rank $N-1$ and its image contains
$d(\Phi|_{\cC})(T_x\cC)$, so $\Phi(\cC)$ near $x$ is a smooth hypersurface germ with tangent space
$\operatorname{im}d\Phi_x$. A covector $(\mu,\nu)$ vanishing on $\operatorname{im}d\Phi_x$ satisfies $\nu^TL=0$,
so $\nu\propto v$; with $\nu=v$, as $\partial W_i/\partial m_e=p_e$ and $\partial W_j/\partial m_e=1-p_e$ for $e$
oriented from $i$ to $j$,
\[
\mu_e=-v_j-(v_i-v_j)\,p_e .
\]
So the conormal line recovers every $p_e=-(\mu_e+v_j)/(v_i-v_j)$, hence $t$, and $m$ is a coordinate of the image.
Let $\mathcal E^g\subset\mathcal E$ be the set of smooth points $y$ of $\mathcal E$ in $\Phi(\cC^\circ)$ with
$\Phi^{-1}(y)\cap\cC^\circ\subset\cC^g$ and $\ell_U(y)\ne0$ for all $U$. Its complement
$\mathcal E^b=\mathcal E\setminus\mathcal E^g$ lies in a proper closed subset of $\mathcal E$: it is contained in
the union of $\operatorname{Sing}\mathcal E$, $\overline{\Phi(\cC^\circ\setminus\cC^g)}$,
$\mathcal E\setminus\Phi(\cC^\circ)$ and the $\mathcal E\cap\{\ell_U=0\}$, each of dimension at most $N-2$. For
the last, write $p_{e,U}$ for the coordinate $p_{e,i}$ of the end $i\in U$ of an edge $e\in\delta U$; for fixed $t$,
\[
\ell_U\circ\Phi=-\sum_{e\in\delta U}m_ep_{e,U}=-\sum_{e\in\delta U}\frac{k_e}{1-p_{e,U}}
\]
is a linear form in $k$ with nonzero coefficients on the edges leaving $U$, and the irreducible hypersurface
$\{\Psi=0\}$ of degree $r\ge2$ lies in no hyperplane, so $\ell_U\circ\Phi$ does not vanish identically on $\cC$;
Steps~6 and~9 use this. For $y\in\mathcal E^g$ every critical preimage gives a branch equal to the germ of
$\mathcal E$ at $y$, so all critical preimages have the conormal of $\mathcal E$ at $y$ and coincide: $y$ has
exactly one critical preimage. Since the score part of the conormal is $v\ne0$, the tangent hyperplane
$T_y\mathcal E$ contains, for every $\delta m$, a direction $(\delta m,\ast)$; so $\mathcal E$ is transverse to the
slices $\{m=\text{const}\}$ at $y$, and $\mathcal E_m=\mathcal E\cap(\{m\}\times\C^r)$ is smooth at the points of
$\mathcal E_m\setminus\mathcal E^b_m$, where $\mathcal E^b_m=\mathcal E^b\cap(\{m\}\times\C^r)$.

\emph{Step 5: simple folds.} At $x\in\cC^g$ the kernel of $d\Phi_x$ is spanned by $(0,v)$ and is not tangent to
$\cC$, since $d(\Phi|_{\cC})$ is injective; as $T_x\cC=\ker d\Psi_x$, this says $d\Psi_x(0,v)\ne0$. This gives a
fold in every dimension; for maps of the plane the criterion is Whitney's \cite{Whitney}. Let $F$ be a holomorphic
map between open subsets of $\C^d$, or a real-analytic one between open subsets of $\R^d$, whose differential at
$x$ has corank one with kernel spanned by $\kappa$, and suppose that $\det dF=g\,\psi$ near $x$ with $g$ a unit and
$d\psi_x(\kappa)\ne0$. Choose a linear projection $\pi$ of the target onto a space of dimension $d-1$ that is
injective on $\operatorname{im}dF_x$, a linear form $\lambda$ completing it to coordinates of the target, and a
linear coordinate $u$ on the source with $du(\kappa)\ne0$. Then $(z,u)$ with $z=\pi\circ F$ are local
coordinates at $x$, and in them $F(z,u)=(z,h(z,u))$ with $h=\lambda\circ F$. The Jacobian determinant is $h_u$
times a unit, so the critical equation is $h_u=0$, and $h_u$ is a unit times $\psi$; as $\partial/\partial u$
spans the kernel at $x$, reducedness and transversality ($d\psi_x(\kappa)\ne0$) give $h_{uu}(x)\ne0$. By the
implicit function theorem the critical locus is a graph $u=\gamma(z)$. Translate it to zero, replacing $u$ by
$u-\gamma(z)$, and subtract its image, replacing $h$ by $h(z,u)-h(z,\gamma(z))$, a change of coordinates of the
target that keeps $z$. Then $h(z,0)=h_u(z,0)=0$, so $h=u^2e(z,u)$ with $e$ analytic and
$e(z,0)=\frac12h_{uu}\ne0$: the last coordinate is $u^2$ times an analytic unit. Over $\C$, $s=u\sqrt e$ gives
$F=(z,s^2)$; over $\R$, $s=u\sqrt{|e|}$ gives $F=(z,\pm s^2)$, so over a real target point near $F(x)$ off the
image of the critical locus the two preimages near $x$ are real on one side of it and complex conjugate on the
other. We apply this to $\Phi$ in the coordinates $(m,\log t)$, with $\psi=\Psi(k)$ and $\kappa=(0,v)$; and, as
the kernel lies in the slice $\{m=\text{const}\}$ and $d\Psi(0,v)\ne0$, also to $W_m$ in the coordinates $\log t$,
with $\psi$ the restriction of $\Psi(k)$ to the slice. So for $y\in\mathcal E^g$ with $m$ positive the fibre of
$W_m$ over $y$ has one point of length two, and $\beta(\Gamma)-2$ simple points by flatness
(\cite[Theorem~4.5]{B}; $y$ lies on no $H_U$).

\emph{Step 6: generic weights.} As $\mathcal E^b$ lies in a closed set of dimension at most $N-2$, there is a
proper closed $\Sigma_1\subset\C^E$ off which $\mathcal E^b_m$ has dimension at most $r-2$, and a proper closed
$\Sigma_2$ off which the hyperplane $H_U(m)$ is not contained in $\mathcal E_m$ for any $U$ (as
$\dim(\mathcal E\cap\{\ell_U=0\})\le N-2$). Put $\Sigma=\Sigma_1\cup\Sigma_2\cup(\C^E\setminus\Omega)$. For
$m\notin\Sigma$ the points of the score space $\C^r$ over which $W_m$ has a nonreduced fibre in
$\mathcal M_\Gamma$ lie in $\mathcal E_m$, and every point of $\mathcal E_m\setminus\mathcal E^b_m$ is as in
Steps~4 and~5.

\emph{Step 7: real counts.} Let $m\notin\Sigma$ be positive, $w_1\in Z^\circ$ regular with $R_m$ real
solutions, and $w_0$ regular with $\|w_0-w_c\|_\infty<\lambda_2/(2n)$, which has one real solution
(Theorem~\ref{thm:spectral}). The real points of $\mathcal E^b_m$ lie in a semialgebraic set of dimension at most
$r-2$; perturbing $w_0,w_1$ within their (open) regular regions, the segment $[w_0,w_1]\subset Z^\circ$ avoids it
and meets the real hypersurface $\mathcal E_m(\R)$ in finitely many points, transversally. Off these points the
real count is locally constant along the segment: the fibre is reduced, and for $w\in Z^\circ$ no solution
reaches the boundary of $V_\Gamma$ (\ref{B:toric}, as $\ell_U(w)<0$) or leaves every compact set
(\ref{B:finite}). At a crossing $y$ the unique double point is real, since its conjugate is a double point over
the same real $y$; by the real form of the fold of Step~5 the two nearby solutions are real on one side and
conjugate on the other, while the
$\beta-2$ simple ones keep their type. The count therefore changes by exactly two at each crossing, starts at
$1$ and ends at $R_m$, and takes every odd value in between.

\emph{Step 8: varying weights.} Let $(m_0,w_0)$ attain $R$. Regularity is open in $(m,w)$, and near a regular
point the $\beta$ simple solutions continue by the implicit function theorem and exhaust the fibre of each
nearby positive $m$ (length $\beta$, \ref{B:finite}); so the real count is $R$ on a neighbourhood, which
contains $(m,w)$ with $m\notin\Sigma$ positive and $w\in Z^\circ$. There $R_m=R$, and (a) applies.

\emph{Step 9: monodromy.} Let $m\notin\Sigma$ be positive, and let $U$ run over the sets with $\Gamma[U]$ and
$\Gamma[U^c]$ connected, which index the boundary divisors $D_U$ (\ref{B:toric}). The finite flat map
$\Wb:V_\Gamma\to\C^r$ is étale over $\C^r\setminus\bigl(\mathcal E_m\cup\bigcup_UH_U(m)\bigr)$. Over a general
point of each $H_U(m)$ it is still étale: the points of the fibre on $D_U$ are simple \cite[Theorem~4.5]{B}, and
the others are simple because $H_U(m)\not\subset\mathcal E_m$. So the meridians of the $H_U(m)$ act trivially. A
general complex line meets $\mathcal E_m$ transversally, at points of $\mathcal E_m\setminus\mathcal E^b_m$ only,
where the local monodromy of a fold is a transposition, and by the Lefschetz--Zariski theorem the loops of such a
line generate the fundamental group of the complement. The covering is connected, $V_\Gamma$ being irreducible,
so the monodromy group is transitive and generated by transpositions, hence the full symmetric group.

\emph{Blocks.} This is Proposition~\ref{prop:blockreal}(a). For two triangles the block counts are $1$ or $3$.
\end{proof}

For two triangles sharing an item, $3$ requires one triangle and $9$ requires both triangles to admit a point
with three real solutions; with unit weights the triangle has one real solution at every interior point
(Section~\ref{sec:real}, after Theorem~\ref{thm:spectral}), so only $1$ occurs. The jump from $3$ to $9$ happens at one wall crossing, where three
pairs of solutions coalesce at once: along a segment on which one block keeps three real solutions while the
other crosses a simple root of its discriminant. For an exact instance (Appendix~\ref{sec:comp}), with weights
$1,8,64$ on the edges $12,13,23$ and on $34,35,45$, on one segment from near the centre the block $\{3,4,5\}$
passes from one to three real solutions at a simple root $s\approx0.68235$ of its discriminant and the block
$\{1,2,3\}$ at a simple root $s\approx0.77906$ of its own, the only root of either discriminant near it; the count
reads $1,3,9$. Parts (a) and (b) of Theorem~\ref{thm:interval} do not apply here, the graph not being $2$-connected: the critical
divisor $\{\Psi=0\}$ is reducible,
$\Psi$ being the product of the polynomials of the blocks, and Steps~3--5 fail.

The theorem gives no explicit description of $\Sigma$. It does not say whether a given $m$, for instance unit
weights, is generic.

Besides Step~1, parts of the argument have relatives in the literature. The hypersurface $\mathcal E$ is the cone over the logarithmic discriminant of
Kayser, Kretschmer and Telen \cite{KKT} for the complement of the arrangement in $\mathbb P^{n-1}$; their
irreducibility theorem \cite[Theorem~6.1]{KKT} uses the substitution of Step~2, but its uniformity hypothesis
fails already for the triangle. The recovery of the critical point from the conormal in Step~4 is the analogue
of the inversion formula of Goertz, Sturmfels and Telen \cite[Theorem~3.2]{GST}, whose irreducibility theorems
let the coefficients vary as well and so do not apply directly. Step~9 is Harris's argument \cite{Harris}: an
irreducible incidence with simple branching has the full symmetric group as monodromy.

For rational weights the monodromy group can be determined exactly, by an argument that does not use
Theorem~\ref{thm:interval}.

\begin{example}\label{ex:galois}
Let $m$ have positive rational entries, and let $y=1/\bigl(\prod_it_i\prod_{ij\in E}(t_i+t_j)\bigr)$, a regular function on
$\mathcal M_\Gamma$. Off the hyperplanes $H_U(m)$ the fibre lies in $\mathcal M_\Gamma$ (\ref{B:toric}); let
$P(w;Y)$ be the characteristic polynomial of multiplication by $y$ on its coordinate ring, of degree $\beta$ by
\ref{B:finite}, with coefficients regular off the $H_U(m)$. Let $A_m$ and $G_m$ be its Galois groups over $\Q(w)$
and $\overline\Q(w)$, using a coordinate that separates the fibre at the two test points below ($y$ does in every
case below). Then $G_m$ is the monodromy group of the solutions over the regular score vectors (the geometric Galois group of a
generically separating coordinate is the monodromy group \cite{Harris}), and
$G_m\trianglelefteq A_m$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item If $P(w_0;Y)$ is squarefree of degree $\beta$ at a rational regular $w_0$, then
$\operatorname{Gal}(P(w_0;Y)/\Q)$ embeds in $A_m$ (a decomposition group at an unramified specialization); if it
is $S_\beta$, then $A_m=S_\beta$. For prime $\beta$ this holds if $P(w_0;Y)$ is irreducible modulo some prime (a
$\beta$-cycle) and the group contains a transposition: a power of a Frobenius element of cycle type
$(2,\text{odd},\dots,\text{odd})$, or complex conjugation when exactly $\beta-2$ roots are real.
\item If two regular real points of $Z^\circ$ in the same slice, at both of which $y$ separates the fibre,
have numbers of real solutions differing by $2\bmod4$, the sign of $\operatorname{disc}_YP$,
which is $(-1)^{\#\text{nonreal pairs}}$ at those two points,
changes along the segment joining them. Restricted to that line, $\operatorname{disc}_YP$ then has a zero or pole
of odd order (its coefficients are regular off the $H_U(m)$, so poles can only lie there, and the segment stays in
$Z^\circ$); so it is not $F^2$ with $F\in\overline\Q(w)$, whose restriction to a line has zeros and poles of even
order only. Hence $\operatorname{disc}_YP$ is not a square in $\overline\Q(w)$, and $G_m\not\subset A_\beta$.
\item For $\beta\ne4$ the normal subgroups of $S_\beta$ are $1$, $A_\beta$ and $S_\beta$, so (1) and (2) give
$G_m=S_\beta$.
\end{enumerate}
This was carried out exactly for $K_3$, $C_4$, $C_5$, $K_4$ minus an edge and $K_4$, where $\beta=3,3,5,7,13$ is
prime, at one rational $m$ each with widely spread weights; for $K_4$,
$(m_{12},m_{13},m_{14},m_{23},m_{24},m_{34})=(\frac{435189}{500000},\frac3{200000},\frac{13}{250000},
\frac{1251}{250000},\frac{2348511}{1000000},\frac{793}{500000})$, and the others are in the files that accompany
the paper. At a rational $w_0$ near the centre, $P(w_0;Y)$ is irreducible over $\Q$ of degree $\beta$, with one
real root; among its factorizations modulo $2000$ primes of good reduction there are a $\beta$-cycle and a cycle
type that gives a transposition ($2+1$, $2+1$, $3+2$, $3+2+1+1$ and $11+2$); and a second regular point of
$Z^\circ$ in the same slice has three real solutions. So $G_m=S_\beta$ for these five choices of $m$.
\end{example}

The same argument works on a line of score vectors, and then needs no generic choice of weights.

\begin{example}\label{ex:linemonodromy}
Take the weights of Example~\ref{ex:thirteen} and the line $w(q)=(1-q)\,w_c+q\,w$, $q\in\C$, through the centre and
the score vector $w$ of that example. The monodromy group of the $13$ solutions over the regular points of this line
is $S_{13}$; hence so is the monodromy group of the solutions over all regular score vectors, for these weights.
Let $P(q;T)$ be the characteristic polynomial of multiplication by $t_3$ on the coordinate ring of the fibre over
$w(q)$; as in Example~\ref{ex:galois}, its coefficients are rational functions of $q$, regular off the finitely many
$q$ with $w(q)$ on some $H_U$. At $q_0=0.701811$ and at $q_1=1$ the eliminant of $t_3$ is squarefree of degree $13$,
so $t_3$ separates the fibres there, and it has $11$, respectively $13$, real roots (exact computation,
Appendix~\ref{sec:comp}). At $q_0$ it is irreducible over $\Q$ of prime degree with exactly one pair of nonreal
roots, so its Galois group is $S_{13}$ (Example~\ref{ex:thirteen}), and by specialization the Galois group of
$P(q;T)$ over $\Q(q)$ is $S_{13}$. The discriminant of $P$ in $T$ is negative at $q_0$ (one pair of nonreal roots)
and positive at $q_1$ (none), and the segment $[q_0,q_1]$ lies in $Z^\circ$, where it is regular; so, as a rational
function of $q$, it has a zero of odd order there and is not a square in $\C(q)$. The geometric Galois group over
$\C(q)$, normal in $S_{13}$ and not contained in $A_{13}$, is therefore $S_{13}$. It is the monodromy group over the
regular points of the line, which is a subgroup of the monodromy group over all regular score vectors. This uses
neither Theorem~\ref{thm:interval} nor any test of these weights against its exceptional set $\Sigma$.
\end{example}

\subsection{All solutions real for every connected graph}\label{sec:totalreal}

Which numbers of real solutions occur, over all positive weights? For a $2$-connected graph, Theorem~\ref{thm:interval}
reduces this to the largest one. The next theorem shows that it is always $\beta(\Gamma)$. The proof chooses signed
exponents of a logarithmic form, one by one in a fixed order, so that its zeros stay real; this is where unequal
weights enter. Recall that the score equations are the zeros of the logarithmic form
\[
\omega=\sum_{ij\in E}m_{ij}\,\frac{d(t_i+t_j)}{t_i+t_j}-\sum_{i<n}w_i\,\frac{dt_i}{t_i}\qquad(t_n=1),
\]
whose coefficient of $dt_i$ is $(W_i(t)-w_i)/t_i$; the equation of item $n$ follows by summing. When all exponents
of such a form are positive, all its zeros are real, one in each bounded chamber \cite[Lemma~3.2]{G}; here the
exponents $-w_i$ are negative.

For a list $L=(L_1,\dots,L_s)$ of real affine functions on a real affine space $A$, none identically zero (constant
functions and repetitions are allowed), let $b(L)$ be the number of bounded chambers of
$A\setminus\bigcup_i\{L_i=0\}$, with $b(L)=1$ if $\dim A=0$. For $a\in\R^s$ put
$\omega_L=\sum_ia_i\,dL_i/L_i$. A zero of $\omega_L$ on the complement is \emph{nondegenerate} if the derivative
of the vector of coefficients of $\omega_L$, in affine coordinates, is invertible there.

\begin{lemma}\label{lem:exponents}
Let $\mathcal F$ be a finite family of such lists, each of length $s$ on its own real affine space, and fix signs
$\sigma_1,\dots,\sigma_s$ and $0<\rho<1$. There is a nonempty open set of $a\in\R^s$ with $\sgn a_i=\sigma_i$ and
$|a_{i+1}|<\rho|a_i|$ for all $i$ such that for every $L\in\mathcal F$ the form $\omega_L$ has at least $b(L)$
distinct nondegenerate zeros on the complement of its hyperplanes.
\end{lemma}

The lemma does not say in which chambers the zeros lie.

\begin{proof}
Induction on $s$. For $s=0$ a list on a point has the one zero required, and on a space of positive dimension the
empty arrangement has no bounded chamber. Let $s\ge1$, $L\in\mathcal F$ on $A$ of dimension $d$, and let $L'$ be
$L$ without its last function. We sort $L$ into cases and put lists of length $s-1$ into a family $\mathcal F'$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $d=0$: every $L_i$ is a nonzero constant, $\omega_L=0$, and the point is the one zero required.
\item The linear parts of the $L_i$ do not span the dual of the space of directions of $A$: a nonzero direction on
which all of them vanish moves every chamber into itself, so $b(L)=0$.
\item $L_s$ is constant, or $L_s=cL_j$ for some $j<s$ and $c\ne0$: the complement and $b$ are those of $L'$, and
$\omega_L$ is $\omega_{L'}$ with $a_j$ replaced by $a_j+a_s$ (unchanged if $L_s$ is constant). Put $L'$ into
$\mathcal F'$.
\item Otherwise $H=\{L_s=0\}$ is a new hyperplane. If the linear parts of $L_1,\dots,L_{s-1}$ do not span, a
direction on which they vanish is not parallel to $H$, and each chamber of $L$, the part of a chamber of $L'$ on one
side of $H$, contains a ray in that direction or its opposite: $b(L)=0$.
\item In the remaining case $H$ is new and the linear parts of $L'$ span. Let $L''$ be the list of the restrictions
of $L_1,\dots,L_{s-1}$ to $H$; none vanishes identically, as $H$ is new. Then
\[
b(L)=b(L')+b(L'').
\]
Indeed the chambers of $L'$ that miss $H$ are chambers of $L$; the chambers of $L''$ are the nonempty sections
$K\cap H$ of the other chambers $K$ of $L'$, and $H$ cuts such a $K$ into two chambers of $L$. If $K$ is bounded,
both are. If $K$ is unbounded and $K\cap H$ bounded, the
recession cone of $\overline K$, which is pointed as the linear parts span, meets the direction space of $H$ only in
$0$, so the linear part of $L_s$ has one strict sign on its nonzero vectors and exactly one of the two pieces is
bounded. If $K\cap H$ is unbounded, both pieces contain its recession directions. Put $L'$ and $L''$ into
$\mathcal F'$.
\end{enumerate}
By induction there is a nonempty open set $O'$ of $a'=(a_1,\dots,a_{s-1})$, with the signs and ratios required, on
which the conclusion holds for $\mathcal F'$.

\emph{Avoidance.} For $L$ of case (v), the $a'$ for which $\omega_{L'}$ has a zero on $H$ off the other hyperplanes
lie in a proper algebraic subset of $\R^{s-1}$. Indeed, at a fixed point $x\in H$ off the hyperplanes of $L'$ the
vanishing of $\omega_{L'}(x)$ is $d$ linear equations in $a'$ of rank $d$, the linear parts of $L'$ spanning and
the values $L_i(x)$ being nonzero; so the pairs $(x,a')$ form a set of dimension $(d-1)+(s-1-d)=s-2$, even over
$\C$, whose projection lies in a proper algebraic subset. Fix $a'$ in $O'$ off these finitely many subsets.

\emph{Lifting.} Let $a_s$ have the sign $\sigma_s$ and be small. In case (iii) the nondegenerate zeros of $\omega_{L'}$
persist under the change of $a_j$ by the implicit function theorem. In case (v), a chosen zero of $\omega_{L'}$ is
off $H$ and persists in the same way. At a chosen zero $x_0$ of $\omega_{L''}$ take affine coordinates $(u,z)$ with
$z=L_s$, and write $\omega_{L'}=g(u,z)\,du+h(u,z)\,dz$; then $g(u_0,0)=0$, $D_ug(u_0,0)$ is invertible, and
$h(u_0,0)\ne0$ by the avoidance. Off $H$, $\omega_L=0$ is equivalent to
\[
g(u,z)=0,\qquad z\,h(u,z)+a_s=0,
\]
whose derivative in $(u,z)$ at $(u_0,0)$, for $a_s=0$, is block triangular with diagonal blocks $D_ug(u_0,0)$ and
$h(u_0,0)$. So for small $a_s\ne0$ there is a solution near $(u_0,0)$ with $z\,h=-a_s\ne0$, hence $z\ne0$: a zero
of $\omega_L$, nondegenerate because at it the derivative of the system is that of the coefficients of $\omega_L$
multiplied by $\operatorname{diag}(1,z)$. The zeros obtained have distinct limits, so they are distinct for small
$a_s$, and their number is $b(L')+b(L'')=b(L)$. Choose $a_s$ small enough for every $L\in\mathcal F$ and, if $s\ge2$, with
$|a_s|<\rho|a_{s-1}|$. All these zeros persist on a neighbourhood of $(a',a_s)$, which gives the open set.
\end{proof}

\begin{theorem}\label{thm:totalreal}
Let $\Gamma$ be a connected graph on $n\ge2$ items. There is a nonempty open set of pairs $(m,w)$, with $m$ positive
weights and $w$ a score vector, such that $w\in Z^\circ$ and all $\beta(\Gamma)$ solutions of $W(t)=w$ are real and
simple; exactly one of them is positive. The set contains integral pairs that are the numbers of comparisons and the
scores of a record of comparisons in which, on every edge, each of the two items wins at least once.
\end{theorem}

\begin{proof}
Number the items $v_1=n,v_2,\dots,v_n$ so that every $v_k$, $k\ge2$, is joined to an earlier item, for instance by
growing a spanning tree from $n$. In the coordinates $t$ (with $t_n=1$) take the list of functions: for
$k=2,\dots,n$, first the edge functions $t_{v_i}+t_{v_k}$, $i<k$, $v_iv_k\in E$, in any order, then the coordinate
function $t_{v_k}$. Give the edge function of $e$ the exponent $m_e>0$ and the coordinate function of $v_k$ the
exponent $-w_{v_k}<0$, and put $w_n=m(\Gamma)-\sum_{k\ge2}w_{v_k}$. The hyperplanes are those of the arrangement
$\cD_\Gamma$ in $\R^{n-1}$, which has $\beta(\Gamma)$ bounded chambers \cite[Theorem~1.2]{G}, and the form
$\omega_L$ is the form $\omega$ above. Apply Lemma~\ref{lem:exponents} to this one list with $\rho=\frac13$. Its
open set gives pairs $(m,w)$ at which $\omega$ has $\beta(\Gamma)$ distinct nondegenerate zeros on the complement,
that is, solutions of the score equations in $\mathcal M_\Gamma$ at which $J_W$ is invertible: at a zero the
derivative of the coefficients $(W_i-w_i)/t_i$ is $\operatorname{diag}(1/t)\,J_W\operatorname{diag}(1/t)$. The fibre
has length $\beta(\Gamma)$ \ref{B:finite}, so these are all the solutions and they are simple.

The score vector is interior. Let $\emptyset\ne U\subseteq[n]\setminus\{n\}$ and let $v_j$ be the earliest item of
$U$. Every edge inside $U$ joins two items later than or equal to $v_j$, so it comes after the coordinate function
of $v_j$ in the list; by the ratio $\frac13$ the absolute values after a position add up to less than half the
value there, so $m(\Gamma[U])<w_{v_j}\le\sum_{i\in U}w_i$, that is, $\ell_U(w)<0$. Conversely, each $v_k\in U$ is
joined to an earlier item by an edge that precedes the coordinate function of $v_k$ in the list, so its weight
exceeds $w_{v_k}$; these edges are distinct, as $v_k$ is their later end, and all meet $U$. So
$\sum_{i\in U}w_i<m(\Gamma[U])+m(\delta U)$, which is $\ell_{U^c}(w)<0$ (for $U=[n]\setminus\{n\}$ it says
$w_n>0$). As every proper nonempty set is $U$ or $U^c$ for such a $U$, $w\in Z^\circ$, and exactly one solution is
positive (Theorem~\ref{thm:chamber}).

For the integral pairs, let $(m,w)$ be in the open set and $\theta$ its positive solution, and put
$c_{ij}=m_{ij}\theta_i/(\theta_i+\theta_j)>0$, the expected wins of $i$ over $j$. The linear map
$c\mapsto(m,w)$, $m_{ij}=c_{ij}+c_{ji}$, $w_i=\sum_jc_{ij}$, is onto the space of pairs with
$\sum_iw_i=m(\Gamma)$, hence open; so positive rational $c$ near these give pairs in the open set. Multiplying by a
common denominator multiplies $W$ and $w$ by the same factor, which changes neither the solutions nor their
simplicity.
\end{proof}

The proof gives no explicit weights; Example~\ref{ex:kfive} below is an explicit instance for the round robin on
five items, with all ratios $5$, and exact computations for several small graphs give all solutions real with
ratios $5$ or $10$, while for $K_{2,3}$ and the wheel on five items we obtained all solutions real using unequal successive ratios
(Appendix~\ref{sec:comp}). The theorem does not say that every generic choice of weights reaches $\beta(\Gamma)$,
and for unit weights on the round robin with at most ten items only $1$ occurs (Theorem~\ref{thm:A}).

\begin{corollary}\label{cor:attainable}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item Let $\Gamma$ be $2$-connected on $n\ge3$ items. Then $R=\beta(\Gamma)$ in Theorem~\ref{thm:interval}, and for a
nonempty open set of positive weights every odd number from $1$ to $\beta(\Gamma)$ is the number of real solutions at
a regular point of $Z^\circ$, and the monodromy group is $S_{\beta(\Gamma)}$.
\item Let $\Gamma$ be connected with blocks $\Gamma_1,\dots,\Gamma_k$. The numbers of real solutions at regular
points of $Z^\circ$, over all positive weights and score vectors, are exactly the products $\prod_ir_i$ with $r_i$
odd and $1\le r_i\le\beta(\Gamma_i)$; and there are positive weights at which all of them occur.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The weights $m$ of the open set of Theorem~\ref{thm:totalreal} form a nonempty open set, and for each of them
some regular $w\in Z^\circ$ has $\beta(\Gamma)$ real solutions, so $R_m=\beta(\Gamma)$; no count exceeds
$\beta(\Gamma)$, so $R=\beta(\Gamma)$. Removing the proper Zariski-closed set $\Sigma$ leaves a nonempty open set, on
which Theorem~\ref{thm:interval} gives both statements.

(b) By Theorem~\ref{thm:blocks}(a) the fibre over $w$ is the product of the block fibres over the block scores
$w^{(i)}$, and by \ref{B:toric} a point is off the boundary exactly when each component is; a product of finite
schemes over $\C$ is reduced exactly when each factor is. So $w$ is regular exactly when every $w^{(i)}$ is, and by
Proposition~\ref{prop:blockreal} $w\in Z^\circ$ exactly when every $w^{(i)}$ is inside its polytope, and then the
number of real solutions is the product of the blocks' numbers. A block's number at a regular interior point is odd
(Theorem~\ref{thm:chamber}) and at most $\beta(\Gamma_i)$; it is $1$ for a bridge. Conversely take, on each block
with at least three items, weights as in (a), and any weight on each bridge. Given odd $r_i\le\beta(\Gamma_i)$, choose
regular interior block scores with $r_i$ real solutions; by Lemma~\ref{lem:blockscores} they are the block scores of
one score vector $w$, regular and interior, with $\prod_ir_i$ real solutions.
\end{proof}

For two triangles sharing an item this gives $\{1,3,9\}$, as stated after Theorem~\ref{thm:interval}.

\begin{example}\label{ex:kfive}
Let $\Gamma=K_5$, with the edges in the order $12,13,23,14,24,34,15,25,35,45$ weighted $5^k$ for
$k=13,11,10,8,7,6,4,3,2,1$, and
\[
w=(1033685154,\ 244140625,\ 1953125,\ 3125,\ 1).
\]
They follow the pattern of the proof of Theorem~\ref{thm:totalreal}, with item $1$ as the root and ratio $5$,
which that proof does not guarantee: the edges to earlier items interleaved with $w_2,\dots,w_5$ in decreasing
powers, and $w_1$ fixed by $\sum_iw_i=m(\Gamma)$. All $30$ inequalities $\ell_U(w)<0$ hold, the least slack being $1$, and all
$\beta(K_5)=75$ solutions are real and simple: one in the positive orthant, the others in $20$ further chambers
(dividing by $\theta_1$ or by $\theta_5$ gives the same chambers, and the same positive orthant), $21$ in all, holding $8,8,8$, eight times $4$, nine times $2$, and $1$ of them; $\det J_W$ is positive at $38$ and
negative at $37$, with signed count $1$ on the positive orthant and $0$ on every other chamber.

This is an exact certificate. With $\theta_1=1$ and $x=(t_2,t_3,t_4,t_5)$, the score equations off the hyperplanes are
$G(x)=\sum_La_L\,\nabla L/L(x)=0$, the sum over the edge functions $L=t_i+t_j$ and the coordinate functions $L=t_j$,
with $a_L=m_{ij}$, respectively $a_L=-w_j$; the derivative is $J(x)=-\sum_La_L\,\nabla L\,\nabla L^T/L(x)^2$. For
each of $75$ rational centres $c$, found numerically and not trusted, take the box of radius $h=10^{-40}$ about $c$
in the maximum norm. Exact rational arithmetic checks: the centres are more than $2h$ apart; for every $L$,
$b_L=|L(c)|>h\,u_L$ with $u_L=\|\nabla L\|_1$, so no hyperplane meets the box; with $B=J(c)^{-1}$,
\[
\|J(x)-J(c)\|_\infty\le D=\sum_L|a_L|\,u_L\bigl((b_L-hu_L)^{-2}-b_L^{-2}\bigr)
\]
on the box, $\|B\|_\infty D<\frac12$ and $\|BG(c)\|_\infty<\frac h2$. Then $x\mapsto x-BG(x)$ maps the box into itself
and contracts it, so the box holds exactly one solution, at which $J$ is invertible; the sign of $\det J$, which is
that of $\det J_W$, and the signs of all the functions $L$ are constant on the box. The $75$ disjoint boxes account
for the whole fibre, of length $75$. The largest value of $\|B\|_\infty D$ is about $1.4\cdot10^{-25}$. The script
\texttt{K5\_certificate.py}, which uses only the Python standard library, and the centres accompany the paper.
\end{example}

\subsection{Unit weights on four and five items}\label{sec:unitmono}

Theorem~\ref{thm:interval} does not say whether unit weights avoid its exceptional set, and on the round robin with
at most ten items the argument of Example~\ref{ex:galois}(2) cannot be used inside the polytope, where only one
solution is real (Theorem~\ref{thm:A}). Complex conjugation along a loop that leaves the real points replaces it.

\begin{proposition}\label{prop:unitmono}
For the round robin on four items, and on five items, with all weights $1$, the monodromy group of the solutions over
the regular score vectors is the full symmetric group, $S_{13}$, respectively $S_{75}$.
\end{proposition}

\begin{proof}
Let $n=4$ or $5$, $\beta=13$ or $75$, and let $y$, $P(w;Y)$, $A$ and $G$ be as in Example~\ref{ex:galois} with unit
weights; $G$ is the monodromy group, it is transitive because $V_\Gamma$ is irreducible, and $G\trianglelefteq A$.

\emph{The arithmetic group.} Take $w_0=(-1,-2,-3,12)$, respectively $w_0=(-1,-2,-3,-4,20)$; it lies on no
hyperplane $H_U$, and all $\beta$ solutions over it are real and simple \cite[Theorem~1.2(a)]{G}. Its eliminant in $y$
is squarefree of degree $\beta$, so $y$ separates the fibre and $P(w_0;Y)$ is that eliminant up to a constant, and it
is irreducible over $\Q$ (Appendix~\ref{sec:comp}). Modulo $17$, respectively $67$, it is squarefree with irreducible
factors of degrees $11$ and $2$, respectively $73$ and $2$, so $A$ contains a Frobenius element of that cycle type
(Example~\ref{ex:galois}(1)). Its $11$th, respectively $73$rd, power is a transposition. For $\beta=13$, prime, the
transitive group $A$ is primitive. For $\beta=75$ the square of the Frobenius element is a $73$-cycle; a nontrivial
system of blocks would have blocks of size $d\in\{3,5,15,25\}$ and at most $25$ of them, so the $73$-cycle would fix
every block, and a block meeting its support would contain all $73$ points it moves, which is impossible. So $A$ is
primitive and contains a transposition, hence $A=S_\beta$.

\emph{The geometric group.} Normal and transitive in $S_\beta$, $\beta\ge5$, $G$ is $A_\beta$ or $S_\beta$. Let $w'$
and $w''$ be real regular score vectors whose numbers $k'$, $k''$ of pairs of nonreal solutions differ in parity. The
regular score vectors form the complement $\mathcal U$ of a proper algebraic subset defined over $\R$, so $\mathcal U$
is connected and stable under complex conjugation. Let $\gamma$ be a path in $\mathcal U$ from $w'$ to $w''$, with
transport $P\colon F_{w'}\to F_{w''}$, and let $c'$, $c''$ be complex conjugation on the two fibres. Transport along
the conjugate path $\bar\gamma$ is $c''Pc'$, so the loop that follows $\gamma$ and returns along $\bar\gamma$ acts on
$F_{w'}$ as $c'P^{-1}c''P$, a permutation of sign $(-1)^{k'+k''}=-1$. So $G$ contains an odd permutation and
$G=S_\beta$. For $n=5$ take $w''=w_0$ ($k''=0$) and for $w'$ any regular interior score vector, where one solution
is real (Theorem~\ref{thm:A}) and $k'=37$. For $n=4$ an interior point gives $k'=6$, which has the parity of $k''=0$;
instead take $w'=(-1,1,1,5)$, a regular score vector outside the polytope with $3$ real solutions, so $k'=5$
(Appendix~\ref{sec:comp}).
\end{proof}

For three items the group is $S_3$ \cite[Section~5]{G}. For six or more items we do not know the monodromy group with
unit weights.

\appendix

\section{The signed count outside the polytope}\label{sec:outside}

\subsection{Regions}
Call a connected component of the complement of the walls in the real hyperplane of score vectors a
\emph{region}. A region is an intersection of open half-spaces, hence convex; $Z^\circ$ lies in one of them.
The remark after Theorem~\ref{thm:chamber}, stated in full:

\begin{proposition}\label{prop:regions}
Let $R$ be a region and $C$ a chamber of $\mathcal M_\Gamma(\R)$. The sum of $\sgn\det J_W$ over the
solutions in $C$ is the same at all $w\in R$ at which those solutions are nondegenerate, and so is the sum
over all real solutions. On the region containing $Z^\circ$ the values are those of
Theorem~\ref{thm:chamber}.
\end{proposition}

\begin{proof}
The proof of Theorem~\ref{thm:chamber} uses $Z^\circ$ only through two facts: it is a connected open subset
of the hyperplane of score vectors, and it meets no wall, which is where the properness step needs it, since
by \ref{B:toric} every boundary point of $V_\Gamma$ lies on a divisor $D_U$ with $H_U$ a wall and is mapped
into $H_U$ \cite[Proposition~4.4(b),(c)]{B}. Both hold for $R$. The last sentence holds as $Z^\circ\subseteq R$.
\end{proof}

For $w$ on no wall let $d_\Gamma(w)$ be this common value of the total, the sum of $\sgn\det J_W$ over the
real solutions at the points of the region of $w$ where they are all nondegenerate (a dense set, by Sard's
theorem); for a graph with one item put $d=1$. So $d_\Gamma=1$ on the region of $Z^\circ$. Off the walls
the fibre lies in $\phi(\mathcal M_\Gamma)$ and has length $\beta(\Gamma)$ \ref{B:finite}, its nonreal points
pair off by conjugation with equal lengths, so the real points of the fibre have total length congruent to
$\beta(\Gamma)$, which is odd \cite[Theorem~5.7]{B}. Hence there is a real solution over every $w$ on no
wall, and $d_\Gamma$, a sum of signs over real solutions of length $1$, is odd.

Over the blocks, $d_\Gamma(w)=\prod_id_{\Gamma_i}(w^{(i)})$. First, the right side is defined: for a wall
$H_A$ of a block $\Gamma_i$, the construction of $T'$ in the proof of Theorem~\ref{thm:blocks}(d), which
nowhere uses that $n\notin T$, gives a set $A'$ with $\Gamma[A']$ and $\Gamma[A'^c]$ connected and
$\ell^{(i)}_A(w^{(i)})=\ell_{A'}(w)$; so the block scores of a $w$ on no wall lie on no wall of their blocks.
Next, at a $w$ on no wall where the real solutions are nondegenerate, every real solution of a block over
$w^{(i)}$ is a component of a real solution over $w$, the other blocks having real solutions, and so is
nondegenerate by Proposition~\ref{prop:blockreal}(a), which then gives the product there; and it holds at
every $w$ on no wall, as the block scores of the points of a region form a connected set off the walls of the
block, hence lie in one of its regions.

\subsection{Crossing a wall}
Fix a wall $H_U$, put $C=U^c$, and for $w_0\in H_U$ let
\[
w^U=w_0|_U,\qquad w^C_j=w_{0,j}-\sum_{i\in U,\ ij\in\Gamma}m_{ij}\quad(j\in C),
\]
score vectors of $\Gamma[U]$ and $\Gamma[C]$: $\sum w^U=m(\Gamma[U])$ by $\ell_U(w_0)=0$, and
$\sum w^C=m(\Gamma)-m(\Gamma[U])-m(\delta U)=m(\Gamma[C])$. Write $\ell^U$, $\ell^C$ for the functions $\ell$
of the two smaller graphs.

\begin{lemma}\label{lem:restrict}
The map $w_0\mapsto(w^U,w^C)$ is an affine isomorphism of $H_U$ onto the product of the hyperplanes of
score vectors of $\Gamma[U]$ and $\Gamma[C]$. For $A\subseteq U$ and $B\subseteq C$,
\begin{equation}\label{eq:lsplit}
\ell_{A\cup B}(w_0)=\ell^U_A(w^U)+\ell^C_B(w^C)-m(U\setminus A,B).
\end{equation}
If $w_0$ lies on no wall other than $H_U$, then $w^U$ and $w^C$ lie on no wall of $\Gamma[U]$, respectively
$\Gamma[C]$.
\end{lemma}

\begin{proof}
The inverse is $w_{0,i}=w^U_i$ on $U$ and $w_{0,j}=w^C_j+\sum_{i\in U}m_{ij}$ on $C$. Clearly
$\ell^U_A(w^U)=\ell_A(w_0)$, and $\ell^C_B(w^C)=\ell_B(w_0)+m(U,B)$; with
$\ell_{A\cup B}=\ell_A+\ell_B+m(A,B)$ this gives \eqref{eq:lsplit}. Let $A\subset U$ give a wall of
$\Gamma[U]$, so $\Gamma[A]$ and $\Gamma[U\setminus A]$ are connected. If some edge joins $U\setminus A$ to
$C$, then $\Gamma[A^c]$ is connected, $H_A$ is a wall of $\Gamma$, and $\ell^U_A(w^U)=\ell_A(w_0)\ne0$. If not,
all edges of $\delta U$ leave $A$, so $\Gamma[A\cup C]$ is connected, with connected complement $U\setminus A$,
and by \eqref{eq:lsplit} with $B=C$, $\ell_{A\cup C}(w_0)=\ell^U_A(w^U)+0-0$, which is $\ne0$. Let $B\subset C$
give a wall of $\Gamma[C]$. By \eqref{eq:lsplit} with $A=U$, $\ell^C_B(w^C)=\ell_{U\cup B}(w_0)$. If some edge
joins $U$ to $B$, $H_{U\cup B}$ is a wall of $\Gamma$, and this is $\ne0$. If not,
$\ell^C_B(w^C)=\ell_B(w_0)$, and $H_B$ is a wall, since $\Gamma[B]$ and $\Gamma[U\cup(C\setminus B)]$ are
connected, the edges of $\delta U$ all going to $C\setminus B$.
\end{proof}

So for $w_0$ on $H_U$ and on no other wall the numbers $d_{\Gamma[U]}(w^U)$ and $d_{\Gamma[C]}(w^C)$ are
defined. Near such a $w_0$ the complement of $H_U$ has two sides, $z>0$ and $z<0$ with $z=-\ell_U$, each in
one region; the half-space $z>0$ contains $Z^\circ$. Note that $H_{U^c}$ is a different wall, as
$\ell_U+\ell_{U^c}=-m(\delta U)\ne0$.

\begin{theorem}\label{thm:wall}
Let $H_U$ be a wall, $C=U^c$, and $w_0$ a real point of $H_U$ on no other wall. Then
\[
d_\Gamma(z>0)-d_\Gamma(z<0)=2\,d_{\Gamma[U]}(w^U)\,d_{\Gamma[C]}(w^C),
\]
the values on the two sides of $H_U$ near $w_0$.
\end{theorem}

\begin{proof}
\emph{Reduction to a general point.} Let $F$ be the component of $H_U$ minus the other walls that contains
$w_0$, a convex open subset of $H_U$. The two regions beside $H_U$ are the same at every point of $F$, so the
left side is constant on $F$. By Lemma~\ref{lem:restrict} the image of $F$ under $w_0\mapsto(w^U,w^C)$ is
convex and meets no wall of $\Gamma[U]$ or $\Gamma[C]$, so the right side is constant on $F$ too. We may
therefore move $w_0$ in $F$, and we choose it so that (i) the real solutions of the two smaller problems
over $w^U$ and $w^C$ are nondegenerate, and (ii) the function
\[
g(b,c)=\sum_{i\in U,\,j\in C,\,ij\in\Gamma}m_{ij}\,b_i/c_j
\]
is nonzero at every pair $(b,c)$ of real solutions of the smaller problems. This excludes a null set of
$F$: the critical values of the two smaller score maps form a null set (Sard), and so does the image under
the smooth map $(b,c)\mapsto(W^U(b),W^C(c))$, between spaces of the same dimension, of the zero set of $g$,
a nonzero Laurent polynomial with positive coefficients; and the isomorphism of
Lemma~\ref{lem:restrict} preserves null sets.

\emph{The chart.} Fix $u_0\in U$ and $v_0\in C$. For $s\in\C$, $b\in\mathcal M_{\Gamma[U]}$ normalised by
$b_{u_0}=1$ and $c\in\mathcal M_{\Gamma[C]}$ normalised by $c_{v_0}=1$, let $\theta=(sb,c)$, that is,
$\theta_i=sb_i$ for $i\in U$ and $\theta_j=c_j$ for $j\in C$. Its edge coordinates are those of $b$ inside
$U$, those of $c$ inside $C$, and $p_{ij}=s\rho_{ij}/(1+s\rho_{ij})$ with $\rho_{ij}=b_i/c_j$ on the edges
from $i\in U$ to $j\in C$; they define a map $\psi$ on the set $\Omega$ of such $(s,b,c)$ with
$1+s\rho_{ij}\ne0$. The affine toric variety of the ray $\mathbf 1_U$ of the fan of $X_\Gamma$ is
$T\cup O_U$, where $O_U$ is the open orbit of $D_U$ \cite[Theorem~3.2.6]{CLS}; it is the chart
$\C\times(\C^*)^{n-2}$ of \cite[Proposition~4.4(b)]{B}: the characters $\chi^\mu$ with
$\sum_{i\in U}\mu_i\ge0$ are generated by $\theta_{u_0}/\theta_{v_0}$ and the ratios within $U$ and within $C$,
so its coordinates are $s=\theta_{u_0}/\theta_{v_0}$, $b$ and $c$, and $O_U=\{s=0\}$. So $\psi$ is an isomorphism of $\Omega$ onto
the open subset $(T\cup O_U)\cap V_\Gamma$ of $V_\Gamma$, defined over $\R$ with inverse defined over $\R$. On
$\Omega$,
\[
\begin{gathered}
\Wb_i=W^U_i(b)+\sum_{j\in C}m_{ij}p_{ij}\ (i\in U),\qquad
\Wb_j=W^C_j(c)+\sum_{i\in U}m_{ij}(1-p_{ij})\ (j\in C),\\
z=\sum_{i\in U,\,j\in C}m_{ij}p_{ij}=s\,h,
\end{gathered}
\]
with $h=\sum m_{ij}\rho_{ij}/(1+s\rho_{ij})$ analytic and $h(0,b,c)=g(b,c)$. In particular
$\Wb(\psi(0,b,c))=w_0$ exactly when $W^U(b)=w^U$ and $W^C(c)=w^C$.

\emph{The fibre over $w_0$.} A point of the fibre in $\partial V_\Gamma$ lies in an orbit $O(\tau)$ of
$X_\Gamma$, $\tau\ne0$, which lies in $D_V$ for every ray $\mathbf 1_V$ of $\tau$ \cite[Theorem~3.2.6]{CLS};
then $w_0\in H_V$ \cite[Proposition~4.4(c)]{B}, so $V=U$, $\tau$ is the ray of $\mathbf 1_U$, and the point is
in $O_U$. So the boundary points of the fibre are the $\psi(0,b,c)$ for the pairs of solutions of the smaller
problems, real exactly when $b$ and $c$ are.

\emph{A real boundary point.} Let $x=\psi(0,b_0,c_0)$ be real. In the coordinates $(s,\log|b|,\log|c|)$
(without $b_{u_0}$, $c_{v_0}$) and $(z,(w_i)_{i\in U\setminus u_0},(w_j)_{j\in C\setminus v_0})$, the
differential of $\Wb\circ\psi$ at $(0,b_0,c_0)$ is block triangular: $\partial z/\partial s=g$, while $z$ does
not depend on $b,c$ at $s=0$; the $U$ rows do not depend on $c$ at $s=0$ and give $J_{W^U}(b_0)$, and the
$C$ rows do not depend on $b$ and give $J_{W^C}(c_0)$. Its determinant
$g\det J_{W^U}(b_0)\det J_{W^C}(c_0)$ is nonzero by (i) and (ii), so $\Wb\circ\psi$ maps a neighbourhood
$N_x$ of $(0,b_0,c_0)$ in the real points of $\Omega$ diffeomorphically onto a ball $B_x$ about $w_0$. For
$w\in B_x$ with $z\ne0$ the point of $N_x$ over $w$ has $s=z/h\ne0$, so it gives a real solution in
$\mathcal M_\Gamma(\R)$, and it is the only real solution over $w$ in $\psi(N_x)$. Its sign: the weights of
$J_W$ inside $U$ and inside $C$ are those of $b$ and $c$, and on an edge from $U$ to $C$,
$k_{ij}=m_{ij}p_{ij}(1-p_{ij})=s\,m_{ij}\rho_{ij}/(1+s\rho_{ij})^2$. Every spanning tree of $\Gamma$ has an
edge from $U$ to $C$; those with exactly one are a spanning tree of $\Gamma[U]$, one of $\Gamma[C]$ and that
edge. So
\[
\det J_W=s\bigl(g(b,c)\det J_{W^U}(b)\det J_{W^C}(c)+O(s)\bigr),
\]
and, shrinking $N_x$,
\[
\sgn\det J_W=\sgn(s)\sgn(g)\,\sigma_x=\sgn(z)\,\sigma_x,\qquad
\sigma_x=\sgn\det J_{W^U}(b_0)\,\sgn\det J_{W^C}(c_0),
\]
as $h$ has the sign of $g$ on $N_x$.

\emph{An interior real point.} Each real point $y$ of the fibre in $\phi(\mathcal M_\Gamma)$ has a compact
neighbourhood $N_y$ in $\mathcal M_\Gamma(\R)$, a closed ball in the chart $\log|t|$ of its chamber, with no
other point of the fibre. For $w$ in a ball $B_y$ about $w_0$ missing the compact set $W(\partial N_y)$, $W$
restricted to the interior of $N_y$ over $B_y$ is proper, so the sum of $\sgn\det J_W$ over the solutions
in $N_y$ is the same at all regular values in $B_y$ (\cite[Theorem~3.6.4]{GH} on each connected component
of the domain, as in the proof of Theorem~\ref{thm:chamber}); call it $\deg_y$.

\emph{Nothing else.} Shrink the $N_x$ and $N_y$ so that the sets $\psi(N_x)$ and $\phi(N_y)$ are pairwise
disjoint. There is a ball $B\subseteq\bigcap_xB_x\cap\bigcap_yB_y$ about $w_0$, meeting no wall
other than $H_U$, over which every
real point of $V_\Gamma$ lies in one of the open sets $\psi(N_x)$ or $\phi(N_y^\circ)$: otherwise, by
\ref{B:finite}, real points over a sequence tending to $w_0$ and outside these sets would have a limit
point, a real point of the fibre over $w_0$ outside them. Hence at a regular value $w\in B$ off $H_U$,
\[
\sum_{\text{real solutions}}\sgn\det J_W=\sum_y\deg_y+\sgn(z)\sum_x\sigma_x .
\]
Regular values lie on both sides of $H_U$ in $B$, so the jump is $2\sum_x\sigma_x$, and
$\sum_x\sigma_x=\sum_{b}\sgn\det J_{W^U}(b)\cdot\sum_c\sgn\det J_{W^C}(c)=d_{\Gamma[U]}(w^U)\,d_{\Gamma[C]}(w^C)$
by (i) and Lemma~\ref{lem:restrict}.
\end{proof}

The proof follows that of \cite[Theorem~4.5]{B}, which counts the complex solutions that leave through
$D_U$ at a general point of $H_U$. As all signed counts are odd, the jump is never $0$.

\begin{corollary}\label{cor:facet}
For a wall $H_U$, the points $w_0\in H_U$ with $w^U$ inside the polytope of $\Gamma[U]$ and $w^C$ inside that of
$\Gamma[C]$ (for a graph with one item, its one score vector $0$) form the relative interior of a facet of the polytope of scores, and at each of them
$d_\Gamma=-1$ on the side $z<0$. Every facet of the polytope arises in this way, so just outside every facet
the signed count is $-1$.
\end{corollary}

\begin{proof}
For $(w^U,w^C)$ in the closed polytopes of the two graphs, every term of \eqref{eq:lsplit} is $\le0$, so
$w_0$ is in the closed polytope; conversely $\ell^U_A(w^U)=\ell_A(w_0)$ and $\ell^C_B(w^C)=\ell_{U\cup B}(w_0)$.
So under the isomorphism of Lemma~\ref{lem:restrict} the face $\{\ell_U=0\}$ of the polytope is the product of
the two closed polytopes, of dimension $n-2$, and its relative interior is the product of their interiors.
For such $w_0$ and $V\ne\emptyset,U,[n]$, \eqref{eq:lsplit} gives $\ell_V(w_0)<0$: if $V\cap U\ne\emptyset,U$
or $V\cap C\ne\emptyset,C$ one term is negative, and $\ell_C(w_0)=-m(\delta U)$. So $w_0$ lies on no other
wall and the side $z>0$ near $w_0$ is in $Z^\circ$, where $d_\Gamma=1$; and $d_{\Gamma[U]}(w^U)=d_{\Gamma[C]}(w^C)=1$
by Theorem~\ref{thm:chamber} for the smaller graphs. Theorem~\ref{thm:wall} gives $1-2=-1$.

Every facet: a facet is the intersection of the closed polytope $Z=\{\ell_V\le0\text{ for all }V\}$ with some
$H_U$, of dimension $n-2$. If $U=A\sqcup A'$ with $A,A'$ nonempty and no edge between them, then
$\ell_U=\ell_A+\ell_{A'}$, so both vanish on $Z\cap H_U$, which then lies in $H_A\cap H_{A'}$ and has
dimension at most $n-3$. So $\Gamma[U]$ is connected. The map $w\mapsto2w_c-w$ preserves $Z$ and carries
$H_U$ to $H_{U^c}$, as $\ell_U(2w_c-w)=\ell_{U^c}(w)$; so $\Gamma[U^c]$ is connected as well, and $H_U$ is a wall.
\end{proof}

\subsection{Cycles}
On a cycle the walls are the $H_U$ for the arcs $U$, and by Theorem~\ref{thm:cycle}(d) a real $w$ is on no wall
exactly when $a_i\ne b_j$ for all $i,j$.

\begin{proposition}\label{prop:cyclecount}
Let $\Gamma$ be the $n$-cycle with positive weights, $w$ real with $a_i\ne b_j$ for all $i,j$, and
$a_{(1)}\le\dots\le a_{(n)}$ the $a_i$ in increasing order. If the real solutions over $w$ are
nondegenerate,
\[
\sum_{\text{real solutions}}\sgn\det J_W=[n\text{ even}]+\sum_{j=1}^n(-1)^{n-j}\sgn Q(a_{(j)}),
\]
and this is $d_\Gamma(w)$. Inside the polytope every $Q(a_i)>0$ and the value is $1$.
\end{proposition}

\begin{proof}
As $P$ and $Q$ have no common root, no root of $H$ is a root of $P$, and by Lemma~\ref{lem:cycledet} the sum
is $\sum\sgn P(q)\sgn H'(q)$ over the real roots $q$ of $H$, which are simple. Cut $\R$ at the points
$a_{(j)}$ into the intervals $I_0=(-\infty,a_{(1)})$, $I_j=(a_{(j)},a_{(j+1)})$ and
$I_n=(a_{(n)},\infty)$, some empty; on $I_j$, $P$ has the sign $(-1)^{n-j}$. On an interval at whose
ends $H\ne0$ and inside which the roots of $H$ are simple, the signs of $H'$ at the roots alternate, and their
sum is half the difference of the signs of $H$ at the right and left ends. Here $H(a_i)=-Q(a_i)\ne0$, and $H$
has odd degree and positive leading coefficient (Theorem~\ref{thm:cycle}(b)), with signs $-1$ and $+1$ at
$-\infty$ and $+\infty$. With $s_0=-1$, $s_j=-\sgn Q(a_{(j)})$ and $s_{n+1}=1$, summation by parts gives
\[
\tfrac12\sum_{j=0}^n(-1)^{n-j}(s_{j+1}-s_j)=\tfrac12\bigl(1+(-1)^n\bigr)-\sum_{j=1}^n(-1)^{n-j}s_j,
\]
which is the formula. Inside the polytope $\max_ia_i<\min_jb_j$, every factor of $Q(a_i)$ is positive, and
$\sum_{j=1}^n(-1)^{n-j}$ is $1$ for odd $n$ and $0$ for even $n$.
\end{proof}

For cycles, Theorem~\ref{thm:wall} can be read off this formula. Cross the wall of the arc
$U=\{j+1,\dots,i\}$, where $\ell_U=a_i-b_j$, at a point $w_0$ on no other wall with the $a_l$ distinct (such points are dense in the wall, since
$a_k-a_l=\ell_{\{l+1,\dots,k\}}+m_l$ for $l<k$ and so no hyperplane $a_l=a_k$ is a wall, and both sides of the
law are locally constant on the wall off the other walls), and let
$q^*=a_i=b_j$ there. Only the factor $b_j-a_i$ of $Q(a_i)$ changes sign, so the jump of $d_\Gamma$ is
$2(-1)^{n-r}\prod_{l\ne j}\sgn(b_l-q^*)$, with $r$ the rank of $a_i$, that is,
$2\prod_{l\ne i}\sgn(q^*-a_l)\prod_{l\ne j}\sgn(b_l-q^*)$. The point $q=q^*$ of the fibre over $w_0$ is its
boundary point, with $p_i=0$ and $p_j=1$; the other $p_l=(q^*-a_l)/m_l$ restrict to the solutions of the two
paths $\Gamma[U]$ and $\Gamma[C]$, and a tree has the single spanning tree, so
$d_{\Gamma[U]}d_{\Gamma[C]}=\prod_{l\ne i,j}\sgn\bigl(p_l(1-p_l)\bigr)$, the same product, as the two
remaining factors are $\sgn(q^*-a_j)=\sgn m_j$ and $\sgn(b_i-q^*)=\sgn m_i$. For example, on the triangle
with weights $3,2,1$ on $12,23,31$, at $(0,\frac{13}2,-\frac12)$ on the wall of $\{1\}$ only, the formula
gives $d_\Gamma=1$ and $3$ on the sides $z>0$ and $z<0$, and $d_{\Gamma[U]}d_{\Gamma[C]}=-1$.

\subsection{The jump chamber by chamber}
The proof of Theorem~\ref{thm:wall} also says in which chambers the count changes. For $w$ on no wall and a
chamber $P$ of $\mathcal M_\Gamma(\R)$ let $d_{\Gamma,P}(w)$ be the sum of $\sgn\det J_W$ over the solutions in
$P$, at the points of the region of $w$ where they are nondegenerate (Proposition~\ref{prop:regions}); so
$d_\Gamma=\sum_Pd_{\Gamma,P}$, and a graph with one item has one chamber, with $d=1$. Fix a wall $H_U$,
$C=U^c$, and $u_0\in U$, $v_0\in C$ as in that proof. For chambers $P_U$ of $\mathcal M_{\Gamma[U]}(\R)$ and
$P_C$ of $\mathcal M_{\Gamma[C]}(\R)$ and a sign $\epsilon$, the points $\theta=(sb,c)$ with $b\in P_U$,
$c\in P_C$, normalised by $b_{u_0}=c_{v_0}=1$, and $0<\epsilon s<\min|c_j/b_i|$, the minimum over the edges from $i\in U$ to $j\in C$, lie in
$\mathcal M_\Gamma(\R)$, as $\theta_i+\theta_j=c_j(1+sb_i/c_j)\ne0$ on those edges, and they form a connected
set; so they lie in one chamber, which we write $P_U*_\epsilon P_C$. A chamber $P$ of $\mathcal M_\Gamma(\R)$ has
this form for at most one triple $(P_U,P_C,\epsilon)$: on $P$ the sign of $\theta_{u_0}/\theta_{v_0}$ and the
chambers of $\theta|_U$ and of $\theta|_C$ are constant. Another choice of $u_0,v_0$ can exchange the names
$P_U*_+P_C$ and $P_U*_-P_C$, and does nothing else.

\begin{proposition}\label{prop:wallchamber}
Let $H_U$ be a wall, $C=U^c$, and $w_0$ a real point of $H_U$ on no other wall. For every chamber $P$ of
$\mathcal M_\Gamma(\R)$,
\[
d_{\Gamma,P}(z>0)-d_{\Gamma,P}(z<0)=
\begin{cases}d_{\Gamma[U],P_U}(w^U)\,d_{\Gamma[C],P_C}(w^C)&\text{if }P=P_U*_\epsilon P_C,\\
0&\text{if $P$ is not of this form,}\end{cases}
\]
the values on the two sides of $H_U$ near $w_0$. Summed over $P$ this is Theorem~\ref{thm:wall}.
\end{proposition}

\begin{proof}
Both sides are constant on the component $F$ of $w_0$, by Proposition~\ref{prop:regions} for the three graphs
and Lemma~\ref{lem:restrict}, as in the proof of Theorem~\ref{thm:wall}; so let $w_0$ be general as there, and
keep the notation of that proof. Shrink each $N_x$, $x=\psi(0,b_0,c_0)$, so that on it $b$ and $c$ stay in the
chambers $P_U$ of $b_0$ and $P_C$ of $c_0$, and $|s|<\min|c_j/b_i|$. Each $N_y$ lies in the chamber of $y$. So
at a regular value $w\in B$ off $H_U$ the sum of $\sgn\det J_W$ over the solutions in $P$ is the sum of
$\deg_y$ over the $y\in P$, plus $\sgn(z)\,\sigma_x$ for each $x$ whose solution over $w$ lies in $P$. That
solution has $s=z/h$, of the sign of $z\,g(b_0,c_0)$, so it lies in $P_U*_\epsilon P_C$ with
$\epsilon=\sgn(z)\sgn g(b_0,c_0)$. On the side $z>0$, then, $x$ adds $\sigma_x$ to the count of one of the two
chambers $P_U*_\pm P_C$, and on the side $z<0$ it adds $-\sigma_x$ to the count of the other. So to the
difference of the two sides $x$ contributes $\sigma_x$ in each of these two chambers and nothing in any other,
and the $y$ contribute nothing. The sum of $\sigma_x$ over the $x$ with $b_0\in P_U$ and $c_0\in P_C$ is
$d_{\Gamma[U],P_U}(w^U)\,d_{\Gamma[C],P_C}(w^C)$ by (i).
\end{proof}

\begin{corollary}\label{cor:facetchamber}
Let $H_U$ be a wall and $R$ the region on the side $z<0$ of the relative interior of its facet
(Corollary~\ref{cor:facet}). On $R$ the count $d_{\Gamma,P}$ is $-1$ for one chamber $P=Q_U$ and $0$ for every
other, the positive orthant included. $Q_U$ is the set of real points whose strengths have one sign on $U$ and
the other on $C$, with $|\theta_i|<|\theta_j|$ on every edge from $i\in U$ to $j\in C$. Every score vector in
$R$ has a real solution in $Q_U$.
\end{corollary}

\begin{proof}
At a point $w_0$ of the relative interior of the facet, Theorem~\ref{thm:chamber} for the two smaller graphs
says that the product in Proposition~\ref{prop:wallchamber} is $1$ when $P_U$ and $P_C$ are the positive
orthants and $0$ otherwise. Of the two chambers glued from the positive orthants, one is the positive orthant
of $\Gamma$, and the other contains the points $(sb,c)$ with $b$, $c$ positive and $s<0$ small. These lie in
the set described, which in the coordinates $t$ is convex and is the set of all real points where the $t_i$
and the $t_i+t_j$ on the edges have given signs; so it is a chamber, $Q_U$. On the side $z>0$, in $Z^\circ$, the counts are $1$ on the positive orthant and $0$ elsewhere,
so on the side $z<0$ they are $1-1=0$ on the positive orthant, $0-1=-1$ on $Q_U$ and $0$ elsewhere, and by
Proposition~\ref{prop:regions} this holds on all of $R$. As in the proof of Theorem~\ref{thm:chamber}, the
count $-1$ is the sum of the degrees of the maps $W|_V:V\to R$ over the components $V$ of
$Q_U\cap W^{-1}(R)$, which are proper because $R$ meets no wall (the proof of Proposition~\ref{prop:regions}); one of them is not $0$, and a map of nonzero degree is onto \cite[Theorem~3.6.6]{GH}.
\end{proof}

On the facet the items of $U$ lose every comparison with those of $C$; beyond it there is a solution with the
strengths of $U$ of the other sign and smaller in absolute value along the edges of the cut.

\section{Chain sums and the boundary for cycles and blocks}\label{app:boundary}

This appendix collects the refinements of Section~\ref{sec:sparse} that concern only the boundary of the fibres
and the corank of the Gram matrix.

\subsection{Cycles}
By Theorem~\ref{thm:cycle}(c),(d), on a cycle the boundary points of the fibre are the values $z$ of $q$ at which some item loses its
comparison with the next one surely ($p_i=0$, $a_i=z$) and another wins its comparison surely
($p_j=1$, $b_j=z$), and by (d) each such coincidence is a hyperplane $H_U$ through $w$ for an arc $U$: a
facet hyperplane if $n\in U$, a pole hyperplane if not. Let $w$ lie on no pole hyperplane. Grouping the
facet hyperplanes through $w$ by the common value $z$, the pairs $(i,j)$ with $a_i=b_j=z$ form a
complete bipartite graph on $\alpha_z$ values of $i$ and $\beta_z$ values of $j$, and
$\corank G(w)=\sum_z\min(\alpha_z,\beta_z)$, while the number of facet hyperplanes through $w$ is
$\sum_z\alpha_z\beta_z$.

\begin{example}\label{ex:fourcycle}
For the $4$-cycle with all weights $1$ and $w=(1,2,1,0)$ \cite[Example~5.6]{B}, $a=(0,-1,-1,0)$ and
$b=(1,0,0,1)$, so $P=q^2(q+1)^2$, $Q=q^2(q-1)^2$, $P-Q=4q^3$ and $\gcd(P,Q)=q^2$: the fibre is one point
with ring $\C[q]/(q^3)$ and the corank is $2$, as found there. Here $z=0$ with
$\alpha_0=\beta_0=2$, and four facet hyperplanes pass through $w$. With the same weights,
$a=(0,-1,5,6)$ gives $b=(1,0,6,7)$ and $w=(7,2,-5,0)$: the coincidences are $a_1=b_2=0$ and
$a_4=b_3=6$, for the facet sets $\{3,4,1\}$ and $\{4\}$, and no pole hyperplane passes through $w$; so
the fibre meets the boundary in two distinct points and $\corank G(w)=2$.
\end{example}

For the round robin, \cite[Theorem~5.5]{B} writes the corank off the pole hyperplanes as an alternating
sum over the chains $C=(S_1\subset\cdots\subset S_k)$ of facet sets whose hyperplanes contain $w$, with
$\kappa(C)=\beta(\Gamma[S_1])\beta(\Gamma[S_2\setminus S_1])\cdots\beta(\Gamma[S_k^c])$, where $\beta$ of a
single item is $1$ and of a disconnected graph $0$ \cite[Section~2]{B}. For the round robin every factor is
positive; on a cycle a difference $S_{j+1}\setminus S_j$ can be disconnected, and then the chain counts $0$.
For the $4$-cycle at $w=(1,2,1,0)$ it is observed in \cite[Example~5.6]{B} that this sum gives the corank
$2$. With these factors the formula holds on every cycle.

\begin{corollary}\label{cor:cyclenested}
Let $\Gamma$ be the $n$-cycle with positive weights, $w$ on no pole hyperplane, and $\mathcal R$ the set of
facet sets $S$ with $\ell_S(w)=0$. Then
\[
\corank G(w)=\sum_{C}(-1)^{|C|-1}\kappa(C),
\]
the sum over the nonempty chains $C$ in $\mathcal R$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:cycle}(d) the facet sets in $\mathcal R$ are the arcs $U_{ij}=\{j+1,\dots,i\}\ni n$
with $a_i=b_j$. Write such an arc as $\{n-L,\dots,n,\dots,R\}$, with $L\ge0$ items before $n$ and $R\ge0$
after it (indices modulo $n$); $L$ is determined by $j$ and $R$ by $i$, and one arc contains another
exactly when both its $L$ and its $R$ are at least as large. For arcs $U\subsetneq U'$ containing $n$,
$U'\setminus U$ is one arc if $U$ and $U'$ share an end, and two otherwise; the first set and the
complement of the last set of a chain are arcs. As arcs are paths, with $\beta=1$, $\kappa(C)$ is $1$ if
consecutive members of $C$ share an end and $0$ otherwise. Consecutive members $U_{ij}\subsetneq
U_{i'j'}$ sharing an end have $j=j'$ or $i=i'$, so $a_i=b_j=a_{i'}=b_{j'}$: the chains with $\kappa\ne0$
lie within one value $z$. For a value $z$, with $A_z=\{i:a_i=z\}$ and $B_z=\{j:b_j=z\}$, every pair
$(i,j)\in A_z\times B_z$ gives an arc in $\mathcal R$, since $w$ is on no pole hyperplane; ordering $B_z$
by $L$ and $A_z$ by $R$, these arcs form the grid $[\beta_z]\times[\alpha_z]$ with the product order,
and the chains with $\kappa\ne0$ are the chains of the grid in which consecutive elements share a row or
a column. Let $g(r,c)$ be the alternating sum $\sum(-1)^{|C|-1}$ over such chains with largest element
$(r,c)$. Then $g(r,c)=1-\sum_{r'<r}g(r',c)-\sum_{c'<c}g(r,c')$, and by induction $g(r,c)=1$ if $r=c$ and
$0$ otherwise. So the chains of value $z$ contribute $\sum_{r,c}g(r,c)=\min(\alpha_z,\beta_z)$, and the
sum over $z$ is $\deg\gcd(P,Q)$, which is $\corank G(w)$ by Theorem~\ref{thm:cycle}(e).
\end{proof}

\subsection{Blocks}

\begin{corollary}\label{cor:cactus}
Let every block of $\Gamma$ be a cycle, a bridge or a complete graph, and $w$ a score vector on no pole
hyperplane. For a cycle block let $\Delta_i=\deg\gcd(P_i,Q_i)$, computed from $w^{(i)}$ as in
Theorem~\ref{thm:cycle}, and $\beta_i$ its length, or its length minus one when even; for a bridge $e=uv$
let $\beta_i=1$ and $\Delta_i=1$ if $w^{(i)}_u\in\{0,m_e\}$, $\Delta_i=0$ otherwise; for a complete block
on at least four items let $\beta_i$ be its number of bounded chambers and $\Delta_i$ the alternating sum
over chains of facet sets of \cite[Theorem~5.5]{B} for that block, at $w^{(i)}$ and with the normalisation
of Theorem~\ref{thm:blocks}(d). Then
$\corank G(w)=\prod_i\beta_i-\prod_i(\beta_i-\Delta_i)$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:cycle}(c) gives $\Delta_i$ for a cycle at every score vector. For a bridge, $V$ is the
line $\C$ of $p_e$, the fibre is the point $p_e=w^{(i)}_u/m_e$, and the reduced boundary is
$\{p_e(1-p_e)=0\}$, so $\Delta_i$ is $1$ or $0$ as stated. For a complete block use
Theorem~\ref{thm:blocks}(d) and \cite[Theorem~5.5]{B}.
\end{proof}

\begin{remark}\label{rem:nested}
For the round robin, \cite[Theorem~5.5]{B} gives the corank of $G$ off the pole hyperplanes as an
alternating sum over the chains of facet sets whose hyperplanes contain $w$, and the discussion after
it says that a formula of that kind for graphs that are not complete is not proved there. For cycles,
Corollary~\ref{cor:cyclenested} is such a formula. For graphs with more than one block the alternating
sum over chains is not the corank in general: for the star with centre $4$, leaves $1,2,3$ and all
weights $1$, at $w=(1,1,\frac12,\frac12)$, it gives $2$ where the corank is $1$
\cite[after Theorem~5.5]{B}. There the product law of
Theorem~\ref{thm:blocks} takes its place, and Corollary~\ref{cor:cactus} gives the corank for every graph
whose blocks are cycles, single edges or complete graphs; for the star it gives the value $1$ found in
\cite{B}. For graphs with a $2$-connected block that is neither a cycle nor complete,
Theorem~\ref{thm:blocks} reduces the question to that block, and no formula is given here.
\end{remark}

\section{Computations}\label{sec:comp}

The computations were done in Python with exact rational arithmetic, SymPy \cite{SymPy} for
polynomials, Singular \cite{Singular} for Gröbner bases, FLINT \cite{FLINT} for exact linear algebra and
certified ball arithmetic, and NumPy \cite{NumPy} and SciPy \cite{SciPy} for the numerical minimisations. Gram matrices are those
of \cite{B}, from the flag sums over the faces of the bounded chambers. Each check states in its
script what counts as failure; the scripts published with this note make every test explicit, so that it also runs
under optimized Python, and end with a nonzero exit status when one fails. Computations in floating point are marked as such. Some checks were repeated by
two independent computations with separately written code. Computation~A has its own solver, with points
evaluated numerically by SymPy, through mpmath \cite{mpmath}, at a requested precision of $120$ digits, and its
own enumeration of chains. Computation~B has its own scripts, solves by elimination in edge coordinates with
every sign certified by rational interval arithmetic, and reuses only the construction of the Gram matrix.
This appendix gives the witnesses on which statements of the text rest; Table~\ref{tab:checks} lists the checks
of the proved statements.

\emph{Solvers.} Real solutions are computed exactly in two ways. In the first, the score equations, cleared
of denominators, are saturated by the product of the forms of the arrangement, and a Gröbner basis is
converted to a lexicographic basis in shape position for a random linear form $s$; it is accepted only if the
eliminant is squarefree of degree $\beta$, so that its real roots, isolated exactly, are the real solutions.
The coordinates of each real solution are rational functions of $s$, and the signs of the $t_i$, of the
$t_i+t_j$ and of $\det J_W$ are decided in certified ball arithmetic. The second solver, used for
Sections~\ref{sec:test}, \ref{sec:cyclereal}, the end of Section~\ref{sec:gluing} and
Appendix~\ref{sec:outside}, computes with Singular a lexicographic basis in shape position with a squarefree
eliminant of degree the number of complex solutions, isolates the real roots with FLINT and compares them
with a Sturm count, and decides the same signs in ball arithmetic, $\det J_W$ being the determinant of the
reduced Laplacian. It reproduces the $13$ real solutions of Example~\ref{ex:thirteen} in five chambers.

\emph{Example~\ref{ex:thirteen}.} The eliminant is squarefree of degree thirteen and has thirteen real
roots. All fourteen strict inequalities defining the interior hold. The Jacobian signs split seven positive
to six negative, as required by the signed count. The script \texttt{check\_example\_3\_7.py} that
accompanies the paper repeats this with SymPy alone: it saturates the cleared score equations by the forms
of the arrangement, finds a lexicographic basis in shape position (degrees $12$, $12$ and $13$ in $t_3$),
isolates the $13$ real roots of the eliminant in rational intervals, and decides the sign of every form
$t_i$, $t_i+t_j$, $t_i+1$ and of $\det J_W$ at each root by exact reduction modulo the eliminant and
refinement of the interval; so all twelve win probabilities are nonzero, and the chambers hold $4$, $4$,
$2$, $2$ and $1$ solutions. The counts for all eight values of $\delta$ listed there were also computed
exactly by Computation~B, with sums $1$ on the positive orthant and $0$ on each other chamber. Control: at the
centre, one real solution.

\emph{The segment of Example~\ref{ex:thirteen}.} A second script, \texttt{check\_fixed\_total\_line.py},
which also accompanies the paper and uses only python-flint \cite{FLINT}, eliminates differently. With
$t_4=1$, the fourth score equation is linear in $t_1$ and gives $t_1$ as a rational function of $t_2,t_3$
whose denominator cannot vanish at an admissible solution. Substituted into the second and third score
equations, cleared of denominators that are nonzero there, it leaves two polynomials in $t_2,t_3$; the first
score equation follows from the other three. Their resultant in $t_2$ is factored over $\Q$. For each irreducible factor
$f$ the script works in the field $\Q[t_3]/(f)$: it computes the greatest common divisor in $t_2$ of the two
polynomials, recovers $t_2$ and $t_1$ when it is linear, checks that all four score equations hold, and
decides whether each form $t_i$, $t_i+t_j$ is zero, so that the factor carries no admissible solution, or a
unit. On the admissible factors it checks that $\det J_W$ is a unit, so that every solution is simple, and
that their degrees add up to $13$. (At the centre one factor of degree one carries two values of $t_2$; there
the divisor is factored and each factor treated in the same way.) Real roots are isolated by Sturm sequences
in exact rational arithmetic, and the sign of each form and of $\det J_W$ at a root by an exact interval
enclosure on a shrinking isolating interval. The script checks the fourteen inequalities $\ell_U(w(q))<0$, the
signed count chamber by chamber, the irreducibility at $q=0.701811$ (over $\Q$, and modulo $43$), and repeats
the eight values of $\delta$ above with the same counts. Separately, msolve \cite{msolve}, from the cleared score
equations saturated by the product of the forms, gave the same numbers of real solutions at the seven values
of $q$.

\emph{Section~\ref{sec:interval}.} Counts at rational $(m,w)$ use msolve \cite{msolve}: the score equations,
cleared of denominators, together with $y\prod_it_i\prod_{ij\in E}(t_i+t_j)=1$, give a rational parametrization
whose eliminant has degree the number of distinct solutions. A point counts as regular when the eliminant is
squarefree of degree $\beta$, and its real roots, counted in certified ball arithmetic with FLINT, give the real
solutions. The polynomial $\Psi$ is irreducible over $\Q$ for $K_3$, $C_4$, $C_5$, $K_4$ minus an edge and $K_4$,
and for two triangles sharing an item it is the product of the polynomials of the blocks. At $95$ random rational
points of $\{\Psi=0\}$ on the five graphs, $J_W$ has corank one and the identities of Steps~3 and~4 of the proof of
Theorem~\ref{thm:interval} hold exactly. At $150$ rational points of $\mathcal E_m$ with positive weights (only
three of them in $Z^\circ$) the fibre has exactly $\beta-1$ distinct points. Along $57$ segments from near the
centre to an interior point with many real solutions, on the five graphs with one structured and several random
choices of weights, exact counts at $11\,559$ points gave every odd value from $1$ to the segment's maximum, every
change between neighbouring points being $\pm2$, and no nonregular point; the maximum reached $\beta$ on $C_5$,
$K_4$ minus an edge and $K_4$, on $K_4$ also with the weights of Example~\ref{ex:thirteen}. Two segments on $C_5$
read $1,3,5,3,5$, so the count need not be monotone. On cycles the discriminant along $18$ such segments was
computed exactly: its roots in $[0,1]$ are simple, and the count changes by exactly $2$ at each. For two triangles
sharing an item, $7$ segments read $1,3,9$. On the one with weights $1,8,64$ on each triangle, from
$w_0=(\frac{900091}{200000},\frac{6500169}{200000},\frac{40499981}{1000000},\frac{16249517}{500000},\frac{7199937}{200000})$
to $w_1=(\frac{158259701}{200000000},\frac{514705587}{100000000},\frac{1052886159}{15625000},\frac{152847221}{125000000},\frac{71454153681}{1000000000})$,
the block scores are affine in the parameter $s$ of the segment, and the discriminant of each triangle, computed
exactly, has one root in $[0,1]$, simple, at $s\approx0.68235$ for $\{3,4,5\}$ and $s\approx0.77906$ for
$\{1,2,3\}$. The data of Example~\ref{ex:galois} come from exact eliminants and factorizations modulo primes with
FLINT; for two triangles sharing an item the factorization types found are exactly the five cycle types of
$S_3\times S_3$ acting on $3\times3$ points, as Theorem~\ref{thm:blocks}(a) requires. The scripts
\texttt{galois.py} (Example~\ref{ex:galois}) and \texttt{bowtie\_exact.py} (the segment above) accompany the paper,
with their outputs; the second certifies by Sturm sequences that the recorded bracket of the step from $3$ to $9$
contains exactly one root of the discriminant of $\{1,2,3\}$, a simple one, and none of the other, counts the real
solutions of each triangle exactly at both ends of the bracket, and rejects three wrong brackets, one of them
within $2\cdot10^{-13}$ of the root. The Galois script fixes the expected degree before computing any eliminant, as the number of
bounded chambers recomputed by counting colourings \cite[Lemma~2.3]{G}, and stops with a rejection unless, at both
points, the score vector is interior, the eliminant is in $y$ alone, squarefree, irreducible and of exactly that
degree, the real counts from root isolation and from a Sturm sequence agree, the count near the centre is $1$ and
the second count differs from it by $2$ modulo $4$; for a $2$-connected graph, decided from the graph, it also
requires the certificate for $S_\beta$, and for two triangles sharing an item it requires its absence. Five
negative controls (\texttt{galois\_controls.py}: a wrong expected degree, the triangle with a double real solution
after Theorem~\ref{thm:cyclereal}, a score vector outside the polytope, a segment with no change of parity, and the
$S_9$ verdict for two triangles) are all rejected.

\emph{Example~\ref{ex:linemonodromy}.} With $\theta_4=1$ and the variables ordered so that $t_3$ is the first
candidate, msolve's rational parametrization at $q_0=0.701811$ and at $q_1=1$ uses $t_3$ itself as the separating
form; its eliminant is squarefree of degree $13$, irreducible over $\Q$ and modulo $43$, with $11$, respectively
$13$, real roots by a Sturm count and by FLINT's root isolation, and the least slack is $\frac{2001}{200000000}$ at
both points. This is a separately written computation; \texttt{check\_fixed\_total\_line.py} gives the same
factorization at $q_0$.

\emph{Section~\ref{sec:totalreal}.} The proof of Theorem~\ref{thm:totalreal} uses no computation. As a check of its
construction, the exponents of the proof with constant ratio $B$ were tried exactly (msolve, all interior slacks
exact) on ten graphs; all solutions are real and simple for $K_3$, $C_4$, $C_5$, $K_4$ minus an edge, $K_4$, $K_4$
with a pendant edge and two triangles sharing an item with $B=5$ and $B=10$ (not always with $B=3$), and for the
path on three items, while
for $B=3,5,10$ respectively, $K_{2,3}$ has $1,1,1$ real solutions and the wheel on five items has $11,27,27$. With
the exponent at distance $p$ from the end equal to $B^{p(p+1)/2}$, $B=2,3,5$, they have $7$ of $7$ and $31$ of $31$.
For Example~\ref{ex:kfive} the $75$ centres were found by msolve (a saturated Gröbner basis and real root isolation,
which also reports $75$ real solutions) and Newton's method at $120$ digits; the certificate is
\texttt{K5\_certificate.py}, which reads them as exact decimals, uses only Python's \texttt{fractions}, recomputes
$\beta(K_5)=75$ by counting colourings, and rejects four perturbed inputs (a centre moved by $10^{-30}$, a centre
repeated, a centre dropped, and a point that is not a solution).

\emph{Example~\ref{ex:eleven}.} Exact are the scores at $r=\frac52$, the $2046$ inequalities $\ell_U(w)<0$ (the
least $-\ell_U(w)$ is $\frac{10}{87}$), the three score formulas and the cubic, the formula for $\det J_W$ at
$12$ random rational $r$ and at $\frac52$, the rational bounds that give the sign at $r_2$, and the scores of the
first group and of the middle item with $a=2,\dots,7$ items in each group. In ball arithmetic, the scores of
$\theta(r_2)$ and $\theta(r_3)$ differ from $w$ by less than $10^{-90}$ (that they equal $w$ follows from the
cubic), $\theta(r_3)$ is positive, and $\det J_W(\theta(r_2))>0$.

\emph{Proposition~\ref{prop:glue}.} The proof uses no computation beyond Example~\ref{ex:eleven}. As a check of the
construction, \texttt{glue\_certificate.py} glues the three real solutions of Example~\ref{ex:eleven} to one item and
to a second copy of themselves. It takes as target a rational rounding of the scores of the positive glued point
with $D$ about $10^{-3}$, runs Newton's method at $120$ digits from every glued pair, and certifies in exact rational
arithmetic, as in Example~\ref{ex:kfive} but with a rounded inverse $B$ and the test
$\|I-BJ(c)\|_\infty+\|B\|_\infty D<\frac12$, that $3$, respectively $9$, disjoint boxes of radius $10^{-35}$ each hold
exactly one simple real solution; so the target has at least $3$, respectively $9$, real solutions, and the other
solutions over it are not enumerated. The target lies inside the polytope (least slack about $10^{-3}$), exactly one
certified solution is positive, and the signs of $\det J_W$ are $-,+,+$ for twelve items and their nine products for
twenty-two.

\emph{Proposition~\ref{prop:unitmono}.} The script \texttt{unit\_monodromy.py} computes each fibre with msolve from the
cleared score equations and $y\prod_it_i\prod_{i<j}(t_i+t_j)=1$, and checks the rational parametrization exactly: in
$\Q[x]/(f)$, with $f$ the eliminant of the coordinate $x$, every cleared score equation, rebuilt from its factors,
vanishes and the last equation holds. So each root of $f$ gives a distinct solution off the arrangement; as $f$ is
squarefree of degree $\beta$, these are the whole fibre, and its real roots, isolated with FLINT, are the real
solutions. At $w_0$ the coordinate is $y$, the eliminant is irreducible over $\Q$, and $17$, respectively $67$, is the
least prime at which it factors with degrees $11+2$, respectively $73+2$. The real counts are $13$ and $75$ at $w_0$,
$3$ at $(-1,1,1,5)$, and $1$ at the interior points $(\frac32,\frac75,\frac85,\frac32)$ and
$(\frac95,\frac{19}{10},2,\frac{21}{10},\frac{11}5)$. Control: each parametrization fails the check at the score
vector with its first entry raised and its last lowered by $\frac17$. The script stops with an error if a conclusion
fails (irreducibility, the transposition, the primitivity certificate for $75$, or the change of parity). Three
further controls must so fail: the four-item run without the point $(-1,1,1,5)$, whose two remaining points have
nonreal pairs of the same parity, the four-item run with the primes below $17$ only, which find no transposition, and
the four-item run at the exterior score vector $(-1,-2,-3,13)$, whose entries do not add up to the total.

\emph{The remark after Proposition~\ref{prop:ten}.} Separately written code, in exact integer arithmetic,
enumerated the patterns of signs on eleven items: at the three patterns of the text $H$ is complete bipartite on
$4+6$, $5+5$ and $6+4$ vertices, with $\rho(H)^2=24,25,24$, and for each of the other $1020$ patterns a power
$m\le5$ has every row sum of $A^m$ below $(\frac{19}4)^m$, so $\rho(H)<\frac{19}4<2+2\sqrt2$. Exact, in rational
arithmetic: at the two points given after the proposition for the fifth and the seventh place the least of
$-\ell_U(W(\theta))$ over all $2046$ sets is $\frac{24}{1169}$, and at the point with strengths $1$ (five
times), $-\frac{12}5$, $\frac{144}{25}$ (five times), a second point for the sixth place besides
$\theta(\frac52)$ of Example~\ref{ex:eleven}, it is $\frac{150}{1183}$.

\emph{Theorem~\ref{thm:cyclereal}.} With ratio $2$ in place of $8$ the counts fall short, for $J=n-1$ at every
$n$ ($1$, $3$, $5$ of $5$, $7$, $9$ for $n=5,7,9$). The triangle with a double real solution, after the
theorem, is exact.

\emph{The region of Theorem~\ref{thm:spectral} and the test.} For three items with weights $(3,1,2)$, three and
four items with all weights $1$, $K_4$ with $m_{ij}$ equal to $\frac12,1,\dots,3$ in lexicographic order, and
the $5$-cycle with weights $(1,2,1,3,2)$, the maximum-norm distance $d$ from $w_c$ to the boundary of the
polytope is, exactly, $\frac32$, $1$, $1$, $\frac32$, $\frac12$; as a multiple of the radius of
Theorem~\ref{thm:spectral} this is about $2.11$, exactly $2$ and $2$, and about $3.12$ and $3.18$. Exact counts
at four interior points of each graph at distance $0.95\,d$ from $w_c$ gave one real solution each. Numerically
(labelled as such), a local minimisation of $\|W(\theta)-w_c\|_\infty$ over the real $\theta$ with coordinates of
both signs, from $15$ random starts in each sign pattern and with $\log|\theta_i|$ confined to $[-30,30]$,
returned no value below $d$. Such a search gives no lower bound: these runs do not show by what factor the
region can be enlarged. On the triangle with weights $(3,1,2)$, $K_4$ with weights $\frac12,\dots,3$, the
$5$-cycle $(1,2,1,3,2)$, and $K_4$ without the edge $14$ with weights $(1,2,3,1,2)$ on $12,13,23,24,34$, along
four directions on each (one with $K(-v)$), at the last rational point of a bisection with exact tests where
the test of Proposition~\ref{prop:certificate} holds, $1.9$ to $6.9$ times $\lambda_D/2$ from $w_c$, the point is
inside the polytope with one real solution.

\emph{Outside the polytope.} For three items with weights $(3,1,2)$ at $w=(-1,-2,9)$, outside the polytope, the
three real solutions lie in three chambers, each with sum $1$. On the triangle $(3,1,2)$, $K_4$ with weights
$\frac12,\dots,3$ and the $5$-cycle $12345$ with the chord $13$ (weights $(1,2,3,1,2,1)$ on
$12,13,15,23,34,45$), the signed counts found in different regions are $1,3$; $-13,-5,-3,-1,1$; $1,3,7$ (at
$-13$ all thirteen solutions are real).

\begin{table}[tp]
\small
\caption{Checks of the proved statements. ``Exact'' means exact rational arithmetic with signs certified;
``A'', ``B'' and ``separate'' mark checks repeated by separately written code.}\label{tab:checks}
\begin{tabular}{@{}p{0.2\textwidth}p{0.52\textwidth}p{0.22\textwidth}@{}}
\toprule
Statement & Check & Control\\
\midrule
Prop.~\ref{prop:identity} & Symbolic, with symbolic weights: triangle, $K_4$ minus $14$, $5$-cycle. & $\theta_i$ for $\theta_i^2$ fails.\\
Thm.~\ref{thm:chamber} & Exact chamber sums at interior points with $3$, $7$, $7$ and $13$ real solutions, the other values of $\delta$ and the seven points of the segment in Example~\ref{ex:thirteen}, and two points of a weighted $5$-cycle. & The point outside the polytope above.\\
Prop.~\ref{prop:certificate}, Cor.~\ref{cor:deletion}, Thm.~\ref{thm:spectral} & Exact: one real solution at random points of the region of Theorem~\ref{thm:spectral} on three weighted graphs, and at points near radius $\lambda_D/2$ where the test holds on four ($\lambda_2$, $\lambda_D$ numerical). & The example with $3$ real solutions lies outside the region; those with $3$, $7$, $13$ fail the test.\\
Prop.~\ref{prop:rrcert} & Exact: the test at the vertices of the cube of radius just below $r_n$, $n=3,\dots,8$; bisection gives $r_n$ for even $n$ and $\rho_n$ for odd $n$; the formula for $\rho_n$, odd $n\le11$. & --\\
Prop.~\ref{prop:ten} & Floating point: the degree bounds of (b) for every pattern on $n\le12$ items; random points with $n\le14$. Separate, exact: the degree statements for $n\le12$. & $\theta(\frac52)$ of Example~\ref{ex:eleven}.\\
Thm.~\ref{thm:cycle} & Exact corank of $G(w)$ equal to $\deg\gcd(P,Q)$ at $433$ score vectors on cycles with $3$ to $6$ items; lengths by Singular at five points. & Number of facet hyperplanes through $w$.\\
Cor.~\ref{cor:cyclenested} & Exact chain sums at $742$ score vectors; A: against $G$ at $185$; B: three points with up to nine facet hyperplanes. & A: sum over all chains.\\
Lem.~\ref{lem:cycledet}, Prop.~\ref{prop:cyclecount} & Exact at $89$ points and at $200$ score vectors on cycles with $3$ to $7$ items; solver at $30$. & --\\
Thm.~\ref{thm:cyclereal} & Exact for $n=3,\dots,12$ and every $J$. & Ratio $2$.\\
Thm.~\ref{thm:blocks}, Cor.~\ref{cor:cactus} & Exact corank at $265$ score vectors on seven graphs; lengths by Singular; A: part (d) on two triangles; B: two $4$-cycles sharing an item. & Sum of the $\Delta_i$.\\
Prop.~\ref{prop:blockreal}, Cor.~\ref{cor:allreal}, Ex.~\ref{ex:k23} & Exact (solver) on three graphs with several blocks and on $K_{2,3}$. & Sum of the blocks' counts.\\
Prop.~\ref{prop:k2k} & Symbolic for $k\le5$; exact for $k\le12$; solver for four weightings. & --\\
Prop.~\ref{prop:book} & Floating point for $k\le5$; separate, exact, for $k\le3$, twice. & --\\
Thm.~\ref{thm:interval}, Ex.~\ref{ex:galois} & Exact: $\Psi$ irreducible on five graphs; Steps~3 and~4 at $95$ points; $\beta-1$ points at $150$ points of $\mathcal E_m$; $57$ segments, $11\,559$ points; $18$ segments on cycles with exact discriminants; Galois data on five graphs. & Two triangles sharing an item: $\Psi$ factors, $3$ to $9$ in one step; five inputs rejected by the Galois script.\\
Ex.~\ref{ex:linemonodromy} & Exact: $t_3$ separates at $q_0$ and $q_1$; $11$ and $13$ real; irreducible at $q_0$. & --\\
Prop.~\ref{prop:glue} & Exact certificates: at least $3$ real solutions for twelve items, at least $9$ for twenty-two. & --\\
Prop.~\ref{prop:unitmono} & Exact: parametrizations checked by substitution; factorizations modulo $17$ and $67$; real counts at five points. & Parametrization rejected at a moved score vector; conclusion rejected without $(-1,1,1,5)$, with primes below $17$, or with a wrong score total.\\
Thm.~\ref{thm:totalreal} & Exact: the construction on ten graphs, all real with suitable ratios. & Constant ratio $3$ falls short.\\
Ex.~\ref{ex:kfive} & Exact certificate: $75$ disjoint contraction boxes, $21$ chambers, signs $38/37$. & Four perturbed inputs rejected.\\
Prop.~\ref{prop:regions}, Thm.~\ref{thm:wall}, Cor.~\ref{cor:facet} & Exact (solver): $31$ clusters of nearby points; jumps at $20$ base points on one wall; $20$ points of facets. & Jump against $2d_{\Gamma[U]}$ alone.\\
Prop.~\ref{prop:wallchamber}, Cor.~\ref{cor:facetchamber} & Exact (solver): chamber sums at $19$ base points; $18$ points just outside facets. & One glued chamber counted twice.\\
\bottomrule
\end{tabular}
\end{table}

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The
author designed and directed the research program. \par
The decision to circulate this note, and the judgment that the process behind it makes the results worth a
referee's time, are the author's; the mathematics itself awaits external verification. The results are offered
as proof candidates pending external review, and no claim in this note should be treated as established until
that review has occurred.

\end{document}